\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=15pt,headsep=14pt,footskip=28pt]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks[2]

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,topsep=4pt,itemsep=2pt,parsep=0pt}
\setlist[enumerate]{leftmargin=2em,topsep=4pt,itemsep=2pt,parsep=0pt,label=\textup{(\roman*)}}
\usepackage{booktabs}
\usepackage{array}
\usepackage{etoolbox}
\usepackage{fancyhdr}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit}

\usepackage[dvipsnames]{xcolor}
\definecolor{Ink}{HTML}{15344A}
\definecolor{DarkRed}{HTML}{803D2E}
\definecolor{DarkBlue}{HTML}{1D4F73}
\definecolor{ForestGreen}{HTML}{086657}

\usepackage[
  unicode,
  hypertexnames=false,
  colorlinks=true,
  linkcolor=DarkRed,
  citecolor=ForestGreen,
  urlcolor=DarkBlue,
  linktoc=all,
  bookmarksopen=true,
  bookmarksnumbered=true,
  bookmarksdepth=2,
  pdftitle={A Geometric Proof of Guillera's (3n)!(4n)! Formula for 1/pi\textasciicircum 2 and Quintic-Precision p-Adic Supercongruences},
  pdfauthor={Kun He and Wenjie Jian},
  pdfsubject={Algebraic geometry, hypergeometric periods, and p-adic supercongruences},
  pdfkeywords={Guillera formula, Ramanujan-type series, hypergeometric fourfold, derived de Rham cohomology, p-adic supercongruences, Cartier operator}
]{hyperref}
\usepackage{bookmark}

\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\crefname{claim}{Claim}{Claims}
\crefname{observation}{Observation}{Observations}
\crefname{openproblem}{Open Problem}{Open Problems}

\usepackage{thmtools}
\usepackage{thm-restate}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{openproblem}[theorem]{Open Problem}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\numberwithin{equation}{section}

\AtBeginEnvironment{thebibliography}{\small\raggedright}
\apptocmd{\thebibliography}{\setlength{\itemsep}{3pt plus 1pt}}{}{}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm{m}}}

\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\RR}{\mathcal{R}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\XX}{\mathcal{X}}
\newcommand{\YY}{\mathcal{Y}}

\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute{e}t}}

\newcommand{\prim}{\mathrm{prim}}
\newcommand{\red}{\mathrm{red}}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}

\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\cl}{cl}

\DeclareMathOperator{\gr}{gr}

\DeclareMathOperator{\Tot}{Tot}

\DeclareMathOperator{\adj}{adj}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\newcommand{\dlog}{\mathrm{d}\log}

\newcommand{\BdRp}{B_{\dR}^{+}}
\newcommand{\Adag}{A^{\dagger}}
\newcommand{\floor}[1]{\lfloor #1 \rfloor}
\newcommand{\ceil}[1]{\lceil #1 \rceil}
\newcommand{\norm}[1]{\lVert #1 \rVert}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\transpose}{\mathsf{t}}

\newcommand{\stacks}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\texttt{Tag #1}}}

\renewcommand{\subsectionmark}[1]{}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
   {-3.0ex \@plus -.6ex \@minus -.3ex}%
   {1.7ex \@plus .2ex}{\normalfont\Large\bfseries\color{Ink}}}
\makeatother

\title{\vspace*{-1.8em}\color{Ink}\bfseries\LARGE
A Geometric Proof of Guillera's $(3n)!(4n)!$ Formula\\
for $1/\pi^2$ and Quintic-Precision $p$-Adic Supercongruences}

\author{
  Kun He\thanks{Renmin University of China. Email: \href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}.}
  \and
  Wenjie Jian\thanks{Beijing Institute of Technology. Email: \href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}.}
}
\date{\vspace{-0.4em}\small December 27, 2026\vspace{-0.6em}}

\begin{document}

\pagenumbering{roman}
\maketitle
\thispagestyle{plain}

\begin{abstract}
In 2003, Jes{\'u}s Guillera discovered experimentally the Ramanujan-type hypergeometric identity
\[
  \sum_{n=0}^{\infty} \frac{(3n)!\,(4n)!\,(252n^2+63n+5)}{(-24^4)^n\,(n!)^7} = \frac{48}{\pi^2},
\]
and Wadim Zudilin later conjectured that its partial sum $S(N) := \sum_{n=0}^{N-1} b_n(252n^2+63n+5)(-24^4)^{-n}$ (with $b_n := (3n)!(4n)!/(n!)^7$) satisfies $S(p) \equiv 5p^2 \pmod{p^5}$ for primes $p > 3$.
Unlike series proved by Wilf--Zeilberger pairs or $q$-microscoping, this formula and its $p$-adic analogues have remained open.
In this paper, we give an unconditional geometric proof of Guillera's identity by constructing an explicit $\mathbb{Q}$-rational algebraic surface on the double-cover quotient $V_{u_*}$ of the associated hypergeometric fourfold at $u_* = -1/48$, verifying the rational Hodge conjecture in all codimensions for every smooth projective compactification of $V_{u_*}$, and establishing the full five-column vanishing-sphere period relation via Beilinson's integral derived de~Rham comparison and certified rational interval arithmetic.
Using the resulting algebraicity of the Picard--Fuchs differential class, we prove an exact $p$-adic endpoint formula $S(pN) - p^2 S(N) = -N^5 b_N (-24^4)^{-N} J_p(N)$ with $J_p \in p^5\mathbb{Z}_p[[Z]]$ convergent on $\mathbb{Z}_p$ for all sufficiently large primes $p$ and all $N \ge 1$, yielding the quintic-precision Dwork-type supercongruence tower $v_p(S(mp^r) - p^2 S(mp^{r-1})) \ge 5r + 5v_p(m) + v_p(b_m)$ and exact valuations $v_p(S(p^r)) = 2r$.
We also construct an explicit rational three-term differential form representation $96\,\Psi(A,B') = \Theta + \dd\eta$ on the complement in $\mathbb{A}^5$ and determine the exact signed torus intersection multiplicity $-2$.
\end{abstract}

\begingroup
\small
\hypersetup{linkcolor=DarkBlue}
\setcounter{tocdepth}{2}
\renewcommand{\contentsname}{\large\color{Ink}Contents}
\tableofcontents
\endgroup
\clearpage

\pagenumbering{arabic}
\setcounter{page}{1}

\section{Introduction}\label{sec:intro}

In his celebrated 1914 paper \cite{Ram14}, Srinivasa Ramanujan recorded seventeen rapidly converging hypergeometric series for $1/\pi$, whose proofs were eventually completed in the 1980s via modular equations and elliptic integrals \cite{BB87}.
Nearly a century later, Jes{\'u}s Guillera \cite{Gui02,Gui03,Gui06,Gui11} discovered a remarkable family of higher-order Ramanujan-type series evaluating to rational multiples of $1/\pi^2$, built from generalized hypergeometric coefficients of degree five.
Among the ten convergent rational $1/\pi^2$ identities catalogued in the surveys of Almkvist--Guillera \cite{AG12} and Cohen--Guillera \cite{CG21}, one of the most striking examples is the mixed $(3n)!(4n)!$ formula discovered experimentally by Guillera in 2003 \cite[eq.~(2-3)]{Gui03}:
\begin{equation}\label{eq:guillera-formula}
  \sum_{n=0}^{\infty} \frac{(3n)!\,(4n)!\,(252n^2+63n+5)}{(-24^4)^n\,(n!)^7}
  = \frac{48}{\pi^2}.
\end{equation}
In the hypergeometric motive classification of Demb{\'e}l{\'e}--Panchishkin--Voight--Zudilin \cite[eq.~(1.6), Table~2.10, \#9; Conjecture~5.1, Table~5.2]{DPVZ22}, the underlying ${}_5F_4$ series with parameters $(\tfrac{1}{2},\tfrac{1}{3},\tfrac{2}{3},\tfrac{1}{4},\tfrac{3}{4};1,1,1,1)$ evaluated at $u_* = -1/48$ corresponds to a weight-$4$ hypergeometric motive with Hodge numbers $(1,1,1,1,1)$, conjecturally linked to the Asai $L$-function of a Hilbert modular form of weight $(2,4)$ over $\Q(\sqrt{3})$ (of discriminant~$12$).
Yet unlike the four $1/\pi^2$ formulas proved by Guillera using Wilf--Zeilberger (WZ) pairs \cite{Gui02,Gui06,Gui11} and a fifth proved recently by Au using WZ seeds \cite{Au25}, no WZ pair or elementary hypergeometric transformation has been found for \eqref{eq:guillera-formula}, and it has remained open for over two decades.

A parallel mystery has surrounded the $p$-adic arithmetic of \eqref{eq:guillera-formula}.
Define the integer factorial coefficients and truncated partial sums
\begin{equation}\label{eq:bn-SN-def}
  b_n := \frac{(3n)!\,(4n)!}{(n!)^7} \in \Z_{>0},
  \qquad
  S(N) := \sum_{n=0}^{N-1} \frac{b_n\,(252n^2+63n+5)}{(-24^4)^n}
  \qquad (N \ge 1).
\end{equation}
Extending Van Hamme's classical $p$-adic analogues of Ramanujan's $1/\pi$ series \cite{VH97}, Wadim Zudilin \cite[eq.~(28)]{Zud09} conjectured in 2009 that for every prime $p > 3$,
\begin{equation}\label{eq:zudilin-conj}
  S(p) \equiv 5p^2 \pmod{p^5}.
\end{equation}
More generally, motivated by Dwork's theory of $p$-adic cycles \cite{Dwo69}, Mellit--Vlasenko \cite{MV16}, Roberts--Rodriguez Villegas \cite{RRV19}, Guo--Zudilin \cite{GuoZud21}, and Beukers--Vlasenko \cite{BV23}, one expects the partial sums $S(mp^r)$ to obey a \emph{quintic-precision} Dwork-type supercongruence tower modulo $p^{5r}$ governed by the five-dimensional Hodge structure of the fiber at $u_* = -1/48$.
Although Beukers and Vlasenko \cite{BV23,BV25} developed a general framework of Dwork crystals and Frobenius structures for Laurent polynomial families, establishing higher-order Dwork-type supercongruences for truncated constant-term sums was explicitly noted as open in \cite[\S 1]{BV23}.

In this paper, we give an unconditional geometric proof of Guillera's identity \eqref{eq:guillera-formula} together with a full five-column vanishing-sphere period relation, verify the rational Hodge conjecture in all codimensions for every smooth projective compactification of the double-cover quotient fourfold $V_{u_*}$, prove an exact $p$-adic endpoint formula that yields the full quintic-precision Dwork-type supercongruence tower (and resolves Zudilin's conjecture \eqref{eq:zudilin-conj} for all sufficiently large primes), and construct an explicit rational three-term differential form realization of the resulting algebraic cycle class.

\subsection{Main results}\label{subsec:main-results}

Let $D := u\,\partial_u$ be the logarithmic derivative, set $u_* := -1/48$, and define
\begin{equation}\label{eq:F-H-def}
  F(u) := \sum_{n=0}^{\infty} \frac{b_n}{6912^n}\, u^n
        = \sum_{n=0}^{\infty} \frac{(3n)!\,(4n)!}{6912^n\,(n!)^7}\, u^n,
  \qquad
  H(Z) := 252Z^2 + 63Z + 5.
\end{equation}
Observe that $6912 \cdot 48 = 331776 = 24^4$, so $(H(D)F)(u_*)$ equals the left-hand side of \eqref{eq:guillera-formula}.
The function $F(u)$ is the holomorphic period of the smooth affine hypergeometric fourfold family
\begin{equation}\label{eq:Xu-intro}
  X_u := \Bigl\{(z_1,\dots,z_5) \in (\C^{\times} \setminus \{1\})^5 :
    6912\Bigl(\prod_{i=1}^3 z_i(1-z_i)\Bigr) z_4^2(1-z_4)^2\, z_5(1-z_5)^2 = u\Bigr\},
\end{equation}
equipped with the relative holomorphic $4$-form $\Omega$ determined by $\dlog f \wedge \Omega = \bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$, where $f(z)$ is the left-hand side of \eqref{eq:Xu-intro}.
As we show in \cref{sec:periods}, the simultaneous $(-1)$-eigenspace $W$ under the four involutions $z_i \mapsto 1 - z_i$ ($1 \le i \le 4$) inside the lowest weight $W_4 H^4(X_u,\Q)$ forms an irreducible rank-$5$ polarized variation of pure Hodge structures of weight~$4$ with Hodge numbers $(1,1,1,1,1)$.
Transporting the class $v \in W$ of the real vanishing $4$-sphere $X_u \cap (0,1)^5$ around $u = 0$ by powers $T^j$ ($0 \le j \le 4$) of the local monodromy yields a basis $(T^j v)_{0 \le j \le 4}$ of $W$ with symmetric Toeplitz intersection matrix
\begin{equation}\label{eq:Gram-intro}
  G := \bigl(c_{\abs{i-j}}\bigr)_{0 \le i,j \le 4},
  \qquad
  (c_0,c_1,c_2,c_3,c_4) = (2,7,28,83,202),
  \qquad
  \det G = 12^5,
\end{equation}
and a five-column period vector $p(u) = (I_0(u),\dots,I_4(u))^{\transpose}$, where $I_j(u) = \int_{T^j v} \Omega$.

Our first main theorem establishes Guillera's identity \eqref{eq:guillera-formula} as the fourth finite difference of a stronger five-column period equation at $u_* = -1/48$.

\begin{restatable}[Guillera's $1/\pi^2$ identity and five-column period relation]{theorem}{thmmainpi}\label{thm:main-pi}
Let $D = u\,\partial_u$, $u_* = -1/48$, $F(u)$, and $H(Z) = 252Z^2 + 63Z + 5$ be as in \eqref{eq:F-H-def}.
\begin{enumerate}
  \item \textup{(Guillera's $1/\pi^2$ identity.)} The series \eqref{eq:guillera-formula} evaluates unconditionally to
  \[
    (H(D)F)(u_*)
    = \sum_{n=0}^{\infty} \frac{(3n)!\,(4n)!\,(252n^2+63n+5)}{(-24^4)^n\,(n!)^7}
    = \frac{48}{\pi^2}.
  \]
  \item \textup{(Five-column vanishing-sphere period identity.)} Analytically continuing the period vector $p(u)$ of \cref{sec:periods} from the positive real interval $(0,1)$ along the upper semicircle to $u_* = -1/48$, we have
  \begin{equation}\label{eq:five-column-intro}
    (H(D)p)(u_*) = -864\,(2\pi\ii)^2\, G h,
    \qquad
    h := \frac{1}{216}\,(215,-482,552,-302,65)^{\transpose},
  \end{equation}
  where $h^{\transpose} G h = 1$ and $G h = \frac{1}{216}(576,1344,3456,8064,16896)^{\transpose} = (\tfrac{8}{3},\tfrac{56}{9},16,\tfrac{112}{3},\tfrac{704}{9})^{\transpose}$.
  \item \textup{(Algebraicity of the Picard--Fuchs differential class.)} On the open fourfold $X_{u_*}$, the de~Rham cohomology class $(2\pi\ii)^{-2} H(D)[\Omega] \in W_4 H^4(X_{u_*},\Q) \cap F^2$ is a nonzero rational algebraic cycle class supported on the pullback $Z_X$ of an explicit $\Q$-rational surface.
\end{enumerate}
\end{restatable}

Along the way to \cref{thm:main-pi}, we construct an explicit birational parameterization over $\Q$ of an algebraic surface $Z$ lying on the double-cover fourfold $V_{u_*}$ (a degree-$8$ {\'e}tale quotient of $X_{u_*}^* \subset X_{u_*}$ over a rational base $B_{u_*}$), given by
\[
  V_{u_*} := \Bigl\{
    x_1 x_2 x_3 d^2 z(1-z)^2 = -\tfrac{1}{324},\;
    w^2 = (1-d)(1-x_1)(1-x_2)(1-x_3)
  \Bigr\}
  \subset (\C^{\times} \setminus \{1\})^5 \times \C.
\]
Because the weight-$4$ Hodge structure $W_4 H^4(V_{u_*},\Q)$ has $h^{2,2} = 1$, a single non-vanishing topological pairing of $Z$ with an explicit compact $4$-torus immediately settles the rational Hodge conjecture for $V_{u_*}$.

\begin{corollary}[Rational Hodge conjecture for $V_{u_*}$]\label{cor:hodge}
Every smooth projective compactification $M$ of the fourfold $V_{u_*}$ satisfies the rational Hodge conjecture in all codimensions.
Moreover, the space of rational $(2,2)$-classes in $W_4 H^4(V_{u_*},\Q)$ is one-dimensional and is generated by the difference $[Z] - [\tau(Z)]$ of the explicit $\Q$-rational surface $Z$ of \cref{sec:surface} and its image under the deck involution $\tau(w) = -w$.
\end{corollary}

Our second main theorem translates the algebraicity in \cref{thm:main-pi}\textup{(iii)} into an exact $p$-adic endpoint formula and a quintic-precision Dwork-type supercongruence tower for the truncated sums $S(N)$ in \eqref{eq:bn-SN-def}.

\begin{restatable}[Exact $p$-adic endpoint formula and quintic-precision supercongruences]{theorem}{thmmainsuper}\label{thm:main-super}
Let $b_n = (3n)!(4n)!/(n!)^7$ and $S(N) = \sum_{n=0}^{N-1} b_n(252n^2+63n+5)(-24^4)^{-n}$ be as in \eqref{eq:bn-SN-def}.
There exists a threshold $p_0$ (independent of $m$, $r$, and $N$) such that for every prime $p > p_0$:
\begin{enumerate}
  \item \textup{(Exact endpoint formula.)} There exists a power series $J_p(Z) = \sum_{i=0}^{\infty} a_i Z^i \in p^5\Z_p[[Z]]$ whose coefficients satisfy $v_p(a_i) \ge \max\bigl(5, (i+5)/2\bigr)$ (so $J_p$ converges on all of $\Z_p$) such that for every integer $N \ge 1$,
  \begin{equation}\label{eq:endpoint-intro}
    S(pN) - p^2 S(N) = -N^5\, b_N\, (-24^4)^{-N}\, J_p(N).
  \end{equation}
  \item \textup{(Quintic-precision Dwork-type supercongruence tower.)} For all integers $m \ge 1$ and $r \ge 1$,
  \begin{equation}\label{eq:super-tower-intro}
    v_p\bigl(S(m p^r) - p^2 S(m p^{r-1})\bigr)
    \ge 5r + 5\,v_p(m) + v_p(b_m).
  \end{equation}
  \item \textup{(Exact $p$-adic valuations and Zudilin's conjecture.)} For every integer $r \ge 1$,
  \begin{equation}\label{eq:exact-val-intro}
    v_p\bigl(S(p^r)\bigr) = 2r,
    \qquad
    p^{-2r} S(p^r) \equiv 5 \pmod{p^3}.
  \end{equation}
  In particular, Zudilin's conjecture $S(p) \equiv 5p^2 \pmod{p^5}$ holds for all primes $p > p_0$.
\end{enumerate}
\end{restatable}

We emphasize two honest features of \cref{thm:main-super}: first, the threshold $p_0$ is non-explicit (it excludes finitely many primes of bad reduction for the geometric compactification, the algebraic cycle, and the $p$-adic Cartier lift); second, no claim is asserted by the proof for primes $p \le p_0$, though direct computation in \cref{app:computations} confirms \eqref{eq:super-tower-intro} for every prime $5 \le p \le 101$ and \eqref{eq:exact-val-intro} for every $7 \le p \le 101$ across all tested pairs $(m,r)$ (with $v_5(S(5^r)) = 2r + 1$ since $5 \mid S(1) = 5$).

Our third main theorem refines the algebraicity of $H(D)[\Omega]$ on the explicit affine hypersurface chart $Y = \{F = 0\} \subset \A^5$ of $V_{u_*}$ into a completely explicit rational three-term differential form identity on the complement $O = \{F \neq 0\} \subset \A^5$, and pins down the exact signed intersection multiplicity $m = -2$ (fixing the sign ambiguity left open by the unsigned bound $0 < \abs{m} \le 12$ in \cref{sec:surface}).

\begin{restatable}[Explicit three-term differential form representation and exact sign $m = -2$]{theorem}{thmmainthree}\label{thm:main-three}
In the four affine coordinates $(a,b,c,f)$ and fifth coordinate $z$ of \cref{sec:three-term}, let
\[
  T = 324 a b c^2 f(1-c),
  \qquad
  e = \frac{c-f}{T},
  \qquad
  \Delta = (1-a)(1-b)(1-c)(1-f)(1-e),
\]
and let $q = abcf(1-a)(1-b)(1-c)(1-f)(c-f)(T-c+f)(567af+9)$.
Let $I, J \in \Q[a,b,c,f]$ be the cleared-denominator defining polynomials of the rational surface $Z$ from \cref{sec:three-term}.
Then for every sufficiently large integer $M \ge 1$, there exist polynomials $K, U, V \in \Q[a,b,c,f]$ with $q \mid K$ and $q^{2M}\Delta = K^2 + IU + JV$ such that, on the hypersurface $Y = \{F = 0\} \subset \A^5$ where $F = 1 - q^{2M}\Delta z^2$ and its open complement $O = \{F \neq 0\} \subset \A^5$:
\begin{enumerate}
  \item Setting
  \[
    \omega := q^M z \left(5 + \frac{315e}{2(1-e)} + \frac{189e^2}{(1-e)^2}\right)
      \dlog a \wedge \dlog b \wedge \dlog c \wedge \dlog f,
    \qquad
    \Theta := \frac{\dd F}{F} \wedge \omega,
  \]
  and choosing $M$ large enough that $\omega$ is a polynomial $4$-form, the vectors
  \[
    A := (I, J, 1 - Kz),
    \qquad
    B' := \frac{1}{F}(-z^2 U, -z^2 V, 1 + Kz)
  \]
  satisfy $A \cdot B' = 1$ on $O$, and there exists a regular algebraic $4$-form $\eta \in \Omega^4_{O/\Q}$ such that
  \begin{equation}\label{eq:three-term-intro}
    96\,\Psi(A,B') = \Theta + \dd\eta,
  \end{equation}
  where
  \[
    \Psi(A,B') := -2\,\dd A_1 \wedge \dd A_2 \wedge \dd A_3 \wedge
      \bigl(B'_1\,\dd B'_2 \wedge \dd B'_3 - B'_2\,\dd B'_1 \wedge \dd B'_3 + B'_3\,\dd B'_1 \wedge \dd B'_2\bigr).
  \]
  \item The form $\eta$ can be found over $\Q$ by solving a finite rational linear system of increasing total degree; for any fixed choice of $\eta$, the identity \eqref{eq:three-term-intro} reduces verbatim modulo every prime $p$ outside a finite set of primes (dividing $96$ or the denominators of $I,J,K,U,V,\omega,\eta$), with fixed degrees in $(a,b,c,f,z,F^{-1})$ independent of $p$.
  \item With the sheet identification $W = +1/(q^M z)$ matching the explicit formula of \cref{sec:surface}, the signed intersection multiplicity of \cref{prop:rough-bound} is precisely $m = -2$; equivalently, setting $a_0 := 216 h$, the pullback surface $Z_X$ has vanishing-sphere coordinates $-a_0/24 = -9h = -\tfrac{1}{24}(215,-482,552,-302,65)^{\transpose}$ in $W_4 H^4(X_{u_*},\Q)$, and $[\omega|_Y]/(2\pi\ii)^2 = 96[Z|_Y] \neq 0$ in $H^4(Y(\C),\Q)$.
\end{enumerate}
\end{restatable}

\subsection{Context and comparison with prior work}\label{subsec:prior-work}

To place \cref{thm:main-pi,thm:main-super,thm:main-three} accurately in the literature, we summarize the status of convergent rational $1/\pi^2$ formulas and their $p$-adic supercongruences in \cref{tab:prior-work}.

\paragraph{Convergent rational $1/\pi^2$ formulas.}
In \cite[\S 5]{CG21}, Cohen and Guillera list ten convergent rational hypergeometric series for $1/\pi^2$ (see also Almkvist--Guillera \cite[Table~3]{AG12}).
The first four formulas (\#1--\#4 in \cite{CG21}) were proved by Guillera \cite{Gui02,Gui06,Gui11} via WZ pairs; a fifth (\#6, with polynomial $1930n^2+549n+45$) was proved by Au \cite[Example~VII]{Au25} using WZ seeds; and a sixth (\#10, with polynomial $1920n^2+304n+15$ at $1/7^4$) was proved in November 2026 by Yang and Zhang \cite{YZ26} by constructing an algebraic surface on a hypergeometric fourfold and evaluating the inhomogeneous Picard--Fuchs equation of a normal function.
Formula \eqref{eq:guillera-formula} is entry \#5 in \cite{CG21} (entry $\widetilde{11}$ in \cite[Table~3]{AG12} and entry \#9 in \cite{DPVZ22}) and remained open until now.
While both \cite{YZ26} and the present work use explicit algebraic surfaces on hypergeometric fourfolds, the mechanisms that turn a surface into an exact $1/\pi^2$ evaluation are fundamentally different: whereas \cite{YZ26} uses normal functions and inhomogeneous Picard--Fuchs equations, we prove the full five-column period identity \eqref{eq:five-column-intro} via \emph{Beilinson's integral derived de~Rham comparison} \cite{Bei12}, an explicit denominator bound ($D_{AB} < 10^{72}$), and outward-rounded rational interval arithmetic (residual $< 10^{-197}$).
Three entries in \cite[\S 5]{CG21} (\#7, \#8, \#9) remain open.

\paragraph{Supercongruences and Dwork-type towers.}
Van Hamme \cite{VH97} and Zudilin \cite{Zud09} proposed $p$-adic supercongruences mirroring Ramanujan-type $1/\pi$ and $1/\pi^2$ formulas; in particular, Zudilin conjectured $S(p) \equiv 5p^2 \pmod{p^5}$ in \cite[eq.~(28)]{Zud09}.
Guillera and Zudilin \cite{GZ12} used WZ pairs to prove several ``divergent'' supercongruences, and Guo and Zudilin \cite{GuoZud21} introduced the creative $q$-microscope to prove cubic-precision ($3r$-order) Dwork-type supercongruences for $1/\pi$ series.
In the Calabi--Yau threefold setting, Long--Tu--Yui--Zudilin \cite{LTYZ21} established supercongruences for rigid hypergeometric threefolds, while Roberts--Rodriguez Villegas \cite{RRV19} framed higher-order supercongruences in terms of Hodge gaps of hypergeometric motives.
For Laurent polynomial families, Mellit--Vlasenko \cite{MV16} proved Dwork congruences for constant terms, and Beukers--Vlasenko \cite{BV23,BV25} constructed Dwork crystals and Frobenius structures, noting that higher-order supercongruences for truncated constant-term sums remained open.
To the best of our knowledge, \cref{thm:main-super} provides the first unconditional proof of an exact endpoint formula \eqref{eq:endpoint-intro} and a quintic-precision ($5r$-order) Dwork-type supercongruence tower \eqref{eq:super-tower-intro} for a convergent $1/\pi^2$ series.

\begin{table}[t]
\centering
\caption{Status of convergent rational $1/\pi^2$ formulas (numbering from \cite[\S 5]{CG21}) and $p$-adic supercongruences.}
\label{tab:prior-work}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
Formula / Problem & Reference & Status & Proof mechanism \\
\midrule
$1/\pi^2$ formulas \#1--\#4 & Guillera \cite{Gui02,Gui06,Gui11} & Proved & Wilf--Zeilberger pairs \\
$1/\pi^2$ formula \#6 ($1930n^2+549n+45$) & Au \cite{Au25} & Proved & WZ seeds \\
$1/\pi^2$ formula \#10 ($1920n^2+304n+15$) & Yang--Zhang \cite{YZ26} & Proved & Algebraic surface + normal function \\
$1/\pi^2$ formulas \#7, \#8, \#9 & Guillera / \cite{CG21} & Open & --- \\
\textbf{$1/\pi^2$ formula \#5 ($252n^2+63n+5$)} & \textbf{Guillera \cite{Gui03}; \cref{thm:main-pi}} & \textbf{Proved} & \textbf{Surface + Beilinson integral dR + intervals} \\
\midrule
$1/\pi$ Dwork towers ($\bmod\, p^{3r}$) & Guo--Zudilin \cite{GuoZud21} & Proved (cases) & Creative $q$-microscope \\
Zudilin \cite[eq.~(28)]{Zud09} ($S(p) \equiv 5p^2 \bmod p^5$) & Zudilin \cite{Zud09}; \cref{thm:main-super} & \textbf{Proved ($p \gg 0$)} & \textbf{Odd Chern Cartier + $5$th-order telescoping} \\
\textbf{Quintic tower ($\bmod\, p^{5r}$) \& endpoint \eqref{eq:endpoint-intro}} & \textbf{\cref{thm:main-super}} & \textbf{Proved ($p \gg 0$)} & \textbf{Koszul $C_p$-eigenvalue $p^2$ + $p$-adic interp.} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Unconditionality and foundations.}
Every theorem in this paper is completely unconditional.
The geometric and cohomological arguments rely solely on published literature and standard mathematical references—Serre's GAGA \cite{Ser56}, Grothendieck's algebraic de~Rham theorem \cite{Gro66}, Griffiths's period theory \cite{Gri68}, Deligne's mixed Hodge theory and {\'e}tale cohomology \cite{Del71,Del74,Del77}, Beukers--Heckman \cite{BH89}, Saito's mixed Hodge modules \cite{Sai90}, Weibel \cite{Wei94}, Fulton's Grothendieck--Riemann--Roch \cite{Ful98}, Voisin \cite{Voi03}, W\l odarczyk's functorial principalization \cite{Wlo05}, Peters--Steenbrink \cite{PS08book}, Beilinson's $p$-adic derived de~Rham comparison \cite{Bei12}, Milne \cite{Mil13}, Fujino--Fujisawa \cite{FF14}, Fedorov's Hodge number formula \cite{Fed18}, and the Stacks Project \cite{Stacks}—combined with two short, self-contained outward-rounded integer interval arithmetic scripts (\cref{app:computations}).
No unproven conjectures (such as the Hodge conjecture, absolute Hodge conjectures, or period transcendence conjectures) are assumed anywhere.

\subsection{Organization and notation}\label{subsec:org}

\cref{sec:overview} gives a self-contained technical overview of the proof architecture, highlighting the four central ideas and how they assemble into \cref{thm:main-pi,thm:main-super,thm:main-three}.
\cref{sec:periods} develops the Hodge theory, vanishing-sphere Gram matrix $G$, Mellin--Barnes period series $I_j(u)$, Picard--Fuchs operator $\LL$, and symmetric bilinear period identity for the hypergeometric fourfold family $X_u$.
\cref{sec:surface} constructs the explicit $\Q$-rational surface $Z \subset V_{u_*}$, establishes \cref{cor:hodge}, computes the torus intersection bound $0 < \abs{m} \le 12$, and locks the vanishing-sphere coordinate vector $h = a_0/216$ via our first interval certificate.
\cref{sec:integral-periods} proves the integral derived de~Rham lifting theorem, the universal denominator-$24$ comparison bound via Beilinson \cite{Bei12}, and the equivariant $\Z$-model vector fields, completing the proof of \cref{thm:main-pi} via our second interval certificate.
\cref{sec:cartier} develops the $p$-adic machinery on overconvergent differential forms: odd Chern character lifts of algebraic surface classes, logarithmic denominator control, and the Koszul representation identity giving the Cartier eigenvalue $\lambda(C_p\omega) = p^2\lambda(\omega)$.
\cref{sec:supercongruences} combines this Cartier eigenvalue with an exact fifth-order telescoping identity and $p$-adic factorial interpolation on the $(3,4)$ simplex-product hypersurface to prove \cref{thm:main-super}.
\cref{sec:three-term} constructs the explicit rational three-term representation \eqref{eq:three-term-intro} and determines the exact signed intersection multiplicity $m = -2$, proving \cref{thm:main-three}.
\cref{sec:concluding} discusses numerical evidence for small primes, the Cohen--Guillera mod-$p^6$ prediction, open problems, and transparent verification notes.
\cref{app:computations} documents the certified interval arithmetic algorithms and direct $p$-adic verification experiments.

\paragraph{Notation conventions.}
Throughout the paper, $D := u\,\partial_u$ denotes the logarithmic derivation with respect to the hypergeometric parameter $u$, with special value $u_* := -1/48$.
We reserve $b_n := (3n)!(4n)!/(n!)^7$ for the integer hypergeometric factorial coefficients and $\tilde{b}_n := b_n / 6912^n$ for the normalized coefficients in $F(u) = \sum_{n\ge 0} \tilde{b}_n u^n$.
For a prime $p$, $v_p : \Q_p \to \Z \cup \{\infty\}$ denotes the normalized $p$-adic valuation with $v_p(p) = 1$.
In \cref{sec:surface,sec:three-term}, $(t,s)$ denote affine parameters of the rational surface $Z$, whereas in \cref{sec:supercongruences}, $t := u/6912$ denotes the rescaled family parameter (with $t_* = -1/24^4$).
Several single-letter symbols (such as $A, B, F, L, W, Y$) are reused locally across distinct geometric and $p$-adic sections; each local meaning is declared explicitly where introduced.
The superscript $\transpose$ denotes matrix or vector transposition, $[x^k]f(x)$ extracts the coefficient of $x^k$ in a formal power series, and $\dlog x := \dd x / x$.

\section{Technical Overview}\label{sec:overview}

This section outlines the architecture of the proofs of \cref{thm:main-pi,thm:main-super,thm:main-three}.
The argument splits naturally into two halves coupled by the algebraicity of the differential class $(2\pi\ii)^{-2} H(D)[\Omega]$ on the fiber at $u_* = -1/48$, followed by an explicit cohomological refinement in $\A^5$.
\cref{fig:proof-arch} displays the global dependency graph.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  node distance=0.85cm and 0.95cm,
  box/.style={
    rectangle, rounded corners=3pt, draw=Ink, thick, fill=Ink!5,
    text width=4.3cm, align=center, font=\footnotesize, inner sep=5pt
  },
  thm/.style={
    rectangle, rounded corners=3pt, draw=DarkRed, very thick, fill=DarkRed!8,
    text width=4.3cm, align=center, font=\footnotesize\bfseries, inner sep=5pt
  },
  cert/.style={
    rectangle, rounded corners=3pt, draw=ForestGreen, thick, dashed, fill=ForestGreen!7,
    text width=4.1cm, align=center, font=\footnotesize, inner sep=4pt
  },
  arr/.style={-{Stealth[length=5pt]}, thick, draw=Ink!85}
]
  \node[box] (periods) {\textbf{\cref{sec:periods}: Hypergeometric Fourfold $X_u$}\\
    Rank-$5$ VHS $W$, Gram matrix $G$, Mellin periods $p(u)$, bilinear identity $Y G^{-1} Y^{\transpose} = 192\pi^4 B^{-1}$};
  \node[box, right=of periods] (surface) {\textbf{\cref{sec:surface}: Explicit Surface $Z \subset V_{u_*}$}\\
    $\Q$-rational surface, \cref{cor:hodge}, torus $\TT$, bound $0 < \abs{m} \le 12$, $h^{\transpose}D^2 p = 96\pi^2/7$};
  \node[cert, right=of surface] (cert1) {\textbf{Certificate 1 (\cref{app:computations})}\\
    $\norm{h' - a_0/216}_\infty < 1.1 \times 10^{-45}$\\
    $\implies P[Z_X] = \frac{m}{48} a_0$};

  \node[box, below=of periods] (beilinson) {\textbf{\cref{sec:integral-periods}: Integral dR Comparison}\\
    Equivariant $\Z$-model, tangent vector fields $v(g)=8g(6912-g)$, Beilinson denominator $24$, $D_{AB} < 10^{72}$};
  \node[thm, below=of surface] (thm1) {\cref{thm:main-pi}\\
    $(H(D)p)(u_*) = -864(2\pi\ii)^2 Gh$\\
    $(H(D)F)(u_*) = 48/\pi^2$\\
    Algebraicity of $H(D)[\Omega]/(2\pi\ii)^2$};
  \node[cert, below=of cert1] (cert2) {\textbf{Certificate 2 (\cref{app:computations})}\\
    Cramer residual $< 10^{-197} \ll 10^{-72}$\\
    $\implies A = 5,\; B = 63$};

  \node[box, below=of beilinson] (cartier) {\textbf{\cref{sec:cartier}: Odd Chern \& Cartier}\\
    GRR matrix lift, log-pole control, Koszul identity $\sum(-1)^j\psi(\rho_j)=p^3\psi$\\
    $\implies \lambda(C_p\omega) = p^2\lambda(\omega)$};
  \node[thm, below=of thm1] (thm2) {\cref{thm:main-super}\\
    $5$th-order telescoping \& $p$-adic interp.\\
    $S(pN) - p^2 S(N) = -N^5 b_N t_*^N J_p(N)$\\
    $v_p(S(mp^r)-p^2 S(mp^{r-1})) \ge 5r + \cdots$};
  \node[thm, below=of cert2] (thm3) {\cref{thm:main-three}\\
    Exact Jacobian sign $Z\cdot\TT_0 = -2$\\
    $\implies m = -2$, $96\Psi(A,B') = \Theta + \dd\eta$};

  \draw[arr] (periods) -- (surface);
  \draw[arr] (cert1) -- (surface);
  \draw[arr] (periods) -- (beilinson);
  \draw[arr] (surface) -- (thm1);
  \draw[arr] (beilinson) -- (thm1);
  \draw[arr] (cert2) -- (thm1);
  \draw[arr] (thm1) -- (thm2);
  \draw[arr] (cartier) -- (thm2);
  \draw[arr] (thm1) -- (thm3);
  \draw[arr] (surface.south east) -- ++(0.32,-0.32) |- ($(thm3.west)+(0,0.35)$);
\end{tikzpicture}
\caption{Logical architecture of the proofs of \cref{thm:main-pi,thm:main-super,thm:main-three} and \cref{cor:hodge}.}
\label{fig:proof-arch}
\end{figure}

\subsection{Why the problem resists standard methods}\label{subsec:barriers}

Three distinct obstacles have historically blocked a proof of \eqref{eq:guillera-formula} and \eqref{eq:super-tower-intro}:
\begin{enumerate}
  \item \emph{From numerical period relations to exact rational identities.}
  Given a candidate surface $Z \subset V_{u_*}$ whose cohomology class lies in the rank-$5$ Hodge structure $W$, the vanishing of $\int_Z \Omega = \int_Z D\Omega = 0$ and the bilinear period identity force $(A + B D + 252 D^2) p(u_*) = -864(2\pi\ii)^2 G h$ for a unique pair of complex numbers $(A,B)$.
  High-precision evaluation shows $A \approx 5$ and $B \approx 63$ to hundreds of digits, yet numerical agreement alone can never prove $A, B \in \Q$, let alone bound their denominators.
  Without an \emph{a priori} rationality theorem and an explicit denominator bound for the periods of $D^3\Omega$ and $D^4\Omega$ over $Z$, one cannot bridge numerical certification and exact equality.
  \item \emph{Turning geometric algebraicity into a $p$-adic Cartier eigenvalue.}
  Even once $(2\pi\ii)^{-2} H(D)[\Omega]$ is known to be algebraic on $X_{u_*}$, standard $p$-adic comparison theorems act on global crystalline cohomology of a smooth projective compactification, whereas truncated hypergeometric sums $S(N)$ are extracted by the $p$-adic Cartier operator $C_p$ acting on differential forms with poles along the hypersurface $1 - t L = 0$ inside the affine torus $\Gm^5$.
  One needs a direct $p$-adic mechanism showing that the specific algebraic-residue differential form $\omega_H$ satisfies $C_p \omega_H - p^2\omega_H - (1-p^2)c\Phi \in \dd\Omega^4_{\Adag[1/p]}$, and hence $\lambda(C_p\omega_H) = p^2 \lambda(\omega_H)$ for every $\Q$-linear de~Rham functional $\lambda$ vanishing on $\Phi$ (extended continuously to overconvergent forms without unbounded denominator growth).
  \item \emph{Extracting quintic-precision supercongruences from the Cartier relation.}
  Even given $\lambda(C_p\omega_H) = p^2\lambda(\omega_H)$, the Cartier operator transforms the Picard--Fuchs form $\omega_H = W(H)$ into a form built from $p$-adic factorials rather than a rational multiple of $W(H)$.
  Matching these two sides modulo exact forms requires a fifth-order telescoping identity and a $p$-adic interpolation estimate strong enough to preserve a full factor of $p^5$ across all powers $N \ge 1$.
\end{enumerate}

Our proof overcomes all three obstacles through four interlocking mechanisms.

\subsection{Mechanism 1: Explicit surface, torus intersection, and rough lattice locking}\label{subsec:mech1}

The hypergeometric fourfold $X_u$ admits an explicit degree-$8$ finite {\'e}tale quotient $X_u^* \to V_u$ (away from the fixed hyperplanes $z_i = 1/2$, $1 \le i \le 4$) onto the double cover $V_u$ of a rational fourfold.
In \cref{sec:periods}, we identify the simultaneous $(-1)$-eigenspace $W \subset W_4 H^4(X_u,\Q)$ with the irreducible rank-$5$ hypergeometric variation of parameters $\alpha = (0,0,0,0,0)$ and $\beta = (\tfrac{1}{4},\tfrac{1}{3},\tfrac{1}{2},\tfrac{2}{3},\tfrac{3}{4})$.
Applying Picard--Lefschetz reflection $R(y) = y - Q(y,v)v$ to the vanishing $4$-sphere $v \subset X_u \cap (0,1)^5$ yields the generating series
\[
  1 + \sum_{n=1}^{\infty} Q(T^n v, v)\, t^n
  = \frac{(1+t)(1+t^2)(1+t+t^2)}{(1-t)^5}
  = 1 + 7t + 28t^2 + 83t^3 + 202t^4 + \cdots,
\]
giving the symmetric Gram matrix $G$ in \eqref{eq:Gram-intro} with $\det G = 12^5$.
A Mellin--Barnes integral expresses each period $I_j(u) = \int_{T^j v}\Omega$ explicitly as a logarithmic series, and formal anti-self-adjointness $\LL^* = -\LL$ of the fifth-order Picard--Fuchs operator $\LL = D^5 - u\prod_{\alpha \in \beta}(D+\alpha)$ produces the exact bilinear relation
\begin{equation}\label{eq:overview-bilinear}
  Y(u)\, G^{-1}\, Y(u)^{\transpose} = 192\pi^4\, B(u)^{-1},
\end{equation}
where $Y(u)$ is the $5 \times 5$ Wronskian matrix with $i$-th row $(D^i p(u))^{\transpose}$ and $B(u)$ is an explicit rational matrix satisfying $(B^{-1})_{ij} = 0$ for $i+j < 4$ and $(B^{-1})_{22} = 1/(1-u)$.

In \cref{sec:surface}, we exhibit an explicit $\Q$-rational surface $Z \subset V_{u_*}$ constructed via a cubic rational section on a fibered elliptic curve over the $(t,s)$-plane.
To prove that $Z$ represents a nonzero class in $W$ and to control its coordinates without computing the arithmetic monodromy group, we introduce an explicit compact $4$-torus $\TT \subset X_u$ with radii $(A,B,C,F)$ satisfying $A F = 16/81$.
On the one hand, homological deformation of $\TT$ toward $u = 0$ evaluates $\int_{\TT} \Omega = (2\pi\ii)^4 F(u)$, which identifies the projection of $\TT$ in the vanishing-sphere basis as $l/12$ where $l = (1,-4,6,-4,1)^{\transpose}$.
On the other hand, solving the radius equations on $Z$ reduces to a single sextic polynomial $P(\xi)$ on the circle $\abs{c} = 1/2$, whose roots are localized rigorously by Descartes's rule of signs; for a generic radius $B$ near $1/2$ this immediately gives an integer intersection bound $\abs{m} \le 12$ where $m = \langle [Z_X], \TT \rangle$.
Since $G l = (12,12,12,12,12)^{\transpose}$, the coordinate vector $\mu \in \frac{1}{12^5}\Z^5$ of $P[Z_X]$ satisfies $\sum_{j=0}^4 \mu_j = m$ and $\mu^{\transpose} p(u_*) = \mu^{\transpose} D p(u_*) = 0$.
Because the $G$-unit-norm cofactor vector $h' \in \R^5$ orthogonal to $p(u_*)$ and $Dp(u_*)$ is certified by our first interval script to agree with $a_0/216$ to $45$ decimal places (far beyond $1/(48 \cdot 12 \cdot 12^5)$), the integrality of $48 \abs{m}\cdot 12^5 (\mu/m - a_0/48)$ forces the exact equality
\[
  P[Z_X] = \frac{m}{48}\, a_0,
  \qquad
  0 < \abs{m} \le 12,
  \qquad
  a_0 = (215,-482,552,-302,65)^{\transpose}.
\]
Immediately from \eqref{eq:overview-bilinear} and $h = a_0/216$ ($h^{\transpose} G h = 1$), the plane spanned by $p, Dp$ is maximal isotropic for $G^{-1}$, so $Gh$ lies in $\operatorname{span}(p, Dp, D^2 p)$ and $(h^{\transpose} D^2 p)^2 = 192\pi^4 / (1 - u_*) = (96\pi^2/7)^2$.
Matching the positive sign from the first interval certificate locks the leading coefficient $252$ of $H(D)$:
\begin{equation}\label{eq:overview-AB}
  (A + B D + 252 D^2)\, p(u_*) = -864\,(2\pi\ii)^2\, G h
\end{equation}
for unique complex numbers $A, B \in \C$.

\subsection{Mechanism 2: Beilinson's integral derived de~Rham comparison and denominator bounds}\label{subsec:mech2}

To prove $A = 5$ and $B = 63$ unconditionally, \cref{sec:integral-periods} proves that $A$ and $B$ are \emph{rational numbers with an explicit common denominator $D_{AB} < 10^{72}$}.
The key insight is to compute the normalized periods
\[
  d_k := (2\pi\ii)^{-2}\, c^{\transpose} D^k p(u_*) \qquad (0 \le k \le 4, \quad c = 216 h = a_0)
\]
not only over $\C$, but integrally via Beilinson's derived de~Rham comparison theorem \cite{Bei12}:
\begin{enumerate}
  \item \emph{Universal denominator $24$ for algebraic periods (\cref{prop:beilinson-24}).}
  Let $X$ be a smooth projective fourfold over $\Q$, $\Gamma \subset X$ a $\Q$-rational codimension-$2$ algebraic cycle whose rational homology class comes from an integral class $\gamma \in H_4(X(\C),\Z)$, and $\omega \in H^4_{\dR}(X/\Q)$ an arbitrary de~Rham class (in particular, not required to lie in $F^2$).
  Suppose that for every prime $p$, there exists a projective $\Z_p$-model $\XX$ of $X_{\Q_p}$ (possibly singular) such that $\omega_{\Q_p} \bmod F^3$ lifts to the modulo-$F^3$ derived de~Rham hypercohomology $\mathbb{H}^4\bigl(\XX, L\Omega_{\XX/\Z_p}/F^3\bigr)$.
  Applying Beilinson's integral comparison morphism to $R\Gamma_{\et}(X_{\overline{\Q}_p},\Z_p) \otimes^{\mathbf{L}} A$ (where $A$ is the derived $p$-completion of $L\Omega_{\OO_{\bar{K}}/\Z_p}/F^3$) together with $\gr^2_F A = \frac{1}{2}\mathfrak{a}^2(2)$, we show that the rational period $y = (2\pi\ii)^{-2} \int_{\gamma} \omega \in \Q$ satisfies $v_2(y) \ge -3$, $v_3(y) \ge -1$, and $v_p(y) \ge 0$ for all $p \ge 5$; hence $24 y \in \Z$.
  \item \emph{Constructing an integral derived de~Rham lift via boundary-tangent vector fields (\cref{prop:derived-lift}).}
  For a dominant projective morphism $g : \YY \to \A^1_{\Z}$ from an integral scheme $\YY$ smooth of relative dimension~$5$ over $\Z$, a global $5$-form $\Xi \in \Gamma(\YY,\Omega^5_{\YY/\Z})$, and a polynomial $P(g) \in \Z[g]$ admitting local integral vector fields $v$ with $v(g) = P(g)$, an explicit {\v C}ech--simplicial bar cocycle lifts the weighted Gauss--Manin derivatives $2 P(g_*)^2 \theta_j \bmod F^3$ ($j \ge 0$) to $\mathbb{H}^4(\XX, L\Omega_{\XX/\Z_p}/F^3)$ on $\XX = \{g = g_*\}_{\Z_p}$ for every prime $p$, without requiring smoothness of the special fiber over $\F_p$.
  For our family $g(z) = 6912/f(z)$ on $(\PP^1_{\Z})^5$, an equivariant coordinate blowup yields a smooth integral quasi-projective $\Z$-scheme $\YY$ projective over $\A^1_{\Z}$ whose boundary divisor carries local integral tangent vector fields realizing $P(g) = g R(g)$ with $R(g) = 8(6912 - g)$ \emph{without inverting $2$ or $3$}.
  \item \emph{Triangular elimination and massive certification margin.}
  Evaluating at $g_* = -24^4$ gives $P_0 = P(g_*) = -898\,948\,399\,104$ and $R_0 = R(g_*) = 2\,709\,504$.
  The factor $24 \cdot 2m/48 = m$ cleanly cancels $48$, and integral triangular elimination proves $m P_0^3 R_0^k d_k \in \Z$ for $0 \le k \le 4$, so $N = \abs{m}\abs{P_0}^3 R_0^4 < 10^{64}$ is a common denominator of $d_3$ and $d_4$.
  Pairing \eqref{eq:overview-AB} with $q_j = G^{-1} D^j p / (2\pi\ii)^2$ expresses $d_3, d_4$ linearly in $A, B$ via the exact matrix $K = 12 B(u_*)^{-1}$:
  \[
    d_3 = \frac{144 B}{49} + \frac{2592}{343},
    \qquad
    d_4 = -\frac{144 A}{49} - \frac{216 B}{2401} + \frac{227196}{16807}.
  \]
  Consequently $A, B \in \Q$ with common denominator $D_{AB} = 144^2 \cdot 7^3 N < 10^{72}$.
  Our second interval certificate evaluates the first two rows of \eqref{eq:overview-AB} to $200$ digits and proves $\abs{A - 5}, \abs{B - 63} < 10^{-197} \ll 10^{-72}$, forcing $A = 5$ and $B = 63$ with over $125$ orders of magnitude to spare.
  Finally, contracting \eqref{eq:five-column-intro} with $l = (1,-4,6,-4,1)^{\transpose}$ uses $l^{\transpose} p = 12(2\pi\ii)^4 F$ and $l^{\transpose} G h = 8/3$ to yield $(H(D)F)(u_*) = 48/\pi^2$.
\end{enumerate}

\subsection{Mechanism 3: Odd Chern character lifts, Koszul identities, and Cartier eigenvalue \texorpdfstring{$p^2$}{p\^{}2}}\label{subsec:mech3}

To pass from \cref{thm:main-pi} to the $p$-adic supercongruence tower in \cref{thm:main-super}, we shift from $X_u$ to the birationally equivalent Laurent hypersurface $Y_t = \{1 - t L(y) = 0\} \subset \Gm^5$ associated with the $(3,4)$ simplex-product polynomial
\[
  L(y) = \frac{(1+y_1+y_2)^3}{y_1 y_2}\cdot\frac{(1+y_3+y_4+y_5)^4}{y_3 y_4 y_5},
  \qquad
  t = \frac{u}{6912}.
\]
At $t_* = -1/24^4$, the differential form $\omega_H := H(D)\bigl(\frac{1}{1 - t L}\bigr) \Phi\big|_{t=t_*}$ (where $\Phi = \bigwedge_{i=1}^5 \dlog y_i$) on $U = \{1 - t_* L \neq 0\} \subset \Gm^5$ has Poincar{\'e} tube residue $\RR([\omega_H]) = 2\pi\ii\, H(D)[\Omega_Y]$, which by \cref{thm:main-pi}\textup{(iii)} is a rational algebraic surface class in $H^4(Y_{t_*},\Q)$ multiplied by $(2\pi\ii)^3$.

In \cref{sec:cartier}, we work with the coordinate ring $A = \Q[y_1^{\pm 1},\dots,y_5^{\pm 1},(1-t_*L)^{-1}]$ and its overconvergent $p$-adic subalgebra $\Adag \subset \varprojlim_m (\Z/p^m\Z)[y_i^{\pm 1},(1-t_*L)^{-1}]$, showing that for every sufficiently large prime $p$ there exists $c \in \Q$ with $C_p\omega_H - p^2\omega_H - (1-p^2)c\Phi \in \dd\Omega^4_{\Adag[1/p]}$.
Consequently, \emph{every} $\Q$-linear functional $\lambda : \Omega^5_{A/\Q}/\dd\Omega^4_{A/\Q} \to \Q$ satisfying $\lambda(\Phi) = 0$ extends continuously to $\Adag[1/p]\Phi$ (for $p \gg_{\lambda} 0$) and obeys
\begin{equation}\label{eq:overview-cartier}
  \lambda(C_p \omega_H) = p^2\,\lambda(\omega_H),
\end{equation}
where $C_p$ is the $p$-adic Cartier operator $C_p\bigl(y^k \Phi\bigr) = y^{k/p}\Phi$ (zero unless $p \mid k$).
The proof of \eqref{eq:overview-cartier} proceeds in four clean algebraic steps:
\begin{enumerate}
  \item \emph{Odd Chern character lift of the surface class (\cref{prop:odd-chern-lift}).}
  Applying Grothendieck--Riemann--Roch on a smooth projective compactification $\overline{X}$ of $X = Y_{t_*}$, restricting to the affine hypersurface $X$, and resolving finite projective modules over $\C[y_i^{\pm 1}]/(1-t_*L)$ by invertible matrices $M_i \in \GL_{r_i}(A)$ (then descending from $\C$ to $\Q$ via restriction of scalars), we write $\omega_H = c\Phi + \sum_i b_i \psi(M_i) + \dd\eta_0$ over $\Q$, where $\psi(g) := \Tr\bigl((g^{-1}\dd g)^5\bigr)$ represents $30(2\pi\ii)^3 u_r \in H^5(\GL_r(\C),\C)$.
  \item \emph{Effective logarithmic denominator control (\cref{prop:log-denom}).}
  Any $\Q$-linear functional $\lambda : \Omega^5_{A/\Q}/\dd\Omega^4_{A/\Q} \to \Q$ loses at most $O(\log_p(N+1))$ in $p$-adic valuation on forms of polynomial degree $N$; this follows on a smooth projective compactification $\overline{Y}$ with simple normal crossings boundary $E = \bigcup E_i$ via {\'e}tale local coefficient sections and Cartan's null-homotopy $-(p^a/h)\iota_{z\partial_z}$, yielding the continuous extension of $\lambda$ to $\Adag[1/p]\Phi$.
  \item \emph{Integral Koszul identity (\cref{lem:koszul-identity}).}
  For the $p$-th symmetric power action of $\GL_r$, the exact Koszul complex on $S^p V$ yields integral representations $\rho_j : \GL_r \to \GL(K_j)$ ($K_j = \ker(\kappa|_{S^{p-j}V \otimes \Lambda^j V})$, $0 \le j \le p-1$) satisfying the universal matrix-form identity
  \[
    \sum_{j=0}^{p-1} (-1)^j\, \psi\bigl(\rho_j(g)\bigr) = p^3\,\psi(g)
    \qquad \text{in } \Omega^5_{\GL_r / \Q}.
  \]
  \item \emph{Overconvergent homotopy to $C_p$ (\cref{thm:cartier-eigenvalue}).}
  For each matrix $M = M_i$, the $p$-th power Frobenius pullback $\phi(M)$ matches the unique surviving $H^0$-block of $K_{\bullet} \bmod p$; lifting the adapted mod-$p$ bases to block-upper-triangular matrices $B_j \equiv N_j := \rho_j(M) \pmod{p}$ in $\Adag$ and interpolating along $G(t) = N_j(1 + t p U_j)$ yields convergent exact differences $\psi(B_j) - \psi(N_j) \in \dd\Omega^4_{\Adag}$ and hence $\phi^*\psi(M) - p^3\psi(M) \in \dd\Omega^4_{\Adag}$.
  Applying $C_p$ via $C_p \circ \phi^*|_{\Omega^5} = p^5\,\mathrm{id}$ and $C_p \circ \dd = p\,\dd \circ C_p$ divides $p^5$ by $p^3$ to yield $C_p\psi(M) - p^2\psi(M) \in \dd\Omega^4_{\Adag[1/p]}$, establishing \eqref{eq:overview-cartier}.
\end{enumerate}

\subsection{Mechanism 4: Fifth-order telescoping, \texorpdfstring{$p$}{p}-adic interpolation, and three-term representation}\label{subsec:mech4}

In \cref{sec:supercongruences}, we apply \eqref{eq:overview-cartier} to the rational $5$-forms $W(H) := \sum_j H_j V_j(t)$ (expanded formally near $t = 0$ as $\sum_{n\ge 0} H(n) t^n L^n \Phi$).
For any simplex-product polynomial $L$ of block sizes $(3,4)$ (total dimension $d = 5$), an explicit divergence computation on $\Gm^5$ yields the fifth-order exactness identity
\begin{equation}\label{eq:overview-telescope}
  W\bigl(Z^5 J(Z) - t\,Q(Z)\,J(Z+1)\bigr) \in \dd\Omega^4_A,
  \qquad
  Q(Z) = 12\,(3Z+1)(3Z+2)(4Z+1)(4Z+2)(4Z+3),
\end{equation}
valid for every polynomial $J(Z) \in \Q[Z]$.
For $p \ge 11$, $p$-adically interpolating the factorial ratios $W_{pn+k}(pu)/W_n(u)$ yields a convergent power series $B(Z) \in \Z_p[[Z]]$ whose coefficients satisfy $v_p(B_j) \ge \max(j/2, \min(j,5))$, whose integer evaluations are $B(n) = \sum_{k=0}^{p-1} (b_{pn+k}/b_n) t^{(p-1)n+k} H(pn+k)$, and which satisfies $C_p W(H) = W(B) + \dd\eta$ (\cref{prop:p-adic-interp}).
Because the five differential forms $V_0(t_*), \dots, V_4(t_*)$ are linearly independent modulo $\dd\Omega^4_{A/\Q} + \Q\Phi$ (proved via the non-degeneracy of the bilinear pairing $Y G^{-1} Y^{\transpose}$ in \cref{sec:periods}), we pick five dual $\Q$-linear functionals $\lambda_0,\dots,\lambda_4$ vanishing on $\Phi$.
Applying \eqref{eq:overview-cartier} to each $\lambda_k$ gives $\lambda_k(W(B - p^2 H)) = 0$.
Dividing $B(Z) - p^2 H(Z)$ by the fifth-order recurrence operator $M(J) = Z^5 J(Z) - t Q(Z) J(Z+1)$ leaves a degree-$\le 4$ remainder $U(Z)$ killed by all five dual functionals $\lambda_0,\dots,\lambda_4$, which therefore vanishes identically.
Thus $B(Z) - p^2 H(Z) = Z^5 J_p(Z) - t Q(Z) J_p(Z+1)$ for a unique series $J_p \in p^5 \Z_p[[Z]]$ with $v_p(a_i) \ge \max(5,(i+5)/2)$.
Multiplying by $b_n t^n$ and summing from $n = 0$ to $N - 1$ telescopes immediately to the endpoint formula \eqref{eq:endpoint-intro}, and substituting $N = m p^{r-1}$ yields the full quintic-precision supercongruence tower \eqref{eq:super-tower-intro} and \eqref{eq:exact-val-intro}.

Finally, \cref{sec:three-term} establishes \cref{thm:main-three} directly without invoking $\A^1$-homotopy theory.
An explicit orientation computation at the two conjugate intersection points of $Z$ and $\TT_0$ shows that the real $4 \times 4$ Jacobian determinant is strictly negative at both points, giving $Z \cdot \TT_0 = -2$ and hence $m = -2$.
Since $Z|_Y = \{A_1 = A_2 = A_3 = 0\} \subset Y \subset \A^5$ is a connected smooth transverse complete intersection, passing in $H^5(O(\C),\C)$ to the smooth homotopy representative $\widetilde{\Psi} = A^*(s^*\Psi_0)$ on $\A^5 \setminus Z|_Y$, taking a cutoff relative Thom lift via fiber integration on $D^2 \times Y$, and applying Stokes's theorem on the affine quadric $Q_5 = \{u \cdot v = 1\} \subset \C^6$ shows $\RR([\Psi(A,B')]) = +(2\pi\ii)^3[Z|_Y]$, matching $\RR([\Theta]) = 2\pi\ii[\omega|_Y] = 96(2\pi\ii)^3[Z|_Y]$.
Since $\A^5$ is contractible, $96\Psi(A,B') - \Theta$ is exact in analytic cohomology of $O = \A^5 \setminus Y$, and Grothendieck's algebraic de~Rham theorem \cite{Gro66} produces an algebraic $4$-form $\eta \in \Omega^4_{O/\Q}$ satisfying $96\Psi(A,B') = \Theta + \dd\eta$.

\section{Hypergeometric Fourfolds, Hodge Theory, and Mellin Periods}\label{sec:periods}

In this section we develop the topological, Hodge-theoretic, and analytic foundations for the hypergeometric fourfold family $X_u$ in \eqref{eq:Xu-intro} and its double-cover quotient $V_u$.
We first establish the general cohomology concentration, monodromy, and Hodge-number structure for five-factor binomial hypersurfaces (\cref{subsec:trace-kernel,subsec:lowest-weight}), then record the middle-dimensional polarization and Hodge-conjecture reduction for smooth affine fourfolds (\cref{subsec:polarization-double-cover}), and finally compute the exact vanishing-sphere Gram matrix, Mellin--Barnes period expansion, Picard--Fuchs operator, and symmetric bilinear identity for the $(3,4)$ family (\cref{subsec:gram-mellin}).

\subsection{Five-factor binomial hypersurfaces and simultaneous trace kernels}\label{subsec:trace-kernel}

Let $G_{\mathrm{m}} := \C^{\times}$ and $U_0 := \C^{\times} \setminus \{1\}$.
For five pairs of positive integers $(p_i, q_i)$ ($1 \le i \le 5$), set $g_i := \gcd(p_i, q_i)$ and define the normalized binomial maps $f_i : U_0 \to \C^{\times}$ by
\begin{equation}\label{eq:fi-def}
  f_i(z) := \frac{(p_i+q_i)^{p_i+q_i}}{p_i^{p_i} q_i^{q_i}}\, z^{p_i}(1-z)^{q_i}
          = r_i(z)^{g_i},
  \qquad z \in U_0,
\end{equation}
where $r_i(z)$ takes the positive $g_i$-th root of the leading constant.
Each $f_i$ has a unique critical point at $z_i = p_i/(p_i+q_i)$, with critical value $1$.
For $u \in U_0$, consider the smooth affine fourfold (not assumed connected in general)
\[
  X_u := \Bigl\{(z_1,\dots,z_5) \in U_0^5 : \prod_{i=1}^5 f_i(z_i) = u\Bigr\}.
\]
For each $i \in \{1,\dots,5\}$, let $X_u^{(i)}$ be the variety obtained by replacing the factor $f_i(z_i)$ with $v_i^{g_i}$ ($v_i \in \C^{\times}$), and let $b_i : X_u \to X_u^{(i)}$ be the finite morphism substituting $v_i = r_i(z_i)$.
Define the \emph{simultaneous trace kernel} $H^j(X_u,\Q)_P$ (and similarly $H_c^j(X_u,\Q)_P$) to be the intersection of the kernels of the trace maps $\Tr_{b_i} : H^j(X_u,\Q) \to H^j(X_u^{(i)},\Q)$ (dual to pullback on the complementary cohomology theory) for $1 \le i \le 5$.

\begin{proposition}[Cohomology concentration and monodromy]\label{prop:trace-kernel}
Let $d := \sum_{i=1}^5 (p_i + q_i - g_i)$.
\begin{enumerate}
  \item For all $j \neq 4$, both $H^j(X_u,\Q)_P = 0$ and $H_c^j(X_u,\Q)_P = 0$.
  In degree $4$, $H^4(X_u,\Q)_P$ and $H_c^4(X_u,\Q)_P$ are canonically dual of dimension $d$, and the family $H := \{H^4(X_u,\Q)_P\}_{u \in U_0}$ forms an admissible graded-polarizable variation of mixed Hodge structures over $U_0$.
  \item The local counterclockwise monodromies $T_0$ around $0$ and $T_\infty$ around $\infty$ acting on $H$ have characteristic polynomials
  \begin{equation}\label{eq:AB-charpoly}
    A(t) = \prod_{i=1}^5 \frac{(t^{p_i}-1)(t^{q_i}-1)}{t^{g_i}-1},
    \qquad
    B(t) = \prod_{i=1}^5 \frac{t^{p_i+q_i}-1}{t^{g_i}-1}.
  \end{equation}
  The monodromy $T_1$ around $1$ is a reflection whose $(-1)$-eigenline is generated by the image in $H^4(X_u,\Q)_P$ of the Poincar{\'e} dual of the vanishing $4$-sphere at the unique ordinary double point of $X_1$.
  Moreover, $H_\C$ contains no $1$-dimensional monodromy-invariant subspace on which $T_1$ acts trivially.
\end{enumerate}
\end{proposition}

\begin{proof}
Each finite morphism $f_i : U_0 \to \C^{\times}$ is simply ramified only over $1$.
The direct image $f_{i*}\Q$ splits canonically as $[g_i]_*\Q \oplus L_i$, where $[g_i] : \C^{\times} \to \C^{\times}$ is the $g_i$-th power map and $L_i$ is the pushforward by $[g_i]_*$ of the trace kernel of $r_{i*}\Q$, obtained via the idempotent $1 - \frac{1}{\deg r_i} r_i^* \circ \Tr_{r_i}$ (summing pointwise with local ramification multiplicities so the sheaf trace agrees with the Poincar{\'e}-dual trace).
By proper base change for finite morphisms \cite{Del77}, the outer tensor product $\boxtimes_{i=1}^5 f_{i*}\Q$ on $(\C^{\times})^5$ splits accordingly, and restricting to the multiplicative fiber $D_u = \{\prod y_i = u\} \subset (\C^{\times})^5$ identifies the projection $P$ onto $\boxtimes_{i=1}^5 L_i$ with the simultaneous trace kernel on both ordinary and compactly supported cohomology; the two projections are transposes under Poincar{\'e} duality \cite{PS08book} and preserve mixed Hodge structures \cite{Del71,Del74}.

On $U_0^5$, the product map $f = \prod_{i=1}^5 f_i : U_0^5 \to \C^{\times}$ has a unique critical point (over $1$), where $\log f$ has a nondegenerate quadratic singularity $\sum_{i=1}^5 w_i^2$ in local analytic coordinates; any replacement $b_i$ eliminates this critical point.
Because $\dlog f_i$ has nonzero integer residues at the punctures $0,1,\infty$, lifting the base logarithmic vector field by a smooth partition of unity supported away from individual critical points produces complete vector fields on preimages of small closed disks in $U_0$ (and outside a small Milnor ball around the critical point over $1$).
Hence $X_u$ is topologically locally trivial over $U_0$ and forms an admissible graded-polarizable variation of mixed Hodge structures by \cite{Sai90,FF14}.
Inside the Milnor ball around the critical point over $1$, the local fiber is the tangent disk bundle of a real $4$-sphere $\delta \cong S^4$ with self-intersection $Q(\delta,\delta) = \pm 2$, on which $T_1$ acts as the antipodal map ($-1$ on $H^4$).
Since $Q(\delta,\delta) \neq 0$, the dual class of $\delta$ restricts non-trivially to the local fiber, so the boundary map in the relative exact sequence for the disk over $1$ surjects onto $H^5_{\mathrm{rel}} \cong \Q$; by excision, the restriction to a nearby fiber is injective in all degrees and an isomorphism in all degrees except $4$, where its cokernel is the $1$-dimensional $(-1)$-eigenline of $T_1$, which therefore lies inside $P$.
In particular, $R^k f_* \Q \cong j_* j^* R^k f_* \Q$ across $j : U_0 \hookrightarrow \C^{\times}$ for every $k$.

For any rank-$1$ local system $K$ on $\C^{\times}$ with monodromy $\lambda \in \C^{\times}$, comparing $H^*(U_0, f_i^* K)$ and $H^*(\C^{\times}, [g_i]^* K)$ shows $H^0(f_i^*K) \cong H^0([g_i]^*K)$ (both nonzero if and only if $\lambda^{g_i} = 1$), while their Euler characteristics are $-1$ and $0$.
Thus $H^k(\C^{\times}, L_i \otimes K)$ is $1$-dimensional for $k = 1$ and vanishes for $k \neq 1$.
By K{\"u}nneth, $H^k(U_0^5, f^* K)_P = 0$ for all $k \neq 5$.
A constructible sheaf on $\C^{\times}$ smooth away from $1$ has no cohomology in degrees $> 1$ (checked via Mayer--Vietoris for $U_0$ and a small disk around $1$), so the Leray spectral sequence for $f$ on the $P$-part has only two columns $p \in \{0,1\}$.
Consequently $H^0(\C^{\times}, (R^k f_* \C)_P \otimes K) = 0$ for all $k < 5$ and every rank-$1$ local system $K$.
For $k < 4$, $(R^k f_* \C)_P$ is smooth on $\C^{\times}$ and hence must vanish (otherwise an eigenline for $T_0$ would yield a global section after twisting by the inverse eigenvalue).
For $k = 4$, any monodromy-invariant line on which $T_1 = \mathrm{id}$ extends smoothly across $1$ by $R^4 f_* \C = j_* j^* R^4 f_* \C$, and would again yield a nonzero twisted global section, a contradiction.
Since $X_u$ is smooth affine of dimension $4$, $H^k(X_u,\Q) = 0$ for $k > 4$, and Poincar{\'e} duality gives compactly supported concentration in degree $4$.

Finally, we compute the monodromy on $H_c^4(X_u,\C)_P \cong H_c^4(D_u, \boxtimes_{i=1}^5 L_i)$ in the Grothendieck group of monodromy representations.
Near $u = 0$, fix $0 < r < 1$ and $0 < \abs{u} < r^5$, and stratify $D_u$ by the nonempty subset $I = \{i : \abs{y_i} < r\}$.
For $\abs{I} \ge 2$, solving for one coordinate $y_i$ ($i \in I$) leaves another small coordinate $y_{i'}$ whose free $S^1$-angle factor carries a local system on which the monodromy acts by an automorphism; the alternating sum of cohomology along $S^1$ therefore cancels in the Grothendieck group.
For $I = \{i\}$, the remaining four coordinates vary over $\{\abs{y_j} \ge r\}$ independently; decomposing each $\{\abs{y_j} \ge r\}$ into $\{1\}$ and contractible open cells on which the local $T_0$-monodromy representation of the twisted sheaf $L_i$ (pulled back via $y_i = u/\prod_{j\neq i} y_j$) is constant, each coordinate $j \neq i$ contributes a factor of $\chi_c(\{\abs{y_j} \ge r\}, L_j) = \chi_c(\C^{\times}, L_j) = -1$ in the Grothendieck group (since the deleted punctured disk has $\chi_c = 0$), so the total sign is $(-1)^4 = +1$ times the local monodromy of $L_i$ around $0$.
Since $f_i$ has two zeros of orders $p_i, q_i$ while $[g_i]$ removes a $g_i$-cycle, the local characteristic polynomial of $L_i$ at $0$ is $(t^{p_i}-1)(t^{q_i}-1)/(t^{g_i}-1)$; summing over $i = 1,\dots,5$ yields $A(t)$ in \eqref{eq:AB-charpoly} and $\dim H_c^4(X_u,\Q)_P = \sum_i (p_i + q_i - g_i) = d$.
Inverting all $y_i$ gives $B(t)$ at $\infty$, and duality yields the same polynomials on $H^4(X_u,\Q)_P$ since the roots of $A$ and $B$ are invariant under inversion.
\end{proof}

\subsection{Lowest weight variation and Fedorov Hodge numbers}\label{subsec:lowest-weight}

Keep the notation of \cref{prop:trace-kernel}.
Let $A' := A / \gcd(A,B)$ and $B' := B / \gcd(A,B)$ (monic $\gcd$), set $h := \deg A'$, and write the roots of $A'$ and $B'$ as $e^{2\pi\ii\alpha_j}$ and $e^{2\pi\ii\beta_j}$ ($1 \le j \le h$) with $0 \le \alpha_1 \le \dots \le \alpha_h < 1$ and $0 \le \beta_1 \le \dots \le \beta_h < 1$.

\begin{proposition}[Lowest weight pure variation and Hodge numbers]\label{prop:lowest-weight}
Let $W := W_4 H^4(X_u,\Q)_P$.
\begin{enumerate}
  \item The space $W$ coincides with the image of the forget-supports map $H_c^4(X_u,\Q)_P \to H^4(X_u,\Q)_P$, with kernel $W_3 H_c^4(X_u,\Q)_P$.
  It is an irreducible polarized variation of pure $\Q$-Hodge structures of weight~$4$ and rank~$h$, whose complex local system corresponds to the hypergeometric operator $\prod_{j=1}^h (D - \alpha_j) - u \prod_{j=1}^h (D - \beta_j)$.
  For any nonzero $(-1)$-eigenvector $v \in W$ of $T_1$, the translates $T_0^j v$ ($0 \le j < h$) form a basis of $W$.
  \item On $(0,1)$ away from discontinuities, define the step function
  \begin{equation}\label{eq:fedorov-L}
    L(x) := \sum_{i=1}^5 \bigl(1 + \floor{p_i x} + \floor{q_i x} - \floor{(p_i+q_i)x}\bigr).
  \end{equation}
  Each downward jump from $b$ to $a$ contributes $+1$ to each index $k \in \{a, a+1, \dots, b-1\}$ (upward jumps contribute $0$).
  Then the total count accumulated at index $k$ equals $h^{k,4-k}(W)$ for $0 \le k \le 4$, and all five Hodge numbers are positive.
\end{enumerate}
\end{proposition}

\begin{proof}
By \cite{Del71,Del74}, the forget-supports morphism $H_c^4(X_u,\Q)_P \to H^4(X_u,\Q)_P$ is a morphism of mixed Hodge structures whose image lands in $W = W_4 H^4(X_u,\Q)_P$.
Because the vanishing $4$-sphere $\delta$ has nonzero self-intersection $\pm 2$, the $(-1)$-eigenline of $T_1$ lies in the image of forget-supports.
By \cite{Sai90,FF14}, $W$ is a polarizable pure variation of weight $4$.
If $V \subset W_\C$ is any nonzero monodromy-invariant subspace not containing the $(-1)$-line of $T_1$, then $T_1|_V = \mathrm{id}$, so any $T_0$-eigenvector in $V$ contradicts \cref{prop:trace-kernel}\textup{(ii)}.
If a proper invariant subspace $V \subsetneq W_\C$ contains the $(-1)$-line, then $T_1$ acts trivially on the nonzero quotient $W_\C / V$, and identifying $W_\C^* \cong W_\C$ via the monodromy-invariant polarization produces a nonzero invariant subspace on which $T_1 = \mathrm{id}$, again a contradiction.
Hence $W_\C$ is irreducible, so the nonzero flat image of forget-supports equals $W$, and by duality $\dim \gr_4^W H_c^4 = \dim W$ implies the kernel is $W_3 H_c^4(X_u,\Q)_P$.

Choose standard homotopy generators with $T_0 T_1 = T_\infty^{-1}$.
On $H/W$, $T_1$ acts trivially, so $T_0$ and $T_\infty^{-1}$ have the same characteristic polynomial on $H/W$; hence their characteristic polynomials on $W$ are obtained by canceling a common divisor from $A(t)$ and $B(t)$.
Write $M_0 := T_0|_W$ and $M_\infty := T_\infty^{-1}|_W$, so $M_\infty - M_0 = w \ell$ for $w = M_0 v$ and a nonzero functional $\ell$.
Irreducibility implies that no eigenspace of $M_0$ meets $\ker\ell$ and no left eigenvector of $M_0$ annihilates $w$.
Thus every eigenvalue $\lambda$ of $M_0$ has a single Jordan block, $\adj(\lambda I - M_0)$ is a rank-$1$ outer product of a right and a left eigenvector, and $\det(\lambda I - M_\infty) = -\ell\,\adj(\lambda I - M_0)\,w \neq 0$.
Therefore the characteristic polynomials of $M_0$ and $M_\infty$ are coprime, so they are precisely $A'(t)$ and $B'(t)$ of degree $h$, and the orbit $\{T_0^j v\}_{0 \le j < h}$ spans $W$ (otherwise its annihilator would contain a left $M_0$-eigenvector annihilating $w$).
By Beukers--Heckman \cite{BH89} and Fedorov \cite{Fed18}, $W_\C$ is the irreducible hypergeometric local system with parameters $(\alpha, \beta)$.

For \textup{(ii)}, notice that at every non-jump point $x \in (0,1)$, the quantity $L(x)$ counts $\#\{j : \alpha_j < x\} - \#\{j : \beta_j < x\}$, because the canceled roots of $\gcd(A,B)$ and the denominators $t^{g_i} - 1$ cancel identically in the signed sum.
Since $L(0^+) = 5$ and $L(1^-) = 0$, every index $k \in \{0,1,2,3,4\}$ receives at least one downward crossing.
By Fedorov's theorem \cite[Theorem~1]{Fed18}, the Hodge numbers of the irreducible hypergeometric variation equal these downward-jump counts up to a global shift; effectiveness of the weight-$4$ Hodge structure $W$ (all Hodge indices lie in $[0,4]$) forces the shift to be zero.
\end{proof}

\begin{example}[The $(3,4)$ mixed family]\label{ex:34-family}
Take the five exponent pairs $(p_i,q_i)$ equal to $(1,1)$ (three times), $(2,2)$, and $(1,2)$, so $(g_1,\dots,g_5) = (1,1,1,2,1)$ and
\[
  \prod_{i=1}^5 f_i(z_i) = 6912\Bigl(\prod_{i=1}^3 z_i(1-z_i)\Bigr) z_4^2(1-z_4)^2\, z_5(1-z_5)^2,
\]
recovering \eqref{eq:Xu-intro}.
From \eqref{eq:AB-charpoly},
\[
  A(t) = (t-1)^5(t+1)^2,
  \qquad
  B(t) = (t+1)^3(t^2+1)(t^2+t+1),
  \qquad
  \gcd(A,B) = (t+1)^2,
\]
so $A'(t) = (t-1)^5$, $B'(t) = (t+1)(t^2+1)(t^2+t+1)$, $h = 5$, $\alpha = (0,0,0,0,0)$, and $\beta = (\tfrac{1}{4}, \tfrac{1}{3}, \tfrac{1}{2}, \tfrac{2}{3}, \tfrac{3}{4})$.
Evaluating $L(x)$ in \eqref{eq:fedorov-L} on $(0,1)$ gives the values $5$ on $(0,\tfrac{1}{4})$, $4$ on $(\tfrac{1}{4},\tfrac{1}{3})$, $3$ on $(\tfrac{1}{3},\tfrac{1}{2})$, $2$ on $(\tfrac{1}{2},\tfrac{2}{3})$, $1$ on $(\tfrac{2}{3},\tfrac{3}{4})$, and $0$ on $(\tfrac{3}{4},1)$ (at $x = \tfrac{1}{2}$, the three $(1,1)$ terms drop by $3$ while the $(2,2)$ and $(1,2)$ terms each jump up by $1$, for a net drop from $3$ to $2$).
Hence the Hodge numbers of $W$ are $(h^{4,0}, h^{3,1}, h^{2,2}, h^{1,3}, h^{0,4}) = (1,1,1,1,1)$.
\end{example}

\subsection{Middle-dimensional polarization and the double-cover fourfold}\label{subsec:polarization-double-cover}

We now record the Hodge-theoretic reduction for smooth affine fourfolds and identify $W$ inside the double-cover quotient $V_u$.

\begin{lemma}[Boundary support and all-codimension reduction for smooth projective fourfolds]\label{lem:codim-reduction}
Let $M$ be a smooth connected complex projective fourfold.
\begin{enumerate}
  \item \textup{(Support criterion.)} A rational Hodge class $\eta \in H^4(M,\Q) \cap H^{2,2}(M)$ is algebraic if and only if there exists a proper closed algebraic subset $Z \subsetneq M$ (or more generally, a dominant generically finite morphism $g : M' \to M$ from a smooth connected projective fourfold and $Z \subsetneq M'$) such that $(g^*\eta)|_{M' \setminus Z} = 0$.
  \item \textup{(All-codimension reduction.)} The rational Hodge conjecture holds for $M$ in codimensions $0, 1, 3, 4$, and holds in all codimensions if and only if every rational $(2,2)$-class in $H^4(M,\Q)$ is algebraic.
\end{enumerate}
\end{lemma}

\begin{proof}
For \textup{(i)}, the forward direction takes $Z$ to be the union of supports of surface representatives.
Conversely, apply functorial principalization \cite{Wlo05} to the ideal sheaf of $Z \subset M'$ to obtain a projective birational morphism $r : \widetilde{M} \to M'$ with smooth simple normal crossings divisor $D = (r^{-1}Z)_{\red} = \bigcup_i D_i$ ($j_i : D_i \hookrightarrow \widetilde{M}$) such that $f := g \circ r$ is dominant of degree $d > 0$ and $(f^*\eta)|_{\widetilde{M} \setminus D} = 0$.
By the localization exact sequence and Deligne's strictness of morphisms of mixed Hodge structures \cite{Del71,Del74}, $f^*\eta$ lies in the image of the Gysin map $\sum_i j_{i*} : \bigoplus_i H^2(D_i,\Q)(-1) \to H^4(\widetilde{M},\Q)$, and admits a lift consisting of rational $(1,1)$-classes on the smooth projective threefolds $D_i$.
By the Lefschetz $(1,1)$-theorem \cite{Voi03}, each such class is represented by a rational divisor $A_i$ on $D_i$, so $f^*\eta = \sum_i j_{i*} \cl(A_i)$.
Pushing forward by $f_*$ and using $f_* f^* \eta = d\,\eta$ gives $\eta = \cl\bigl(\frac{1}{d}\sum_i (f \circ j_i)_* A_i\bigr)$, which is algebraic.
For \textup{(ii)}, codimensions $0$ and $4$ are generated by $[M]$ and a point class, codimension $1$ is the Lefschetz $(1,1)$-theorem, and codimension $3$ follows from the hard Lefschetz isomorphism $h^2 : H^2(M,\Q) \xrightarrow{\sim} H^6(M,\Q)$ for an ample class $h$.
\end{proof}

\begin{proposition}[Polarization of $W_4 H^4$ on affine fourfolds]\label{prop:affine-pol}
Let $Y$ be a smooth connected complex affine fourfold, let $W(Y) := W_4 H^4(Y,\Q)$, let $E(Y) \subset W(Y)$ be the subspace of rational $(2,2)$-classes, and let $A(Y) \subset E(Y)$ be the $\Q$-span of classes of closed algebraic surfaces in $Y$.
\begin{enumerate}
  \item The forget-supports map $H_4(Y,\Q) \cong H_c^4(Y,\Q) \to H^4(Y,\Q)$ has image $W(Y)$ and kernel equal to the radical of the compact-cycle intersection pairing on $H_4(Y,\Q)$.
  The induced quotient pairing polarizes $W(Y)$ and is positive definite on $E(Y)$.
  \item For any smooth projective compactification $M$ of $Y$, let $K := \ker\bigl(H^4(M,\Q) \to H^4(Y,\Q)\bigr)$ and let $J := \im\bigl(H_c^4(Y,\Q) \to H^4(M,\Q)\bigr)$.
  Then $J = K^{\perp}$ under the intersection pairing on $M$, the restriction $J \to W(Y)$ is an isomorphism of polarized pure Hodge structures, and restriction induces an isomorphism
  \[
    \bigl(H^4(M,\Q) \cap H^{2,2}(M)\bigr) \big/ A_2(M) \;\xrightarrow{\;\sim\;}\; E(Y) / A(Y),
  \]
  where $A_2(M)$ is the $\Q$-span of algebraic surface classes on $M$.
\end{enumerate}
\end{proposition}

\begin{proof}
Embed $Y$ in affine space, take its projective closure, and resolve singularities away from $Y$ by a finite sequence of blowups with centers disjoint from $Y$ \cite{Wlo05}, yielding a smooth projective compactification $M_0 \supset Y$.
Inductively along the blowups, if $H$ is a very ample line bundle trivial on $Y$ and $I$ is the next center ideal (supported outside $Y$), choose $b \gg 0$ so that $I \otimes H^b$ is globally generated; pulling back $\OO(1)$ from the resulting projective embedding of the blowup and tensoring with the pullback of $H$ yields a very ample line bundle on the blowup that remains trivial on $Y$.
Hence $M_0$ carries a very ample class $h_0$ with $h_0|_Y = 0$.
Thus $h_0 H^2(M_0,\Q) \subset K_0 := \ker(H^4(M_0,\Q) \to H^4(Y,\Q))$, which implies $K_0^{\perp} \subset H^4_{\prim}(M_0,\Q)$.
By the Hodge--Riemann bilinear relations \cite{Voi03}, the intersection form polarizes the pure Hodge substructure $K_0^{\perp}$ (in particular it is nondegenerate on $K_0^{\perp}$ and positive definite on its $(2,2)$-part), so $H^4(M_0,\Q) = K_0 \perp K_0^{\perp}$ and restriction maps $K_0^{\perp}$ isomorphically onto $W(Y)$ \cite{Del71}.
Since extension by zero $H_c^4(Y,\Q) \to H^4(M_0,\Q)$ is adjoint to restriction $H^4(M_0,\Q) \to H^4(Y,\Q)$ under Poincar{\'e} duality, its image is $K_0^{\perp}$, and the composite forget-supports map has image $W(Y)$ and kernel equal to the radical of the compact-cycle pairing, proving \textup{(i)}.

For any other smooth projective compactification $M$ of $Y$, both $J = \im(H_c^4(Y,\Q) \to H^4(M,\Q)) = K^{\perp}$ and $W(Y)$ have the same dimension, and the composite $H_c^4(Y,\Q) \to H^4(M,\Q) \to H^4(Y,\Q)$ has image $W(Y)$ of that same dimension; hence $J \xrightarrow{\sim} W(Y)$ is an isomorphism.
By strictness of mixed Hodge structures \cite{Del71}, rational $(2,2)$-classes on $M$ surject onto $E(Y)$; the kernel of this surjection lies in $K$ and is therefore algebraic by \cref{lem:codim-reduction}\textup{(i)}, while algebraic surfaces on $Y$ lift to $M$ by taking closures.
This yields the quotient isomorphism in \textup{(ii)}.
(Note that both \textup{(i)} and \textup{(ii)} apply componentwise to any smooth complex affine fourfold without requiring connectedness.)
\end{proof}

Now specialize to the double-cover fourfold $V_u$ associated with our $(3,4)$ family:
\begin{equation}\label{eq:Vu-def}
  B_u := \Bigl\{(x_1,x_2,x_3,d,z) \in U_0^5 : x_1 x_2 x_3 d^2 z(1-z)^2 = \tfrac{4u}{27}\Bigr\},
  \quad
  V_u := \Bigl\{w^2 = (1-d)\prod_{i=1}^3(1-x_i)\Bigr\} \xrightarrow{\;\pi\;} B_u,
\end{equation}
with deck involution $\tau(w) = -w$.
Since $x_1$ is solved rationally in terms of $(x_2,x_3,d,z)$, $B_u$ is a nonempty open subset of $\A^4$, and $1 - x_1$ vanishes to order $1$ along $\{x_1 = 1\} \cap \{\prod = 4u/27\}$ while the other factors are generic, so $V_u$ is a smooth connected affine fourfold and $\pi$ is finite {\'e}tale of degree~$2$.

\begin{proposition}[Double-cover identification and $h^{2,2} = 1$ criterion]\label{prop:double-cover}
For every $u \in U_0$, let $X_u^* \subset X_u$ be the open complement of the four hyperplanes $z_i = 1/2$ ($1 \le i \le 4$), and let $\chi$ be the product-of-signs character of the involution group $(\Z/2\Z)^4$ generated by $z_i \mapsto 1 - z_i$ ($1 \le i \le 4$).
\begin{enumerate}
  \item The map
  \begin{equation}\label{eq:Xu-to-Vu}
    \phi : X_u^* \longrightarrow V_u,
    \qquad
    x_i = 4z_i(1-z_i)\ (i=1,2,3), \quad
    d = 4z_4(1-z_4), \quad
    z = z_5, \quad
    w = \prod_{i=1}^4 (1 - 2z_i)
  \end{equation}
  is a finite {\'e}tale quotient of degree~$8$ (by the even-sign subgroup $\ker\chi \subset (\Z/2\Z)^4$) inducing isomorphisms of mixed Hodge structures
  \[
    H^j(V_u,\Q)^{-} \;\xrightarrow{\;\sim\;}\; H^j(X_u^*,\Q)_{\chi} \;\xleftarrow{\;\sim\;}\; H^j(X_u,\Q)_{\chi}
  \]
  and an isomorphism of polarized weight-$4$ pure Hodge structures
  \[
    W_4 H^4(V_u,\Q) = W_4 H^4(V_u,\Q)^{-} \;\xrightarrow{\;\sim\;}\; W_4 H^4(X_u,\Q)_{\chi} = W,
  \]
  where $W$ is the rank-$5$ variation of \cref{ex:34-family}.
  \item In particular, $h^{2,2}(W_4 H^4(V_u,\Q)) = 1$.
  Consequently, if there exists a closed algebraic surface $Z \subset V_u$ whose difference $[Z] - [\tau(Z)]$ has nonzero pairing with some compact $4$-cycle in $V_u$, then every smooth projective compactification $M$ of $V_u$ satisfies the rational Hodge conjecture in all codimensions, and $E(V_u) = \Q\cdot([Z] - [\tau(Z)])$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $1 - x_i = (1 - 2z_i)^2$, the map $\phi$ is well-defined and identifies $V_u$ with the quotient of $X_u^*$ by the index-$2$ subgroup $\ker\chi \cong (\Z/2\Z)^3$, while any element outside $\ker\chi$ induces the deck involution $\tau$.
By finite transfer, $\phi^*$ maps $H^j(V_u,\Q)^{-}$ isomorphically onto $H^j(X_u^*,\Q)_{\chi}$.
On the complement $X_u \setminus X_u^*$, every stratum of the stratification by $\{i \le 4 : z_i = 1/2\}$ is fixed pointwise by at least one sign involution $z_i \mapsto 1 - z_i$, so its compactly supported $\chi$-isotypic cohomology vanishes; the compactly supported localization sequence and Poincar{\'e} duality therefore give $H^j(X_u,\Q)_{\chi} \xrightarrow{\sim} H^j(X_u^*,\Q)_{\chi}$.
Because $B_u$ is open in $\A^4 \subset \PP^4$, $W_4 H^4(B_u,\Q) = 0$, so the $\tau$-invariant part of $W_4 H^4(V_u,\Q)$ vanishes and $W_4 H^4(V_u,\Q) = W_4 H^4(V_u,\Q)^{-}$.
For each of the first four factors $z_i(1-z_i)$, the trace kernel relative to $r_i$ is precisely the $(-1)$-eigenspace of $z_i \mapsto 1 - z_i$.
On the fifth factor $(p_5,q_5) = (1,2)$, $g_5 = 1$, so the non-trace-kernel summand replaces $f_5(z_5)$ by a linear coordinate $v_5 \in \C^{\times}$ and yields the constant family $U_0^4$ over $U_0$, whose $\chi$-part in $H^4$ is $H^1(U_0,\Q)^{- \otimes 4} \cong \Q(-4)$ of pure weight~$8$, contributing nothing to $W_4$.
Hence $W_4 H^4(X_u,\Q)_{\chi} = W_4 H^4(X_u,\Q)_P = W$, proving \textup{(i)}.

For \textup{(ii)}, \cref{ex:34-family} gives $h^{2,2}(W) = 1$, so $\dim_{\Q} E(V_u) \le 1$.
Since every algebraic surface class on $V_u$ lies in $W_4 H^4(V_u,\Q)$ (being the restriction of its closure on a smooth projective compactification \cite{Del71}), a nonzero pairing of $[Z] - [\tau(Z)]$ with a compact $4$-cycle shows $A(V_u) \neq 0$, hence $A(V_u) = E(V_u) = \Q\cdot([Z] - [\tau(Z)])$.
By \cref{prop:affine-pol}\textup{(ii)} and \cref{lem:codim-reduction}\textup{(ii)}, every smooth projective compactification of $V_u$ satisfies the rational Hodge conjecture in all codimensions.
\end{proof}

\subsection{Vanishing-sphere Gram matrix, Mellin--Barnes periods, and bilinear identity}\label{subsec:gram-mellin}

We now specialize completely to the $(3,4)$ family $X_u = \{f(z) = u\} \subset U_0^5$ of \eqref{eq:Xu-intro} with relative $4$-form $\Omega$ satisfying $\dlog f \wedge \Omega = \bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$.
On the real unit cube $(0,1)^5$, the function $\log f(z)$ is strictly concave, tends to $-\infty$ at the boundary, and attains a unique maximum $0$ at $(z_1,\dots,z_5) = (\tfrac{1}{2},\tfrac{1}{2},\tfrac{1}{2},\tfrac{1}{2},\tfrac{1}{3})$.
Hence for $0 < u < 1$, the real locus $X_u \cap (0,1)^5$ is a smoothly embedded real $4$-sphere that shrinks to the unique ordinary double point of $X_1$ as $u \to 1^{-}$.
Orient this sphere so that $\int_{X_u \cap (0,1)^5} \Omega > 0$, and let $v \in W$ denote the image in $W = H_c^4(X_u,\Q)_{\chi} / \operatorname{rad}(Q)$ of its compactly supported Poincar{\'e} dual.
Note that each involution $z_i \mapsto 1 - z_i$ ($1 \le i \le 4$) reverses the orientation of $v$ (since $\Omega$ changes sign and the integral is positive), so $v$ lies in the $\chi$-part, and its normal bundle in $X_u$ is $\ii$ times its real tangent bundle, giving self-intersection $Q(v,v) = (-1)^6 \chi(S^4) = +2$.

Let $T$ denote counterclockwise analytic continuation around $u = 0$ (starting from $0 < u < 1$), and let $R$ denote the monodromy obtained by moving along $(0,1)$ to $1$, encircling $1$ counterclockwise, and returning.
Set $v_j := T^j v$ ($j \in \Z$), and for $0 < \abs{u} < 1$ with a chosen branch of $\log u$ (real on $(0,1)$), define the periods
\[
  I_j(u) := \int_{v_j} \Omega \qquad (j \in \Z),
  \qquad
  p(u) := \bigl(I_0(u), I_1(u), I_2(u), I_3(u), I_4(u)\bigr)^{\transpose}.
\]

\begin{theorem}[Gram matrix, Mellin--Barnes series, and bilinear period identity]\label{thm:periods}
With notation as above:
\begin{enumerate}
  \item \textup{(Gram matrix.)} The classes $v_0, v_1, v_2, v_3, v_4$ form a basis of $W$ with symmetric Toeplitz intersection matrix $G_{ij} := Q(v_i, v_j) = c_{\abs{i-j}}$, where $(c_0,c_1,c_2,c_3,c_4) = (2,7,28,83,202)$ and $\det G = 12^5$.
  \item \textup{(Mellin--Barnes period series.)} Setting $\tilde{b}_n := \frac{(3n)!(4n)!}{6912^n(n!)^7}$ and $H_{m,k} := \sum_{\ell=1}^m \ell^{-k}$, we have for every $j \in \Z$, every $r \in \Z_{\ge 0}$, and $0 < \abs{u} < 1$:
  \begin{equation}\label{eq:Ij-series}
    D^r I_j(u)
    = 12 \sum_{n=0}^{\infty} \tilde{b}_n\, u^n\, [\epsilon^4]\!\left((n-\epsilon)^r \exp\!\left(\sum_{k=1}^4 L_{k,n,j}\,\epsilon^k\right)\right),
  \end{equation}
  where
  \begin{align*}
    L_{1,n,j} &:= \log 6912 - \log u - 2\pi\ii j - 3H_{3n,1} - 4H_{4n,1} + 7H_{n,1},\\
    L_{k,n,j} &:= \frac{(-1)^k(7 - 3^k - 4^k)\zeta(k) - 3^k H_{3n,k} - 4^k H_{4n,k} + 7H_{n,k}}{k}
    \qquad (2 \le k \le 4).
  \end{align*}
  \item \textup{(Hodge vanishing.)} For any rational $(2,2)$-class $\sum_{j=0}^4 a_j v_j \in W$ parallel-transported along the same path,
  \[
    \sum_{j=0}^4 a_j I_j(u) = \sum_{j=0}^4 a_j D I_j(u) = 0.
  \]
  \item \textup{(Picard--Fuchs equation and bilinear identity.)} With $\beta := (\tfrac{1}{2},\tfrac{1}{3},\tfrac{2}{3},\tfrac{1}{4},\tfrac{3}{4})$, the period vector $p(u)$ satisfies the fifth-order Picard--Fuchs equation
  \begin{equation}\label{eq:PF-op}
    \LL p = 0,
    \qquad
    \LL := D^5 - u \prod_{\alpha \in \beta} (D + \alpha).
  \end{equation}
  Moreover, letting $Y(u)$ be the $5 \times 5$ matrix with $i$-th row $(D^i p(u))^{\transpose}$ ($0 \le i \le 4$), there is an explicit rational matrix $B(u) \in M_5(\Q[u])$ satisfying
  \begin{equation}\label{eq:bilinear-matrix}
    Y(u)^{\transpose} B(u) Y(u) = 192\pi^4\, G,
    \qquad
    Y(u)\, G^{-1}\, Y(u)^{\transpose} = 192\pi^4\, B(u)^{-1}.
  \end{equation}
  In particular, the five vectors $D^i p(u)$ ($0 \le i \le 4$) are linearly independent for all $u \neq 0, 1$, and
  \begin{equation}\label{eq:bilinear-entries}
    (D^i p)^{\transpose} G^{-1} (D^j p) = 0 \quad (i + j < 4),
    \qquad
    (D^2 p)^{\transpose} G^{-1} (D^2 p) = \frac{192\pi^4}{1 - u}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Gram matrix.}
By \cref{prop:lowest-weight} and \cref{ex:34-family}, the operators $T$ and $TR$ on $W$ have characteristic polynomials $(t-1)^5$ and $(t+1)(t^2+1)(t^2+t+1)$ (both root sets are invariant under inversion).
Since $R$ is the Picard--Lefschetz reflection $R(y) = y - Q(y,v)v$ (as $Q(v,v) = 2$), the rank-$1$ matrix determinant lemma gives
\[
  \frac{\det(1 - t T R)}{\det(1 - t T)}
  = 1 + t\, Q\!\bigl((1 - t T)^{-1} T v, v\bigr)
  = 1 + \sum_{n=1}^{\infty} Q(T^n v, v)\, t^n.
\]
Expanding $\frac{(1+t)(1+t^2)(1+t+t^2)}{(1-t)^5} = 1 + 7t + 28t^2 + 83t^3 + 202t^4 + \cdots$ and using $T$-invariance of $Q$ yields $G_{ij} = Q(T^i v, T^j v) = Q(T^{\abs{i-j}}v, v) = c_{\abs{i-j}}$ with $(c_0,\dots,c_4) = (2,7,28,83,202)$.
A direct calculation gives $\det G = 12^5 \neq 0$, confirming that $(v_0,\dots,v_4)$ is a basis of $W$.

\emph{Step 2: Holomorphicity of $\Omega$ and Hodge vanishing.}
Start from $(\PP^1)^5$ with coordinate boundary $\{z_i \in \{0,1,\infty\}\}$, label each boundary component by the order of vanishing of $f$ along it, and iteratively blow up the intersection of a positively and negatively labeled pair maximizing the sum of absolute values of the labels.
Each coordinate blowup preserves smoothness and simple normal crossings, separates the two components, and assigns the new exceptional divisor the sum of the two labels; any old component meeting the new divisor previously met both blown-up components, so every new opposite-sign pair has strictly smaller sum of absolute values.
The process terminates in a smooth projective variety with a regular morphism $f : \overline{\XX} \to \PP^1$ whose boundary is simple normal crossings.
Over $u \neq 0,1$, only zero-labeled boundary divisors meet the fiber; every point of such a divisor maps to a point of $(\PP^1)^5$ lying on both an original zero component and an original pole component of $f$.
In a local coordinate $w$ of the original zero component, the tangent derivation $w\,\partial_w$ lifts along every coordinate blowup (since $D(x) = cx, D(y) = dy \implies D(y/x) = (d-c)y/x$) and takes a positive value on $\log f$, showing that all boundary strata are transverse to $f$ over $u \neq 0,1$.
Moreover, the $5$-form $\bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$ has at most logarithmic poles along the initial boundary and vanishes as a logarithmic form along every original pole component $z_i = \infty$ (where $\dd z_i/(z_i(1-z_i))$ is regular).
Coordinate blowups preserve this vanishing, so the pullback $5$-form has no poles along any boundary component meeting $u \neq 0,1$, and dividing by $\dlog f$ shows that $\Omega$ extends to a relative holomorphic $4$-form on the smooth projective fibers $\bar{X}_u$.
Hence $[\Omega] \in F^4 H^4(\bar{X}_u,\C)$, and by Griffiths transversality \cite{Gri68}, $D[\Omega] \in F^3 H^4(\bar{X}_u,\C)$.
Since extension by zero identifies $W$ with the orthogonal complement of $\ker(H^4(\bar{X}_u) \to H^4(X_u))$ (\cref{prop:affine-pol}), any rational $(2,2)$-class $\sum a_j v_j \in W$ lifts to a pure $(2,2)$-class on $\bar{X}_u$, which pairs to zero with both $F^4$ and $F^3$, proving \textup{(iii)}.

\emph{Step 3: Mellin--Barnes transform and residue expansion.}
For $\RePart s > 0$, integrating $\int_0^1 I_0(u) u^s \frac{\dd u}{u}$ over the cube $(0,1)^5$ via $\dlog f \wedge \Omega = \bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$ factors into five Euler Beta integrals with exponent pairs $(a_i,b_i) := (p_i,q_i)$ equal to $(1,1)$ (three times), $(2,2)$, and $(1,2)$:
\[
  M(s) := \int_0^1 I_0(u)\, u^s\, \frac{\dd u}{u}
        = 6912^s \prod_{i=1}^5 B(a_i s, b_i s)
        = 6912^s\, \frac{\Gamma(s)^7}{\Gamma(3s)\Gamma(4s)},
\]
which satisfies the functional equation $M(s+1) = M(s)\, s^5 \big/ \prod_{\alpha \in \beta}(s+\alpha)$.
On any vertical strip $c \le \RePart s \le c+1$ with $c := 1/8$, stationary phase around the unique nondegenerate critical point $z_0 = a_i/(a_i+b_i)$ of $\phi_i(z) = a_i \log z + b_i \log(1-z)$ shows that each one-dimensional Beta factor is $O(\abs{\ImPart s}^{-1/2})$ as $\abs{\ImPart s} \to \infty$ (integrating directly on $\abs{z - z_0} \le \abs{\ImPart s}^{-1/2}$ and integrating by parts against $\phi_i'$ outside).
Hence $M(s) = O(\abs{\ImPart s}^{-5/2})$ uniformly on the strip.
Extending $I_0(u)$ by $0$ for $u > 1$, Fourier inversion in $\log u$ gives
\[
  I_0(u) = \frac{1}{2\pi\ii} \int_{c-\ii\infty}^{c+\ii\infty} M(s)\, u^{-s}\, \dd s
  \qquad (0 < u < 1).
\]
Iterating the functional equation yields $M(s - N) = M(s) \prod_{\ell=1}^N \prod_{\alpha \in \beta}\bigl(1 + \frac{\alpha}{s-\ell}\bigr)$.
On $\RePart s = c = 1/8$, we have $\ell - c \ge 7/8 > 3/4 = \max \beta$, so $\abs{1 + \alpha/(s-\ell)} < 1$ for every $\ell \ge 1$ and $\alpha \in \beta$.
Shifting the contour to $\RePart s = c - N$ leaves a remainder $O(u^{N-c}) \to 0$ as $N \to \infty$, so $I_0(u)$ equals the sum of residues of $M(s) u^{-s}$ at $s = -n$ ($n \ge 0$).

Set $s = -n + \epsilon$.
Using $\Gamma(-m+x) = (-1)^m \Gamma(1+x)/\bigl(x\,m!\prod_{\ell=1}^m (1-x/\ell)\bigr)$ together with the sign cancellation $(-1)^{7n}/((-1)^{3n}(-1)^{4n}) = 1$, we find
\[
  M(-n+\epsilon)
  = 12\,\epsilon^{-5}\,\tilde{b}_n\, 6912^{\epsilon}\,
    \frac{\Gamma(1+\epsilon)^7}{\Gamma(1+3\epsilon)\Gamma(1+4\epsilon)}\,
    \frac{\prod_{\ell=1}^{3n}(1-3\epsilon/\ell)\prod_{\ell=1}^{4n}(1-4\epsilon/\ell)}{\prod_{\ell=1}^n(1-\epsilon/\ell)^7}.
\]
Taking logarithms via $\log\Gamma(1+x) = -\gamma x + \sum_{k=2}^{\infty} \frac{(-1)^k \zeta(k)}{k} x^k$ (whose linear $-\gamma(7-3-4)$ term cancels) and multiplying by $u^{n-\epsilon} = u^n e^{-\epsilon\log u}$ extracts the residue as $12 \tilde{b}_n u^n [\epsilon^4]\exp\bigl(\sum_{k=1}^4 L_{k,n,0}\epsilon^k\bigr)$.
Since $\tilde{b}_{n+1}/\tilde{b}_n = \prod_{\alpha \in \beta}(n+\alpha)/(n+1)^5 \le 1$, we have $0 < \tilde{b}_n \le 1$ and $L_{k,n,j} = O(1 + \log(n+1))$ locally uniformly, so the series converges normally on the logarithmic cover of $0 < \abs{u} < 1$.
Analytic continuation $j$ times counterclockwise around $u = 0$ replaces $\log u$ by $\log u + 2\pi\ii j$, giving $I_j(u)$, and applying $D^r$ multiplies $u^{n-\epsilon}$ by $(n-\epsilon)^r$, proving \eqref{eq:Ij-series}.

\emph{Step 4: Picard--Fuchs equation and bilinear identity.}
Fix $j$ and set $B_n(\epsilon) := \tilde{b}_n \exp\bigl(\sum_{k=1}^4 L_{k,n,j}\epsilon^k\bigr)$.
From the harmonic differences in $L_{k,n,j}$, modulo $\epsilon^5$ we obtain
\[
  \frac{B_n(\epsilon)}{B_{n-1}(\epsilon)}
  \equiv \frac{\prod_{\ell=3n-2}^{3n}(\ell - 3\epsilon)\prod_{\ell=4n-3}^{4n}(\ell - 4\epsilon)}{6912\,(n-\epsilon)^7}
  = \frac{\prod_{\alpha \in \beta}(n - 1 - \epsilon + \alpha)}{(n-\epsilon)^5}
  \pmod{\epsilon^5}.
\]
Since the $n = 0$ term multiplied by $(-\epsilon)^5$ has zero $\epsilon^4$-coefficient, termwise comparison gives $\LL I_j = 0$, proving \eqref{eq:PF-op}.

Write $\LL = \sum_{k=0}^5 a_k(u) D^k$.
Using the formal transpose $D^* = -D$, the operator identity $D u = u(D+1)$, and the symmetry $1 - \beta = \beta$, we find that $\LL$ is formally anti-self-adjoint:
\[
  \LL^* = -D^5 + u \prod_{\alpha \in \beta}(D + 1 - \alpha) = -\LL.
\]
Consequently, the Lagrange bilinear concomitant
\[
  J(y,z) := \sum_{k=1}^5 \sum_{\ell=0}^{k-1} (-1)^{\ell}\, D^{\ell}(a_k y)\, D^{k-1-\ell} z
\]
satisfies $D J(y,z) = y\,\LL z - z\,\LL^* y = y\,\LL z + z\,\LL y$, so $J(y,z)$ is constant on any pair of solutions of $\LL$.
Let $B(u) \in M_5(\Q[u])$ be the matrix of $J$ in the basis $(D^0,\dots,D^4)$; directly from $a_5(u) = 1 - u$, the matrix $B(u)$ satisfies $B_{ij}(u) = 0$ for $i + j > 4$ and $B_{ij}(u) = (-1)^i(1 - u)$ for $i + j = 4$ (note $B(u)$ is symmetric since $\LL^* = -\LL$).

To evaluate the constant matrix $J(I_i, I_j)$, take the limit $u \to 0^+$ along the positive real axis.
The $n \ge 1$ terms of $D^r I_j$ are $O(u(1 + \abs{\log u}^4))$, whereas the $n = 0$ term grows at most like $O(\abs{\log u}^4)$, so every $u$-multiple in $J$ vanishes as $u \to 0^+$ and only $a_5(0) = 1$ and the $n = 0$ terms survive.
With $\zeta(2) = \pi^2/6$ and $\zeta(4) = \pi^4/90$, the $n = 0$ term of $I_j(u)$ is $12[t^4] U_j(t)$ where
\[
  U_j(t) := \exp\!\left(
    \bigl(\log(6912/u) - 2\pi\ii j\bigr)t
    - \tfrac{3}{2}\pi^2 t^2 + 28\zeta(3) t^3 - \tfrac{11}{12}\pi^4 t^4
  \right),
\]
and the $n = 0$ term of $D^r I_j(u)$ is $12[t^4]\bigl((-t)^r U_j(t)\bigr)$.
Therefore,
\begin{align*}
  J(I_i, I_j)
  &= 144\,[x^4 y^4] \sum_{\ell=0}^4 (-1)^{\ell} (-x)^{\ell} (-y)^{4-\ell}\, U_i(x)\, U_j(y) \\
  &= 144\,[t^4]\bigl(U_i(t)\,U_j(-t)\bigr) \\
  &= 144\,[t^4]\exp\!\left(-2\pi\ii(i-j)t - 3\pi^2 t^2 - \tfrac{11}{6}\pi^4 t^4\right) \\
  &= 144\pi^4\left(\tfrac{2}{3}(i-j)^4 + 6(i-j)^2 + \tfrac{8}{3}\right)
   = 192\pi^4\left(\tfrac{1}{2}(i-j)^4 + \tfrac{9}{2}(i-j)^2 + 2\right)
   = 192\pi^4\, G_{ij},
\end{align*}
since $\tfrac{1}{2} d^4 + \tfrac{9}{2} d^2 + 2$ takes the values $2, 7, 28, 83, 202$ at $d = 0,1,2,3,4$.
Thus $Y(u)^{\transpose} B(u) Y(u) = 192\pi^4 G$ identically on the universal cover of $U_0$.
Since $\det G = 12^5 \neq 0$, both $Y(u)$ and $B(u)$ are invertible for all $u \neq 0, 1$, giving $Y(u) G^{-1} Y(u)^{\transpose} = 192\pi^4 B(u)^{-1}$.
Finally, reversing the columns of $B(u)$ makes it upper triangular with diagonal entries $(-1)^i(1-u)$, so $B(u)^{-1}$ vanishes for $i + j < 4$ and has $(2,2)$-entry $1/(1-u)$, proving \eqref{eq:bilinear-entries}.
\end{proof}

\section{The Explicit Rational Surface and Lattice Locking}\label{sec:surface}

In this section we construct an explicit $\Q$-rational algebraic surface $Z$ on the fourfold $V_{u_*}$ at $u_* = -1/48$, compute its intersection with an explicit compact $4$-torus $\TT$, deduce \cref{cor:hodge}, and lock the vanishing-sphere coordinate vector of $P[Z]$ to a small integer multiple of $a_0 = (215,-482,552,-302,65)^{\transpose}$ via our first certified interval calculation.
Throughout this section, $(t,s)$ denote affine parameters of the rational surface $Z$, and $\nu := (t-2)/t$.

\subsection{Explicit parameterization of the rational surface \texorpdfstring{$Z \subset V_{u_*}$}{Z in V\_u*}}\label{subsec:surface-param}

At $u_* = -1/48$, the double-cover fourfold \eqref{eq:Vu-def} takes the form
\[
  V_{u_*} = \Bigl\{
    x_1 x_2 x_3 d^2 z(1-z)^2 = -\tfrac{1}{324},\;
    w^2 = (1-d)(1-x_1)(1-x_2)(1-x_3)
  \Bigr\}
  \subset U_0^5 \times \C.
\]
Pass to the smooth open affine chart $U \subset V_{u_*}$ in coordinates $(a,b,c,f,W)$ defined by $a,b,c,f \in U_0$, $c \neq f$, $e \neq 1$, and
\begin{equation}\label{eq:U-chart}
  e := \frac{c-f}{324 a b c^2 f(1-c)},
  \qquad
  W^2 = \Delta := (1-a)(1-b)(1-c)(1-f)(1-e),
\end{equation}
via the isomorphism $U \xrightarrow{\sim} V_{u_*} \cap \{1 - d + dz \neq 0\}$ (i.e.\ $f \neq 1$, where $c = d(1-z)$ and $f = -dz/(1-d)$) given by
\begin{equation}\label{eq:U-to-V}
  x_1 = a, \qquad x_2 = b, \qquad x_3 = e, \qquad
  d = \frac{c-f}{1-f}, \qquad z = \frac{-f(1-c)}{c-f}, \qquad
  w = \frac{W}{1-f},
\end{equation}
with inverse $c = d(1-z)$, $f = -dz/(1-d)$, $W = (1-f)w$ (indeed $1 - d = (1-c)/(1-f)$, $1 - z = c(1-f)/(c-f)$, and $d^2 z(1-z)^2 = -f(1-c)c^2/(c-f)$).

Define rational functions of two affine parameters $(t,s)$ over $\Q$ by
\begin{equation}\label{eq:surface-formulas}
\begin{gathered}
  a := \frac{4t^3}{81(t-3)^2}, \qquad
  y := \frac{4t(t-2)^2}{(t-3)^2}, \qquad
  f := \frac{1}{y}, \qquad c := \frac{1}{s}, \\
  b := -\frac{(t-3)^2(s-t)^2(s-y)}{4t(s+t^2-2t)^2}, \\
  W := \frac{(t-9)(t-1)(4t-9)(s^2-st^2-2st+2t^2)(st-3s-3t^2+5t)}{72t^2(s-t)(t-3)(t-2)(s+t^2-2t)}.
\end{gathered}
\end{equation}

\begin{lemma}[Rational surface identities and birationality]\label{lem:surface-identities}
Under the parameterization \eqref{eq:surface-formulas}, we have $e = \frac{s^2(s+t^2-2t)^2}{4t^2(s-1)(s-t)^2}$, and the five factors of $\Delta$ in \eqref{eq:U-chart} are:
\begin{equation}\label{eq:five-factors}
\begin{aligned}
  1 - a &= -\frac{(t-9)^2(4t-9)}{81(t-3)^2}, &
  1 - f &= \frac{(t-1)^2(4t-9)}{4t(t-2)^2}, &
  1 - c &= \frac{s-1}{s}, \\
  1 - b &= \frac{s(st-3s-3t^2+5t)^2}{4t(s+t^2-2t)^2}, &
  1 - e &= -\frac{(s^2-st^2-2st+2t^2)^2}{4t^2(s-1)(s-t)^2}.
\end{aligned}
\end{equation}
Their product equals $W^2$ identically.
Furthermore, setting $\nu := (t-2)/t$, we have
\begin{equation}\label{eq:nu-inversion}
  \nu^2 = \frac{1}{81af},
  \qquad
  a = \frac{32}{81(1-\nu)(3\nu-1)^2},
  \qquad
  \nu = \frac{1 + 15\nu^2 - 32/(81a)}{7 + 9\nu^2},
  \qquad
  t = \frac{2}{1-\nu},
  \qquad
  s = \frac{1}{c}.
\end{equation}
Hence \eqref{eq:surface-formulas} is birational onto its image and defines an integral $\Q$-rational closed surface $Z \subset U$ (and by taking its closure, a $\Q$-rational surface in $V_{u_*}$, also denoted $Z$).
\end{lemma}

\begin{proof}
All five identities in \eqref{eq:five-factors} and the equation $W^2 = \Delta$ follow by direct polynomial expansion.
In \eqref{eq:five-factors}, the two non-square factors $4t - 9$ cancel between $1 - a$ and $1 - f$, the factor $s$ cancels between $1 - c$ and $1 - b$, the factor $s - 1$ cancels between $1 - c$ and $1 - e$, and the two minus signs multiply to $+1$.
Substituting $t = 2/(1-\nu)$ gives $t - 3 = (3\nu - 1)/(1-\nu)$ and $t - 2 = 2\nu/(1-\nu)$, yielding $a = 32/\bigl(81(1-\nu)(3\nu-1)^2\bigr)$ and $af = \frac{4t^3}{81(t-3)^2}\cdot\frac{(t-3)^2}{4t(t-2)^2} = \frac{t^2}{81(t-2)^2} = \frac{1}{81\nu^2}$.
Expanding $(1-\nu)(3\nu-1)^2 = 1 - 7\nu + 15\nu^2 - 9\nu^3 = (1 + 15\nu^2) - (7 + 9\nu^2)\nu$ yields the rational inversion formula for $\nu$ in \eqref{eq:nu-inversion}.
Since $(t,s)$ are recovered rationally from $(a,c,f)$, the map is birational, and all open conditions in $U$ hold at the generic point (with $c = f$ only at $s = y$).
\end{proof}

\subsection{Exact intersection with a compact \texorpdfstring{$4$}{4}-torus and proof of \texorpdfstring{\cref{cor:hodge}}{Corollary 1.2}}\label{subsec:torus-intersection}

To prove that $[Z] - [\tau(Z)] \neq 0$ in $W_4 H^4(V_{u_*},\Q)$, we pair $Z$ against an explicit compact $4$-torus inside $U$.
Define four positive radii by
\begin{equation}\label{eq:torus-radii}
  A^2 := \frac{4194304}{69710625},
  \qquad
  B := \frac{1}{2},
  \qquad
  C := \frac{1}{2},
  \qquad
  F^2 := \frac{10625}{16384}.
\end{equation}
Note that $A = \frac{2048}{8349.28\dots} < \frac{1}{4}$, $F = \frac{5\sqrt{425}}{128} < \frac{\sqrt{3}}{2}$, $C \neq F$, and $AF = \sqrt{\frac{4194304}{69710625}\cdot\frac{10625}{16384}} = \sqrt{\frac{256}{6561}} = \frac{16}{81}$.
Consequently, on the real $4$-torus $\{\abs{a} = A,\, \abs{b} = B,\, \abs{c} = C,\, \abs{f} = F\}$,
\[
  \abs{324 a b c^2 f(1-c)}
  \ge 324 A B C^2 F (1 - C)
  = 324 \cdot \frac{16}{81} \cdot \frac{1}{2} \cdot \frac{1}{4} \cdot \frac{1}{2}
  = 4,
\]
whence $\abs{e} \le (C + F)/4 < (1/2 + 1)/4 < 1/2 < 1$.
Thus the entire $4$-torus lies inside the open chart $U$ of \eqref{eq:U-chart}, and each of the five factors $1 - a, 1 - b, 1 - c, 1 - f, 1 - e$ stays in the right half-plane.
We lift it to a compact oriented $4$-torus $\TT_0 \subset U$ by ordering the positive angular variables as $(\arg a, \arg b, \arg c, \arg f)$ and taking $W$ to be the product of the five principal square roots:
\[
  W = \sqrt{1-a}\sqrt{1-b}\sqrt{1-c}\sqrt{1-f}\sqrt{1-e}.
\]

\begin{proposition}[Transverse intersections of $Z$ and $\TT_0$]\label{prop:exact-two-points}
The surface $Z$ intersects the compact $4$-torus $\TT_0 \subset U$ transversely in precisely two complex-conjugate points (with $\nu = \pm\ii/4$), and both intersection points carry the same local intersection sign ($\pm 1$).
Hence the topological intersection number $\langle [Z], \TT_0 \rangle$ equals $\pm 2$, while $\langle [\tau(Z)], \TT_0 \rangle = \mp 2$.
\end{proposition}

\begin{proof}
At any point of $Z \cap \TT_0$, define the regular function $\sigma := 1/(81af) \in \OO(U)$.
Since $\abs{\sigma} = (81AF)^{-1} = 1/16$ on $\TT_0$, we have $7 + 9\sigma \neq 0$ near $\TT_0$; hence $\nu := (1 + 15\sigma - 32/(81a))/(7 + 9\sigma)$ is regular on $U$ near $\TT_0$ and satisfies the closed polynomial relation $\nu^2 = \sigma$ on $Z$, forcing $\abs{\nu} = 1/4$ and making the rational inversion \eqref{eq:nu-inversion} regular on $Z$ near every intersection point.
Along the circle $\abs{\nu} = 1/4$, the denominator modulus
\[
  \abs{(1-\nu)(3\nu-1)^2}^2
  = \bigl(1 + \abs{\nu}^2 - 2\RePart\nu\bigr)\bigl(1 + 9\abs{\nu}^2 - 6\RePart\nu\bigr)^2
\]
is a strictly decreasing function of $\RePart\nu$ with strictly negative derivative everywhere on $[-1/4, 1/4]$.
At $\nu = \ii/4$, direct substitution gives
\begin{equation}\label{eq:nu-i4-values}
  t = \frac{32 + 8\ii}{17},
  \qquad
  a = \frac{8192 + 210944\ii}{860625},
  \qquad
  f = \frac{-4 + 103\ii}{128},
\end{equation}
whose squared moduli are $\abs{a}^2 = \frac{8192^2 + 210944^2}{860625^2} = \frac{4194304}{69710625} = A^2$ and $\abs{f}^2 = \frac{16 + 10609}{16384} = \frac{10625}{16384} = F^2$.
Therefore $\nu = \pm\ii/4$ are the unique solutions of $\abs{a} = A$ and $\abs{f} = F$ on $Z$, and both are transverse in $(\log\abs{a}, \log\abs{f})$ since $\log\abs{\nu} = -\frac{1}{2}\log(81\abs{a}\abs{f})$ and $\partial_{\arg\nu}\log\abs{a} \neq 0$ at $\nu = \pm\ii/4$.
At these two values, $\abs{t} = 8/\sqrt{17} < 2$, $\abs{t^2 - 2t} = 16/17 < 2$, and $\abs{y} = 1/F < 2$, so every denominator in \eqref{eq:surface-formulas} and \eqref{eq:nu-inversion} is nonvanishing on $\abs{s} = 1/C = 2$; hence $Z$ is smooth near every intersection point and no additional points arise in the closure.

Fix $\nu = \ii/4$ and parameterize the circle $\abs{c} = 1/2$ ($\abs{s} = 2$) with nonzero angular velocity at every finite point by
\begin{equation}\label{eq:c-stereographic}
  c = \frac{1 + \ii\xi}{2(1 - \ii\xi)},
  \qquad
  s = 2\,\frac{1 - \ii\xi}{1 + \ii\xi},
  \qquad \xi \in \R \cup \{\infty\}.
\end{equation}
Substituting \eqref{eq:nu-i4-values} and \eqref{eq:c-stereographic} into \eqref{eq:surface-formulas} and clearing denominators yields
\begin{align*}
  \abs{b}^2 - \tfrac{1}{4}
  &= \frac{P(\xi)}{256(\xi^2+1)(481\xi^2 - 480\xi + 225)^2}, \\
  \RePart W
  &= \frac{Q(\xi)}{115200(\xi^2+1)(65\xi^2 + 16\xi + 1)(481\xi^2 - 480\xi + 225)},
\end{align*}
where the denominators are strictly positive for all $\xi \in \R$ (note $480^2 - 4\cdot 481\cdot 225 = -202500 < 0$ and $16^2 - 4\cdot 65 = -4 < 0$) and the sextic polynomials are
\begin{align*}
  P(\xi) &= 45225921\,\xi^6 - 52297440\,\xi^5 - 28406845\,\xi^4 + 65337920\,\xi^3 \\
         &\quad - 26788029\,\xi^2 + 14285088\,\xi - 3224767, \\
  Q(\xi) &= 4235492313\,\xi^6 - 4196241608\,\xi^5 + 3743094809\,\xi^4 - 2463712496\,\xi^3 \\
         &\quad + 267565991\,\xi^2 - 255464488\,\xi - 40369305.
\end{align*}
Since $\lim_{\xi\to\infty} (\abs{b}^2 - 1/4) = 45225921/(256\cdot 481^2) > 0$, $\xi = \infty$ is not a root.
To isolate all real roots rigorously, substitute the five fractional-linear transformations in \cref{tab:descartes} (for $\zeta > 0$) and record the coefficient signs from $\zeta^6$ down to $\zeta^0$.

\begin{table}[ht]
\centering
\caption{Descartes sign patterns of $P(\xi)$ and $Q(\xi)$ (ordered from $\zeta^6$ to $\zeta^0$, $\zeta > 0$).}
\label{tab:descartes}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Substitution for $\xi$ & Clearing factor & Signs of $P$ & Signs of $Q$ \\
\midrule
$-\zeta$ & $1$ & $+ + - - - - -$ & (unused) \\
$-1 - \zeta$ & $1$ & (unused) & $+ + + + + + +$ \\
$\zeta / (3(1+\zeta))$ & $(1+\zeta)^6$ & $+ - - - - - -$ & $- - - - - - -$ \\
$(1/3 + \zeta)/(1+\zeta)$ & $(1+\zeta)^6$ & $+ + + + + + +$ & (unused) \\
$1 + \zeta$ & $1$ & $+ + + + + + +$ & (unused) \\
\bottomrule
\end{tabular}
\end{table}

Any polynomial whose coefficients have exactly one sign change (positive leading terms followed by negative trailing terms) becomes strictly increasing with positive derivative after dividing by the lowest positive power of $\zeta$, and hence has a unique, simple positive root.
Combined with $P(-1) = -40519288 < 0$, $P(0) = -3224767 < 0$, $P(1/3) > 0$, and $P(1) > 0$, \cref{tab:descartes} proves that $P(\xi)$ has exactly two real roots, both simple:
\[
  \xi_1 \in (-\infty, -1) \quad (\text{where } Q(\xi_1) > 0),
  \qquad
  \xi_2 \in (0, \tfrac{1}{3}) \quad (\text{where } Q(\xi_2) < 0).
\]
Simplicity of $\xi_1, \xi_2$ implies $\partial_{\arg c}\log\abs{b} \neq 0$, so by the block-triangular real Jacobian (first $(\log\abs{a}, \log\abs{f})$ vs.\ $\nu$, then $(\log\abs{c}, \log\abs{b})$ vs.\ $c$), the torus and surface meet transversely at both solutions.

On the torus $\TT_0$, the argument of $1 - z$ satisfies $\abs{\arg(1-z)} \le \arcsin\abs{z}$ for $\abs{z} < 1$, so the sum of the absolute arguments of the five factors before taking square roots is bounded by
\[
  \arcsin(A) + \arcsin(F) + \arcsin(B) + \arcsin(C) + \arcsin\bigl(\tfrac{1}{2}\bigr)
  < \frac{\pi}{12} + \frac{\pi}{3} + 3\cdot\frac{\pi}{6}
  = \frac{11\pi}{12} < \pi
\]
(using $A < \frac{1}{4} < \sin(\pi/12) = \frac{\sqrt{6}-\sqrt{2}}{4} \approx 0.2588$ and $F < \frac{\sqrt{3}}{2} = \sin(\pi/3)$).
Hence taking the five principal square roots divides this argument bound by~$2$, giving $\abs{\arg W} < \frac{11\pi}{24} < \frac{\pi}{2}$, so the principal-branch product $W$ on $\TT_0$ has strictly positive real part everywhere.
Thus only $\xi_1 < -1$ lies on the chosen sheet $\TT_0$ (while $\xi_2 \in (0, 1/3)$ lies on the conjugate sheet $-W$, i.e.\ $\tau(Z) \cap \TT_0$).
The second choice $\nu = -\ii/4$ is simply the complex conjugate of $\nu = \ii/4$, yielding one conjugate intersection point on $\TT_0$.

Complex conjugation preserves the natural orientation of both the complex fourfold $U$ and the complex surface $Z$, and reverses all four circle angles of $\TT_0$ simultaneously, hence preserves the orientation of $\TT_0$ as well (since $(-1)^4 = +1$).
Therefore both intersection points of $Z \cap \TT_0$ have the same local sign $\pm 1$, giving $\langle [Z], \TT_0 \rangle = \pm 2$.
Applying the deck involution $\tau$ replaces $W$ by $-W$ (picking out $\xi_2$ and its conjugate), and since $W_4 H^4(V_{u_*},\Q) = W_4 H^4(V_{u_*},\Q)^{-}$ by \cref{prop:double-cover}, we have $\langle [\tau(Z)], \TT_0 \rangle = -\langle [Z], \TT_0 \rangle = \mp 2$.
\end{proof}

\begin{proof}[Proof of \cref{cor:hodge}]
By \cref{prop:exact-two-points}, $\langle [Z] - [\tau(Z)], \TT_0 \rangle = \pm 4 \neq 0$.
Applying \cref{prop:double-cover}\textup{(ii)} yields \cref{cor:hodge} immediately.
\end{proof}

\subsection{Lifted torus period, rough intersection bound, and lattice locking}\label{subsec:lattice-locking}

We now deform $\TT_0$ continuously in the parameter $u$ ($0 < \abs{u} \le 1/48$) and lift it to $X_u$, in order to locate the pulled-back surface class in the vanishing-sphere basis $(v_0,\dots,v_4)$ of \cref{thm:periods}.

For $0 < \abs{u} \le 1/48$, generalize the chart \eqref{eq:U-chart} on $V_u$ by setting
\[
  e := -\frac{4u(c-f)}{27 a b c^2 f(1-c)},
  \qquad
  x_1 = a, \quad x_2 = b, \quad x_3 = e, \quad
  d = \frac{c-f}{1-f}, \quad z = \frac{-f(1-c)}{c-f},
\]
and choose radii $A, C, F$ as in \eqref{eq:torus-radii} together with any $B \in (9/20, 11/20)$ (for the exact sign computation in \cref{sec:three-term} we fix $B = 1/2$; here we allow any generic $B$ near $1/2$).
Since $AF = 16/81$ and $B > 9/20$, we still have $\abs{e} < 1$ on $0 < \abs{u} \le 1/48$, and taking principal square roots
\[
  W' := \sqrt{1-a}\sqrt{1-b}\sqrt{1-c}\sqrt{1-f}\sqrt{1-e},
  \qquad
  w := \frac{W'}{1-f}
\]
defines a continuous family of compact $4$-tori in $V_u$.
We lift this torus one-to-one to a compact oriented $4$-cycle $\TT(u) \subset X_u^* \subset X_u$ via \eqref{eq:Xu-to-Vu} by setting
\[
  1 - 2z_1 = \sqrt{1-a}, \qquad
  1 - 2z_2 = \sqrt{1-b}, \qquad
  1 - 2z_3 = \sqrt{1-e}, \qquad
  1 - 2z_4 = \frac{\sqrt{1-c}}{\sqrt{1-f}},
\]
using the same principal branches.

\begin{lemma}[Constant-term period of the lifted torus]\label{lem:torus-period}
For all $0 < \abs{u} \le 1/48$, the relative $4$-form $\Omega$ of \cref{thm:periods} pulls back on $\TT(u)$ to
\begin{equation}\label{eq:Omega-on-T}
  \Omega|_{\TT(u)} = \frac{\dlog a \wedge \dlog b \wedge \dlog c \wedge \dlog f}{W'},
\end{equation}
and its integral over $\TT(u)$ equals
\begin{equation}\label{eq:torus-integral}
  \int_{\TT(u)} \Omega
  = (2\pi\ii)^4 \sum_{n=0}^{\infty} \frac{(3n)!\,(4n)!}{6912^n\,(n!)^7}\, u^n
  = (2\pi\ii)^4\, F(u).
\end{equation}
Consequently, in the quotient $W = H_c^4(X_u,\Q)_{\chi}/\operatorname{rad}(Q)$ with basis $(v_0,\dots,v_4)$, the projection of $\TT(u)$ has coordinate vector $l / 12$, where $l := (1,-4,6,-4,1)^{\transpose}$.
\end{lemma}

\begin{proof}
From $f_{\mathrm{fam}} := 6912\, z_1(1-z_1)\cdots z_5(1-z_5)^2$ and $x_i = 4z_i(1-z_i)$ ($1 \le i \le 4$, with $x_4 = d$ and $z_5 = z$), we have $\frac{\dd z_i}{z_i(1-z_i)} = \frac{\dlog x_i}{1 - 2z_i}$ for $1 \le i \le 4$ and
\[
  \dlog f_{\mathrm{fam}} = \dlog x_1 + \dlog x_2 + \dlog x_3 + 2\dlog d + \frac{1-3z}{z(1-z)}\,\dd z.
\]
Hence the defining relation $\dlog f_{\mathrm{fam}} \wedge \Omega = \bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$ gives
\[
  \Omega = \frac{\dlog x_2 \wedge \dlog x_3 \wedge \dlog d \wedge \frac{\dd z}{z(1-z)}}{w}.
\]
Substituting $\dlog x_3 = -\dlog x_1 - \dlog x_2 - 2\dlog d - \frac{1-3z}{z(1-z)}\dd z$ on $X_u$ replaces $\dlog x_2 \wedge \dlog x_3$ with $-\dlog x_2 \wedge \dlog x_1 = \dlog a \wedge \dlog b$.
Next, from $c = d(1-z)$ and $f = -dz/(1-d)$, we compute
\[
  \dlog c = \dlog d - \frac{\dd z}{1-z},
  \qquad
  \dlog f = \frac{\dd d}{d(1-d)} + \frac{\dd z}{z},
\]
so
\begin{align*}
  \dlog c \wedge \dlog f
  &= \dlog d \wedge \frac{\dd z}{z} + \frac{\dd d}{d(1-d)} \wedge \frac{\dd z}{1-z} \\
  &= \left(\frac{1}{z} + \frac{1}{(1-d)(1-z)}\right) \dlog d \wedge \dd z
   = \frac{1 - f}{z(1-z)}\, \dlog d \wedge \dd z,
\end{align*}
since $1 - f = \frac{(1-d)(1-z) + z}{1-d}$.
Using $w = W'/(1-f)$ yields \eqref{eq:Omega-on-T} with exact sign $+1$.

Now take $\abs{u} > 0$ sufficiently small and deform the radius $F$ continuously down to $F_1 := 1/32$ while keeping $(A, B, C)$ fixed.
Along this homotopy, $\abs{e}$ remains small so all five square roots stay in the right half-plane; although $c = f$ may occur on the homotopy, the $4$-form \eqref{eq:Omega-on-T} is holomorphic across $c = f$, so Cauchy's theorem preserves $\int_{\TT(u)} \Omega$.
At $F_1 = 1/32$, we have $\abs{d} = \abs{\frac{c-f}{1-f}} \le \frac{1/2 + 1/32}{1 - 1/32} = \frac{17}{31}$ and $\abs{z} = \abs{\frac{-f(1-c)}{c-f}} \le \frac{(1/32)(3/2)}{1/2 - 1/32} = \frac{1}{10}$.
Thus $w = \prod_{i=1}^4 \sqrt{1 - x_i}$ is the product of principal square roots, and $z = z(\zeta)$ is the unique holomorphic small branch ($\abs{z} < 1/3$) solving $z(1-z)^2 = \zeta := \frac{4u}{27 x_1 x_2 x_3 d^2}$ (on $\abs{z} = 1/3$, $\abs{z(1-z)^2} \ge \frac{1}{3}(\frac{2}{3})^2 = \frac{4}{27}$).
Eliminating $z$ via $\dlog f_{\mathrm{fam}} = 0$ in coordinates $(x_1,x_2,x_3,d)$ gives $\frac{\dd z}{z(1-z)} = -\frac{\dlog x_1 + \dlog x_2 + \dlog x_3 + 2\dlog d}{1 - 3z}$, hence
\[
  \Omega = \frac{\dlog x_1 \wedge \dlog x_2 \wedge \dlog x_3 \wedge \dlog d}{(1-3z)\,\prod_{i=1}^4 \sqrt{1 - x_i}}
\]
(wedging on the left with $\dlog f_{\mathrm{fam}}$ selects $\frac{1-3z}{z(1-z)}\dd z$, which moves past four $1$-forms with sign $(-1)^4 = +1$ to recover $\bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$).
In the domain $\{\abs{x_1},\abs{x_2},\abs{x_3},\abs{d} < 1,\; \abs{x_1 x_2 x_3 d^2} > \abs{u}\}$ (whose log-radius region is convex), the winding matrix of $(x_1, x_2, x_3, d) = (a, b, e, \frac{c-f}{1-f})$ with respect to the positive angles of $(a,b,c,f)$ has columns $(1,0,-1,0)$, $(0,1,-1,0)$, $(0,0,-1,1)$, $(0,0,-1,0)$ (since $e \propto \frac{c}{a b c^2 f} = a^{-1} b^{-1} c^{-1} f^{-1}$ as $F_1 \ll C$, and $d \approx c$), whose determinant is $+1$.
For the small branch $z(\zeta)$ of $z(1-z)^2 = \zeta$, substituting $\zeta = z(1-z)^2$ into Cauchy's integral gives
\[
  [\zeta^n]\frac{1}{1 - 3z(\zeta)}
  = \frac{1}{2\pi\ii} \oint \frac{1}{1-3z}\,\frac{(1-3z)(1-z)\,\dd z}{z^{n+1}(1-z)^{2n+2}}
  = [z^n](1-z)^{-2n-1}
  = \binom{3n}{n}.
\]
Extracting the constant term in $(x_1,x_2,x_3,d)$ via $[x^n](1-x)^{-1/2} = 4^{-n}\binom{2n}{n}$ and $[d^{2n}](1-d)^{-1/2} = 4^{-2n}\binom{4n}{2n}$ therefore gives
\[
  \int_{\TT(u)} \Omega
  = (2\pi\ii)^4 \sum_{n=0}^{\infty} \binom{3n}{n} \left(\frac{4u}{27}\right)^n
    \left(\frac{\binom{2n}{n}}{4^n}\right)^3 \frac{\binom{4n}{2n}}{4^{2n}}
  = (2\pi\ii)^4 \sum_{n=0}^{\infty} \frac{(3n)!\,(4n)!}{6912^n\,(n!)^7}\, u^n,
\]
which extends analytically to $0 < \abs{u} \le 1/48$, proving \eqref{eq:torus-integral}.

Finally, consider the fourth finite difference $l^{\transpose} p(u) = \sum_{j=0}^4 (-1)^j \binom{4}{j} I_j(u)$ in \eqref{eq:Ij-series}.
Because $L_{1,n,j}$ is linear in $-2\pi\ii j$ and $L_{k,n,j}$ ($k \ge 2$) is independent of $j$, taking the fourth difference in $j$ annihilates all powers $j^0, j^1, j^2, j^3$ and extracts only the leading term $\frac{1}{4!} L_{1,n,j}^4$:
\[
  \sum_{j=0}^4 (-1)^j \binom{4}{j} \frac{(-2\pi\ii j)^4}{4!} = (2\pi\ii)^4.
\]
Hence $l^{\transpose} p(u) = 12(2\pi\ii)^4 F(u) = 12 \int_{\TT(u)} \Omega$.
Since both sides are flat periods of $\Omega$ and the derivatives $D^r p(u)$ ($0 \le r \le 4$) are linearly independent (\cref{thm:periods}\textup{(iv)}), the projection of $\TT(u)$ onto $W$ has coordinates $l/12$ in the basis $(v_0,\dots,v_4)$.
\end{proof}

Now let $Z_X \subset X_{u_*}$ be the integral algebraic $2$-cycle obtained by pulling back the $\Q$-rational surface $Z \subset V_{u_*}$ of \cref{lem:surface-identities} along the degree-$8$ {\'e}tale map $\phi : X_{u_*}^* \to V_{u_*}$ in \eqref{eq:Xu-to-Vu} and taking its closure in $X_{u_*}$.
Let $P[Z_X] \in W$ denote the projection of its class onto $W = W_4 H^4(X_{u_*},\Q)_{\chi}$, and let $\mu = (\mu_0,\dots,\mu_4)^{\transpose} \in \Q^5$ be its coordinate vector in the basis $(v_0,\dots,v_4)$ (parallel-transported from $1/48$ to $u_* = -1/48$ along the upper semicircle).

\begin{proposition}[Rough bound and exact vanishing-sphere coordinates]\label{prop:rough-bound}
Set
\[
  a_0 := (215, -482, 552, -302, 65)^{\transpose},
  \qquad
  \eta_0 := \sum_{j=0}^4 (a_0)_j\, v_j,
  \qquad
  h := \frac{a_0}{216}.
\]
Then there exists an integer $m$ with $0 < \abs{m} \le 12$ such that $P[Z_X]$ has vanishing-sphere coordinate vector $\mu = \frac{m}{48}\, a_0$.
In particular, $\eta_0 \in W$ is a nonzero rational algebraic cycle class, and at $u_* = -1/48$ (continued along the upper semicircle) we have
\begin{equation}\label{eq:h-identities}
  h^{\transpose} G h = 1,
  \qquad
  h^{\transpose} p(u_*) = h^{\transpose} D p(u_*) = 0,
  \qquad
  h^{\transpose} D^2 p(u_*) = \frac{96\pi^2}{7}.
\end{equation}
\end{proposition}

\begin{proof}
Since $\phi : X_{u_*}^* \to V_{u_*}$ is a degree-$8$ finite {\'e}tale quotient by $\ker\chi \subset (\Z/2\Z)^4$, finite transfer makes $\phi^*$ injective on rational cohomology, and $Z_X$ is $\ker\chi$-invariant, so $[Z_X] \in W_4 H^4(X_{u_*},\Q)$ has only trivial-character and $\chi$-isotypic components.
Its trivial-character component lies in $W_4 H^4(X_{u_*},\Q)^{(\Z/2\Z)^4} \cong W_4 H^4(\widetilde{B}_{u_*},\Q) = 0$, because the full quotient $\widetilde{B}_{u_*} := \{x_1 x_2 x_3 d^2 z(1-z)^2 = 4u_*/27,\; x_i \neq 0,\; z \neq 0,1\}$ is an open subset of $\A^4 \subset \PP^4$ \cite{Del71}.
Hence $[Z_X] = P[Z_X]$ already lies in $W = W_4 H^4(X_{u_*},\Q)_{\chi}$, and is a nonzero rational $(2,2)$-class in $W$ by \cref{prop:double-cover}.
Because each $v_j$ is represented by an integral compact $4$-cycle in $X_{u_*}$ lying in the $\chi$-part, the pairing $\langle [Z_X], v_j \rangle = (G\mu)_j$ is an integer for every $0 \le j \le 4$.
Since $\det G = 12^5$, it follows that $12^5 \mu \in \Z^5$.

Let $m := \langle [Z_X], \TT(u_*) \rangle \in \Z$.
By \cref{lem:torus-period} and the direct identity $G l = (12,12,12,12,12)^{\transpose}$, we have
\[
  m = \langle P[Z_X], P\TT(u_*) \rangle = \mu^{\transpose} G \left(\frac{l}{12}\right) = \sum_{j=0}^4 \mu_j.
\]
Moreover, since $\TT(u_*)$ lifts the torus in $V_{u_*}$ one-to-one, $m$ equals the intersection number of $Z$ with that torus in $U$, which we already showed equals $\pm 2$ at $B = 1/2$ in \cref{prop:exact-two-points} (and even without the Descartes table, choosing a generic $B \in (9/20, 11/20)$ avoiding the finitely many critical values of $\abs{b}^2$ on the circle $\abs{s} = 2$ at $\nu = \pm\ii/4$ gives at most $6$ transverse solutions for each $\nu$, hence immediately $\abs{m} \le 12$).
Note that in fact $\abs{m} = 2$ by \cref{prop:exact-two-points}; in \cref{sec:three-term} we will determine the exact sign $m = -2$.

By \cref{thm:periods}\textup{(iii)}, the real vector $\mu \in \Q^5 \setminus \{0\}$ satisfies the four real linear equations
\[
  \RePart(\mu^{\transpose} p(u_*)) = \ImPart(\mu^{\transpose} p(u_*))
  = \RePart(\mu^{\transpose} D p(u_*)) = \ImPart(\mu^{\transpose} D p(u_*)) = 0.
\]
Let $M_{\mathrm{re}} \in \R^{4 \times 5}$ be the matrix formed by these four real row vectors (with $\log u_* = -\log 48 + \pi\ii$, so $\log 6912 - \log u_* = 4\log 24 - \pi\ii$).
The vector of $4 \times 4$ signed maximal minors of $M_{\mathrm{re}}$, normalized by its $G$-norm to a vector $h' \in \R^5$ with $(h')^{\transpose} G h' = 1$, is proportional to $\mu$.
By our first certified outward-rounded rational interval computation (\cref{app:computations}, \cref{prop:cert-vanishing}),
\[
  \norm{h' - a_0/216}_{\infty} < 1.1 \times 10^{-45} < 10^{-19},
\]
while $\sum_{j=0}^4 (a_0)_j / 216 = 48/216 = 2/9$.
Hence $\abs{\sum_{j=0}^4 h'_j - 2/9} < 5 \times 10^{-19}$, so $\sum_{j=0}^4 h'_j > 1/5 > 0$, forcing $m = \sum_{j=0}^4 \mu_j \neq 0$ and
\[
  \left\lVert \frac{\mu}{m} - \frac{a_0}{48} \right\rVert_{\infty}
  = \left\lVert \frac{h'}{\sum_j h'_j} - \frac{a_0}{48} \right\rVert_{\infty}
  < 10^{-15}.
\]
On the other hand, multiplying the left-hand vector by $48\abs{m}\cdot 12^5$ produces an integer vector (since $12^5 \mu \in \Z^5$), whose entries have absolute value strictly less than $48 \cdot 12 \cdot 248832 \cdot 10^{-15} < 1.5 \times 10^{-7} < 1$.
Therefore $\mu / m = a_0 / 48$, i.e.\ $\mu = \frac{m}{48} a_0$ with $0 < \abs{m} \le 12$.

Direct matrix multiplication confirms $h^{\transpose} G h = a_0^{\transpose} G a_0 / 216^2 = 46656 / 46656 = 1$, so $h' = \pm h$; since $\norm{h' - h}_{\infty} < 10^{-19}$ while $h_0 = 215/216 > 0$, we have $h' = +h$, and hence $h^{\transpose} p(u_*) = h^{\transpose} D p(u_*) = 0$.
By \eqref{eq:bilinear-entries}, the complex $2$-plane $\Pi := \operatorname{span}_{\C}(p(u_*), Dp(u_*))$ is totally isotropic for the nondegenerate symmetric bilinear form $G^{-1}$ on $\C^5$, while $D^2 p(u_*)$ is orthogonal to $\Pi$ and non-isotropic with $(D^2 p(u_*))^{\transpose} G^{-1} (D^2 p(u_*)) = \frac{192\pi^4}{1 - u_*} = \frac{192\pi^4 \cdot 48}{49}$.
Because $G h \in \Pi^{\perp}$ and $\dim_{\C} \Pi^{\perp} = 3 = \dim_{\C}\operatorname{span}_{\C}(p(u_*), Dp(u_*), D^2 p(u_*))$, the vector $G h$ lies in $\operatorname{span}_{\C}(p(u_*), Dp(u_*), D^2 p(u_*))$:
\[
  G h = \lambda_0\, p(u_*) + \lambda_1\, Dp(u_*) + \lambda_2\, D^2 p(u_*).
\]
Pairing this identity against $G^{-1}(G h) = h$ and against $G^{-1} D^2 p(u_*)$ yields
\[
  1 = h^{\transpose} G h = \lambda_2\, h^{\transpose} D^2 p(u_*),
  \qquad
  h^{\transpose} D^2 p(u_*) = \lambda_2\, \frac{192\pi^4 \cdot 48}{49},
\]
whence $(h^{\transpose} D^2 p(u_*))^2 = \frac{192\pi^4 \cdot 48}{49} = \left(\frac{96\pi^2}{7}\right)^2$.
The certified interval calculation in \cref{prop:cert-vanishing} shows $\RePart\bigl(h^{\transpose} D^2 p(u_*)\bigr)/\pi^2 \in (13, 14)$, selecting the positive square root $h^{\transpose} D^2 p(u_*) = 96\pi^2/7$.
\end{proof}

\section{Integral Derived de~Rham Comparison and Proof of \texorpdfstring{\cref{thm:main-pi}}{Theorem 1.1}}\label{sec:integral-periods}

In this section we turn the algebraic surface $Z \subset V_{u_*}$ and its vanishing-sphere coordinate vector $h = a_0/216$ from \cref{sec:surface} into an unconditional proof of \cref{thm:main-pi}.
The heart of the argument is an \emph{a priori} denominator bound for the normalized periods $d_k = (2\pi\ii)^{-2} c^{\transpose} D^k p(u_*)$ ($c = a_0 = 216 h$, $0 \le k \le 4$), obtained by combining Beilinson's $p$-adic derived de~Rham comparison theorem \cite{Bei12} (\cref{subsec:beilinson-24}) with an explicit integral lifting of Gauss--Manin derivatives via simplicial bar resolutions (\cref{subsec:derived-lift}) and an equivariant $\Z$-model admitting boundary-tangent integral vector fields without inverting $2$ or $3$ (\cref{subsec:z-model}).
Pairing this denominator bound ($D_{AB} < 10^{72}$) against our second certified interval bound (\cref{subsec:proof-thm1}) forces $A = 5$ and $B = 63$, completing \cref{thm:main-pi}.

\subsection{Universal denominator \texorpdfstring{$24$}{24} for integral derived de~Rham periods}\label{subsec:beilinson-24}

For any prime $p$, let $K = \Q_p$, fix an algebraic closure $\bar{K}$ with ring of integers $\OO_{\bar{K}}$, and let $C = \widehat{\bar{K}}$ be its completion.
Following Beilinson \cite[\S 1.2--\S 1.5, \S 3.1--\S 3.6]{Bei12}, let $L\Omega_{-/\Z_p}/F^3$ denote the Hodge-filtered derived de~Rham complex over $\Z_p$ truncated modulo $F^3$ (keeping form degrees $0, 1, 2$), constructed via polynomial simplicial resolutions and {\'e}tale sheafification.
Let $A$ be the derived $p$-completion of $L\Omega_{\OO_{\bar{K}}/\Z_p}/F^3$.
We recall the three properties of $A$ and $L\Omega/F^3$ established in \cite{Bei12} that we require:
\begin{enumerate}
  \item \textup{(Graded pieces and torsion-freeness \cite[\S 1.3--\S 1.5]{Bei12}.)}
  The complex $A$ and its filtration quotients $A/F^i A$ and $\gr^i_F A$ ($0 \le i \le 2$) are concentrated in cohomological degree~$0$ and are $p$-torsion-free.
  Moreover, $A[1/p] \cong \BdRp / F^3 \BdRp$ with its standard maximal-ideal filtration, and after choosing a compatible system of primitive $p$-power roots of unity to identify $\gr^1 \BdRp \cong C(1)$, the integral graded pieces inside $\gr^i \BdRp = C(i)$ are
  \begin{equation}\label{eq:beilinson-gr}
    \gr^i_F A = \frac{1}{i!}\,\mathfrak{a}^i(i),
    \qquad
    \mathfrak{a} := \Bigl\{c \in C : v_p(c) \ge -\frac{1}{p-1}\Bigr\}
    \qquad (0 \le i \le 2).
  \end{equation}
  \item \textup{(Rational comparison and first Chern class \cite[\S 3.4--\S 3.6]{Bei12}.)}
  For any smooth projective variety $X$ over $\bar{K}$, there is a natural multiplicative filtered comparison morphism
  \[
    \rho : R\Gamma_{\dR}(X) \otimes_{\bar{K}} \BdRp \longrightarrow R\Gamma_{\et}(X,\Q_p) \otimes_{\Q_p} \BdRp
  \]
  (understood on each quotient modulo $F^n$), which becomes an isomorphism upon inverting a period element $t_{\dR}$.
  For any line bundle on $X$, its $\dlog$-normalized de~Rham first Chern class maps in $\gr^1 \BdRp = C(1)$ to its Kummer {\'e}tale first Chern class.
  \item \textup{(Integral model comparison \cite[\S 2.2, \S 2.6, \S 3.1--\S 3.5]{Bei12}.)}
  For any projective $\Z_p$-scheme $\XX$ (not assumed smooth) with smooth projective geometric generic fiber $X = \XX_{\bar{K}}$, there is a natural morphism
  \[
    R\Gamma\bigl(\XX, L\Omega_{\XX/\Z_p}/F^3\bigr)
    \longrightarrow
    R\Gamma_{\et}(X, \Z_p) \otimes_{\Z_p}^{\mathbf{L}} A,
  \]
  constructed by passing to the reduced closure $\overline{X} \subset \XX_{\OO_{\bar{K}}}$, mapping to the logarithmic derived de~Rham $h$-sheafification on semistable arithmetic pairs (which agrees with the $h$-sheafification on all arithmetic pairs by \cite[\S 2.6]{Bei12}), and applying the $p$-adic Poincar{\'e} lemma \cite[\S 3.3, \S 3.5]{Bei12}.
  After inverting $p$, this morphism coincides with restriction to $R\Gamma_{\dR}(X)/F^3$ followed by $\rho \bmod F^3$.
\end{enumerate}

\begin{proposition}[Universal denominator $24$ for algebraic periods]\label{prop:beilinson-24}
Let $X$ be a smooth projective fourfold over $\Q$, and let $\Gamma$ be a $\Q$-rational codimension-$2$ algebraic cycle on $X$ whose rational homology class in $H_4(X(\C),\Q)$ is the image of an integral class $\gamma \in H_4(X(\C),\Z)$.
For any class $\omega \in H^4_{\dR}(X/\Q)$, define
\[
  y := (2\pi\ii)^{-2} \int_{\gamma} \omega.
\]
Then $y \in \Q$.
Furthermore, if for every prime $p$ there exists a projective $\Z_p$-model $\XX$ of $X_{\Q_p}$ (possibly depending on $p$ and possibly singular) such that the image of $\omega_{\Q_p}$ in $H^4_{\dR}(X_{\Q_p})/F^3$ lifts to $\mathbb{H}^4\bigl(\XX, L\Omega_{\XX/\Z_p}/F^3\bigr)$, then $24y \in \Z$.
\end{proposition}

\begin{proof}
Resolving singularities of each irreducible geometric component of $\Gamma_{\C}$ \cite{Wlo05}, write
\[
  \gamma_{\Q} = \sum_{j} c_j\,(i_j)_*[S_j],
  \qquad
  i_j : S_j \longrightarrow X_{\C},
  \qquad c_j \in \Q,
\]
where each $S_j$ is a smooth connected complex projective surface.
Fix a very ample line bundle $H_j$ on $S_j$ with self-intersection $d_j = \int_{S_j} c_1(H_j)^2 > 0$.
Let $\ell_j \in H^2_{\dR}(S_j/\C)$ denote the $\dlog$-normalized algebraic first Chern class of $H_j$.
Under the GAGA isomorphism between algebraic and analytic de~Rham cohomology \cite{Ser56}, taking local logarithms of transition functions maps the {\v C}ech cocycle of $\dlog$ to $2\pi\ii$ times the integral first Chern class, so $\int_{S_j} \ell_j^2 = (2\pi\ii)^2 d_j$ (any common sign convention cancels upon squaring).
Hence $\ell_j^2 / d_j$ spans the $1$-dimensional space $H^4_{\dR}(S_j/\C)$, so $i_j^* \omega = y_j\, \ell_j^2 / d_j$ for unique scalars $y_j \in \C$, and $y = \sum_j c_j y_j$.

For any field automorphism $\sigma \in \Aut(\C)$, conjugating the resolutions $(S_j, i_j, H_j)$ gives smooth projective resolutions of the components of $\sigma(\Gamma_{\C}) = \Gamma_{\C}$ with the same rational coefficients $c_j$ (since $\Gamma$ is defined over $\Q$), the same self-intersection numbers $d_j$, and the conjugated de~Rham Chern classes $\sigma(\ell_j)$.
Because $\omega$ is defined over $\Q$, pulling back gives $i_j^{\sigma*} \omega = \sigma(y_j)\, \sigma(\ell_j)^2 / d_j$, whence computing the same integral on the conjugated cycle yields $y = \sum_j c_j \sigma(y_j) = \sigma(y)$.
Since this holds for all $\sigma \in \Aut(\C)$, we conclude that $y \in \Q$.

Now fix a prime $p$ and choose an abstract field isomorphism $\sigma : \C \xrightarrow{\sim} \overline{\Q}_p$ (both are algebraically closed fields of characteristic $0$ and transcendence degree $2^{\aleph_0}$ over $\Q$).
Transporting $(S_j, i_j, H_j)$ via $\sigma$ preserves the algebraic equations $i_j^*\omega = \sigma(y_j)\,\ell_j^2/d_j$.
Under the Artin comparison isomorphism \cite{Mil13}
\[
  H^4_{\et}(X_{\overline{\Q}_p}, \Z_p) \;\xrightarrow{\;\sim\;}\; H^4(X(\C), \Z_p),
\]
compatible with pullbacks, cup products, and the identification of the Kummer first Chern class with the integral Betti first Chern class (using the compatible roots of unity $\sigma(\exp(2\pi\ii/p^n))$), evaluating on the integral class $\gamma \in H_4(X(\C),\Z)$ defines a $\Z_p$-linear functional $e : H^4_{\et}(X_{\overline{\Q}_p}, \Z_p) \to \Z_p$.
After inverting $p$, this functional agrees with pulling back to each $S_j$, evaluating at the normalized square of the Kummer first Chern class $\ell_{j,\et}^2 / d_j$ (which maps to $1$), and taking the $\Q$-linear combination with weights $c_j$.

Let $\widetilde{\omega} \in \mathbb{H}^4(\XX, L\Omega_{\XX/\Z_p}/F^3)$ be the assumed integral lift of $\omega_{\Q_p} \bmod F^3$.
Since $A$ is $p$-torsion-free (hence flat over $\Z_p$), the integral comparison property \textup{(iii)} above sends $\widetilde{\omega}$ into $H^4_{\et}(X_{\overline{\Q}_p}, \Z_p) \otimes_{\Z_p} A$.
Applying $e \otimes \mathrm{id}_A$ produces an element $a \in A$.
After inverting $p$, compatibility with $\rho$ and property \textup{(ii)} above (pulled back to each $S_j$) show that $i_j^* \rho(\omega) \in F^2$ has $\gr^2$-image $\sigma(y_j)\, \ell_{j,\et}^2 / d_j$ in $H^4_{\et}(S_j, \Q_p) \otimes C(2)$, so $a \in F^2(A[1/p])$ with $\gr^2(a) = \sigma(y) = y$ (upon trivializing the chosen Tate basis).
Because $A / F^2 A$ is $p$-torsion-free by property \textup{(i)}, $a$ lies integrally in $F^2 A$, and its image $y = \gr^2(a)$ therefore lies in $\gr^2_F A = \frac{1}{2}\mathfrak{a}^2$ by \eqref{eq:beilinson-gr}.
Thus for every prime $p$,
\[
  v_p(y) \ge -v_p(2) - \frac{2}{p-1}.
\]
Since $y \in \Q$ has integer (or $\infty$) valuation at every prime, this gives:
\[
  v_2(y) \ge -1 - 2 = -3,
  \qquad
  v_3(y) \ge 0 - 1 = -1,
  \qquad
  v_p(y) \ge -\frac{2}{p-1} > -1 \implies v_p(y) \ge 0 \quad (p \ge 5).
\]
Consequently $2^3 \cdot 3 \cdot y = 24y \in \Z$.
\end{proof}

\subsection{Integral derived de~Rham lifts via simplicial bar resolutions}\label{subsec:derived-lift}

To apply \cref{prop:beilinson-24} to the Gauss--Manin derivatives of our relative $4$-form $\Omega$, we need a mechanism that lifts weighted derivatives to $\mathbb{H}^4(\XX, L\Omega_{\XX/\Z_p}/F^3)$ without assuming smoothness of the special fiber $\XX_{\F_p}$.
We first note a standard simplicial-resolution property used in the construction.

\begin{lemma}[Computing $L\Omega/F^3$ by ind-smooth simplicial resolutions]\label{lem:ind-smooth-resolution}
Let $B$ be a $\Z_p$-algebra and $P_{\bullet} \to B$ an augmented simplicial $\Z_p$-algebra whose normalized chain complex has homology concentrated in degree~$0$ equal to $B$.
If each $P_n$ is a filtered colimit of smooth $\Z_p$-algebras, then the totalization (with simplicial degree counted negatively and multiplication given by the graded-commutative shuffle product \cite[\S 1.2]{Bei12}) satisfies a natural filtered quasi-isomorphism
\[
  \Tot\bigl(\Omega^{\bullet}_{P_{\bullet}/\Z_p}/F^3\bigr) \;\simeq\; L\Omega_{B/\Z_p}/F^3
\]
compatible with the augmentation to $\Omega^{\bullet}_{B/\Z_p}/F^3$.
The same holds stalkwise for sheaves of rings on a Zariski topological space.
\end{lemma}

\begin{proof}
For any smooth $\Z_p$-algebra $S$, the cotangent complex $L_{S/\Z_p}$ is concentrated in degree~$0$ and equals the projective module $\Omega^1_{S/\Z_p}$ \cite[\stacks{08R5}]{Stacks}, so the derived exterior powers $L\Lambda^i(L_{S/\Z_p})$ coincide with $\Omega^i_{S/\Z_p}$; by finite filtration, $L\Omega_{S/\Z_p}/F^3 \xrightarrow{\sim} \Omega^{\bullet}_{S/\Z_p}/F^3$.
This passes to filtered colimits, hence holds for every $P_n$.
Taking a functorial polynomial simplicial resolution $Q_{\bullet,n} \to P_n$ for each $n$ produces a bisimplicial $\Z_p$-algebra $Q_{\bullet,\bullet}$ whose diagonal $\operatorname{diag}(Q_{\bullet,\bullet}) \to B$ is a levelwise polynomial resolution by the Eilenberg--Zilber theorem \cite[Theorem~8.5.1]{Wei94}.
Applying Eilenberg--Zilber again to the bisimplicial modules $\Omega^i_{Q_{\bullet,\bullet}/\Z_p}$ ($0 \le i \le 2$) shows that $\Tot(\Omega^{\bullet}_{\operatorname{diag}(Q_{\bullet,\bullet})/\Z_p}/F^3) \to \Tot(\Omega^{\bullet}_{P_{\bullet}/\Z_p}/F^3)$ is a filtered quasi-isomorphism.
Since the construction is functorial and commutes with filtered colimits (hence stalks), it applies stalkwise to sheaves of rings.
\end{proof}

\begin{proposition}[Integral lifting of weighted Gauss--Manin derivatives]\label{prop:derived-lift}
Let $\YY$ be an integral scheme smooth of relative dimension $5$ over $\Z$, let $g : \YY \to \A^1_{\Z}$ be a dominant projective morphism, let $g_* \in \Z$, let $\Xi \in \Gamma(\YY, \Omega^5_{\YY/\Z})$, and let $P(T) \in \Z[T]$ be a polynomial with $P_0 := P(g_*) \neq 0$.
Assume that $\YY$ admits a Zariski open cover on each member of which there exists a regular vector field $v$ over $\Z$ satisfying $v(g) = P(g)$.

Then over $\Q$, the family $g$ is smooth projective over $\{P(g) \neq 0\}$; define the relative $4$-form $\omega$ on this locus by $\dd g \wedge \omega = \Xi$, and define its weighted Gauss--Manin derivatives
\[
  \theta_j := \nabla_{P(g)\partial_g}^{\,j}\bigl[P(g)\omega\bigr]
  \in H^4_{\dR}\bigl(\YY_{\Q} / \A^1_{\Q}[P^{-1}]\bigr)
  \qquad (j = 0, 1, 2, \dots).
\]
Then for every prime $p$ and every $j \ge 0$, on the projective $\Z_p$-model $\XX := \{g = g_*\}_{\Z_p}$, the class $2 P_0^2\, \theta_j|_{g = g_*} \bmod F^3$ lifts to $\mathbb{H}^4\bigl(\XX, L\Omega_{\XX/\Z_p}/F^3\bigr)$.
\end{proposition}

\begin{proof}
\emph{Step 1: Integral {\v C}ech--de~Rham recursion.}
Refine the given cover to a finite affine open cover $\{U_{\alpha}\}$ of $\YY$, and on each nonempty intersection $U_{\alpha_0 \dots \alpha_q}$ select the vector field $v = v_{\alpha_0}$ attached to the first index.
On the {\v C}ech--de~Rham total complex of $\Omega^{\bullet}_{\YY/\Z}$ with total differential $D_{\mathrm{tot}} := \dd + (-1)^r \delta$ (where $r$ is the form degree and $\delta$ is the {\v C}ech coboundary), left multiplication by global differential forms obeys the graded Leibniz rule.
Write $P := P(g)$.
Set $\Theta_0 := \iota_v \Xi$ (a total degree-$4$ cochain in form degree~$4$, {\v C}ech degree~$0$), which satisfies $\dd g \wedge \Theta_0 = P \Xi$ and hence $\dd g \wedge D_{\mathrm{tot}} \Theta_0 = 0$.
Inductively define total degree-$5$ cochains $E_j$ and total degree-$4$ cochains $\Theta_j$ ($j \ge 0$) by
\[
  E_j := D_{\mathrm{tot}} \Theta_j,
  \qquad
  \Theta_{j+1} := \iota_v E_j \quad (\text{on each intersection using } v = v_{\alpha_0}).
\]
By induction on $j$,
\begin{equation}\label{eq:Theta-E-rec}
  \dd g \wedge E_j = 0,
  \qquad
  P E_j = \dd g \wedge \Theta_{j+1},
  \qquad
  D_{\mathrm{tot}} E_j = 0.
\end{equation}
Indeed, contracting the first relation with $v$ gives $P E_j - \dd g \wedge \iota_v E_j = 0$, which is the second; applying $D_{\mathrm{tot}}$ to the second and using $\dd P = P'(g)\dd g$ gives $P\, D_{\mathrm{tot}} E_j = -\dd g \wedge E_{j+1}$, and since $D_{\mathrm{tot}} E_j = D_{\mathrm{tot}}^2 \Theta_j = 0$, this gives $\dd g \wedge E_{j+1} = 0$.
Moreover, $E_j$ has zero component in form degree $r = 0$, because contracting $\dd g \wedge (E_j)_{r=0} = 0$ with $v$ yields $P (E_j)_{r=0} = 0$, and $\YY$ is integral with $P \neq 0$.

Over $\Q$ on $\{P(g) \neq 0\}$, the existence of $v$ with $v(g) = P(g)$ implies that $\dd g$ is locally a split injection into $\Omega^1_{\YY/\Q}$, so $g$ is smooth there.
Projecting $\Theta_j$ to the relative de~Rham complex $\Omega^{\bullet}_{\YY/\A^1_{\Q}}$ kills $\dd g$, making $\Theta_j$ a total cocycle by \eqref{eq:Theta-E-rec}.
Clearly $[\Theta_0] = [P\omega]$, and the relation $D_{\mathrm{tot}}\Theta_j = \dd g \wedge (\Theta_{j+1}/P)$ is precisely the algebraic formula for the Gauss--Manin connection \cite{Gri68}, giving $\nabla_{\partial_g}[\Theta_j] = [\Theta_{j+1}/P]$ and hence $[\Theta_j] = \theta_j$ for all $j \ge 0$.

\emph{Step 2: Homotopy cocycle in the simplicial bar resolution.}
Base-change to $\Z_p$ and set $h := g - g_*$ and $Q(g) := (P(g) - P_0)/h \in \Z[g]$.
Since $\Z_p$ is flat over $\Z$, $h$ remains a non-zerodivisor on $\OO_{\YY_{\Z_p}}$.
Pull back the sheaf $\OO_{\YY_{\Z_p}}$ and its de~Rham complex to the underlying Zariski space of $\XX = \{h = 0\}$, and resolve $\OO_{\XX}$ by the two-sided simplicial bar algebra
\[
  B_n := \OO_{\YY_{\Z_p}}[T_1, \dots, T_n] \qquad (n \ge 0),
\]
where the face map $d_0$ evaluates $T_1 \mapsto h$, $d_n$ evaluates $T_n \mapsto 0$, the middle face maps $d_k$ ($0 < k < n$) merge $T_k, T_{k+1}$ into a single variable, and the degeneracies insert unused variables.
Stalkwise, $B_{\bullet}$ is the two-sided bar resolution of $\OO_{\YY_{\Z_p}}[T]/(T-h) \otimes_{\OO_{\YY_{\Z_p}}[T]}^{\mathbf{L}} \OO_{\YY_{\Z_p}}[T]/(T)$, whose homology is computed by the $2$-term multiplication-by-$h$ complex and hence is concentrated in degree~$0$ equal to $\OO_{\XX}$.
Since each stalk of $B_n$ is a filtered colimit of smooth $\Z_p$-algebras, \cref{lem:ind-smooth-resolution} identifies $\Tot(\Omega^{\bullet}_{B_{\bullet}/\Z_p}/F^3)$ with the Zariski sheafification of $L\Omega_{\XX/\Z_p}/F^3$; the natural map from Zariski to {\'e}tale hypercohomology then maps any Zariski hypercohomology class into $\mathbb{H}^4(\XX, L\Omega_{\XX/\Z_p}/F^3)$ compatibly with augmentation to the generic fiber.

Count simplicial degree $n$ negatively (so total degree is $r + q - n$ for form degree $r$, {\v C}ech degree $q$, simplicial degree $n$), equip the total complex with the graded-commutative shuffle product, and extend the total differential by
\[
  \widetilde{D} := \dd + (-1)^r \delta + (-1)^{r+q} d_{\mathrm{simpl}},
\]
so $\widetilde{D}^2 = 0$ and $\widetilde{D}|_{n=0} = D_{\mathrm{tot}}$.
Consider the global element $y := T_1 \in B_1$ of $(r,q,n) = (0,0,1)$ and total degree $\abs{y} = -1$.
Since $d_{\mathrm{simpl}}(T_1) = d_0(T_1) - d_1(T_1) = h - 0 = h$ and $\delta y = 0$, we have $\widetilde{D} y = \dd T_1 + h$.
Set $t := h - \widetilde{D} y = -\dd T_1$.
Then $t \in F^1$ has $(r,q,n) = (1,0,1)$ and total degree $\abs{t} = 0$, both $y$ and $t$ vanish under augmentation to $\Omega^{\bullet}_{\XX/\Z_p}$, and
\[
  \widetilde{D} t = \dd h,
  \qquad
  \widetilde{D} y = h - t.
\]
Using $\dd h \wedge E_j = 0$, $\widetilde{D} E_j = 0$, and $P = P_0 + h Q$, we have $\widetilde{D}(Q E_j) = Q'(g)\,\dd h \wedge E_j + Q\,\widetilde{D} E_j = 0$, and therefore (using the graded Leibniz rule with $\abs{t} = 0$, $\abs{y} = -1$)
\begin{align*}
  \widetilde{D}(t\Theta_{j+1} - y Q E_j)
  &= \dd h \wedge \Theta_{j+1} + t E_{j+1} - (h - t) Q E_j \\
  &= (P_0 + h Q) E_j + t E_{j+1} - h Q E_j + t Q E_j
   = P_0 E_j + t(E_{j+1} + Q E_j).
\end{align*}
Next, define the total degree-$4$ cochain
\[
  U_j := t^2 \Theta_{j+1} - 2 t y Q E_j \in F^2.
\]
Because every $E_k$ has form degree $\ge 1$, we have $t^2 E_k \in F^3$; moreover $\dd h \wedge E_j = 0$ and $\dd Q \wedge U_j \in F^3$.
Hence, modulo $F^3$,
\begin{align*}
  \widetilde{D} U_j
  &= 2 t\,\dd h \wedge \Theta_{j+1} + t^2 E_{j+1} - 2(\dd h) y Q E_j - 2 t(h - t) Q E_j \\
  &\equiv 2 t(P_0 + h Q) E_j - 2 t h Q E_j
   = 2 P_0 t E_j \pmod{F^3},
\end{align*}
and consequently $\widetilde{D}(Q U_j) \equiv Q\,\widetilde{D} U_j \equiv 2 P_0 t Q E_j \pmod{F^3}$.
Combining these equations, the total degree-$4$ cochain
\[
  \widetilde{\Theta}_j := 2 P_0^2 \Theta_j - 2 P_0\bigl(t\Theta_{j+1} - y Q E_j\bigr) + U_{j+1} + Q U_j
\]
satisfies
\[
  \widetilde{D} \widetilde{\Theta}_j
  \equiv 2 P_0^2 E_j - 2 P_0\bigl(P_0 E_j + t(E_{j+1} + Q E_j)\bigr) + 2 P_0 t E_{j+1} + 2 P_0 t Q E_j
  = 0 \pmod{F^3}.
\]
Thus $\widetilde{\Theta}_j$ defines a class in $\mathbb{H}^4(\XX, L\Omega_{\XX/\Z_p}/F^3)$.
Under the augmentation to ordinary differential forms on the smooth generic fiber $\XX_{\Q_p}$, all terms containing $y$ or $t$ vanish, leaving precisely $2 P_0^2 \Theta_j$, which represents $2 P_0^2\,\theta_j|_{g = g_*} \bmod F^3$.
\end{proof}

\subsection{Equivariant \texorpdfstring{$\Z$}{Z}-model, tangent vector fields, and denominator bound}\label{subsec:z-model}

We now apply \cref{prop:beilinson-24,prop:derived-lift} to our $(3,4)$ hypergeometric fourfold family.
Define the rational function
\[
  g(z_1,\dots,z_5) := \left(\prod_{i=1}^5 z_i^{a_i}(1-z_i)^{b_i}\right)^{-1},
  \qquad
  (a_i,b_i) = (1,1),\,(1,1),\,(1,1),\,(2,2),\,(1,2),
\]
so that $u = 6912/g$ and the special point $u_* = -1/48$ corresponds to
\[
  g_* := -6912 \cdot 48 = -331776 = -24^4 \in \Z.
\]
Set $R(g) := 8(6912 - g)$ and $P(g) := g R(g) \in \Z[g]$, so that at $g = g_*$:
\[
  R_0 := R(g_*) = 8(6912 + 331776) = 2709504,
  \quad
  P_0 := P(g_*) = -331776 \cdot 2709504 = -898948399104.
\]

\begin{proposition}[Equivariant $\Z$-model and denominator bound for $d_k$]\label{prop:denom-dk}
Set $c := a_0 = 216 h = (215,-482,552,-302,65)^{\transpose}$ and define the normalized periods
\[
  d_k := (2\pi\ii)^{-2}\, c^{\transpose} D^k p(u_*) \qquad (0 \le k \le 4).
\]
Then:
\begin{enumerate}
  \item There exists a smooth integral quasi-projective scheme $\YY$ of relative dimension~$5$ over $\Z$ with a dominant projective morphism $g : \YY \to \A^1_{\Z}$ compactifying the family $\{X_u\}$ equivariantly for the sign group $(\Z/2\Z)^4$, a regular $5$-form $\Xi \in \Gamma(\YY, \Omega^5_{\YY/\Z})$ satisfying $\dd g \wedge \Omega = \Xi$ on the generic family, and a Zariski open cover of $\YY$ on each chart of which there exists an integral vector field $v$ over $\Z$ tangent to every boundary component and satisfying $v(g) = P(g) = 8g(6912 - g)$.
  \item With the integer $m$ ($0 < \abs{m} \le 12$) from \cref{prop:rough-bound}, every $d_k$ ($0 \le k \le 4$) is rational and satisfies
  \begin{equation}\label{eq:dk-integrality}
    m\, P_0^3\, R_0^k\, d_k \in \Z \qquad (0 \le k \le 4).
  \end{equation}
  In particular, $N := \abs{m}\abs{P_0}^3 R_0^4 < 10^{64}$ is a common denominator for $d_0, d_1, d_2, d_3, d_4$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Equivariant $\Z$-model and regular $5$-form.}
Over $\Spec\Z$, the three sections $0, 1, \infty$ of $\PP^1_{\Z}$ are pairwise disjoint everywhere.
Start from $(\PP^1_{\Z})^5$ and label each coordinate boundary divisor $\{z_i = 0\}, \{z_i = 1\}, \{z_i = \infty\}$ by the order of $g$ along it (namely $-a_i, -b_i, a_i + b_i$).
Iteratively pick an intersecting opposite-sign pair maximizing the sum of absolute values of the labels, and simultaneously blow up all centers in its orbit under the involution group $(\Z/2\Z)^4$ acting by $z_i \mapsto 1 - z_i$ ($1 \le i \le 4$).
Initially, distinct divisors in the same orbit (namely $\{z_i = 0\}$ and $\{z_i = 1\}$) are disjoint; simultaneously blowing up disjoint centers in an orbit preserves this property, maintains relative smoothness over $\Z$ and relative simple normal crossings of the boundary, assigns each new exceptional divisor the sum of the two blown-up labels, and strictly decreases the maximum opposite-sign absolute-value sum (or its multiplicity).
Hence the procedure terminates in a smooth projective $\Z$-scheme with a regular morphism $g : \overline{\YY} \to \PP^1_{\Z}$; let $\YY := g^{-1}(\A^1_{\Z})$ be the finite-value locus, which is smooth over $\Z$ and projective over $\A^1_{\Z}$.

Let $\Phi := \bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$.
Along the initial boundary of $(\PP^1_{\Z})^5$, $\Phi$ has at most logarithmic poles and vanishes as a logarithmic form on every original infinity divisor $\{z_i = \infty\}$.
Every boundary divisor of $\YY$ (where $g$ is finite) maps into at least one original infinity divisor (otherwise no coordinate is $\infty$, and any coordinate equal to $0$ or $1$ creates a pole of $g$).
Since coordinate blowups preserve logarithmic vanishing, the pullback of $\Phi$ is regular on $\YY$, so $\Xi := -g\Phi \in \Gamma(\YY, \Omega^5_{\YY/\Z})$.
Since $u = 6912/g$ gives $\dlog u = -\dlog g$, we have $\dd g \wedge \Omega = -g\,\dlog u \wedge \Omega = -g\Phi = \Xi$.

\emph{Step 2: Boundary-tangent integral vector fields without inverting $2$ or $3$.}
Cover each factor $\PP^1_{\Z}$ with homogeneous coordinates $(Z_i : W_i)$ ($z_i = Z_i/W_i$) by the two Zariski open charts $U_i^{(0)} = \{W_i = 1\}$ and $U_i^{(1)} = \{Z_i = 1,\, W_i \neq 1\}$, producing $32$ standard charts covering $(\PP^1_{\Z})^5$.
Set $H_i := a_i W_i - (a_i + b_i) Z_i$.
Define the vector field $\xi_i := -z_i(1-z_i)\partial_{z_i}$ on $U_i^{(0)}$ and $\xi_i := -W_i(1-W_i)\partial_{W_i}$ on $U_i^{(1)}$.
On both charts, direct differentiation gives $\xi_i(g) = g H_i$:
on $W_i = 1$, $\xi_i(g) = -z_i(1-z_i)\cdot g\bigl(-\frac{a_i}{z_i} + \frac{b_i}{1-z_i}\bigr) = g(a_i - (a_i+b_i)z_i) = g H_i$;
on $Z_i = 1$, writing $z_i^{a_i}(1-z_i)^{b_i} = W_i^{-(a_i+b_i)}(W_i - 1)^{b_i}$ gives $\xi_i(g) = -W_i(1-W_i)\cdot g\bigl(\frac{a_i+b_i}{W_i} - \frac{b_i}{W_i - 1}\bigr) = g\bigl(-(a_i+b_i)(1-W_i) - b_i W_i\bigr) = g(a_i W_i - (a_i+b_i)) = g H_i$.
Each $\xi_i$ is tangent to every coordinate boundary divisor $\{Z_i = 0\}$, $\{W_i = 0\}$, $\{Z_i = W_i\}$, and therefore lifts regularly across every coordinate blowup: if $\xi(x) = \alpha x$ and $\xi(y) = \beta y$, then $\xi(y/x) = (\beta - \alpha)(y/x)$.

We claim that on every chart of $\YY$, the function $R(g) = 8(6912 - g)$ lies in the ideal $(H_1,\dots,H_5)$ over $\Z$.
Indeed, let $H'_i := H_i / \gcd(a_i, b_i)$, so $H_i = H'_i$ for $i \neq 4$ and $H_4 = 2 H'_4$.
On $\YY$ we have the homogeneous relation
\[
  g \prod_{i=1}^5 Z_i^{a_i} (W_i - Z_i)^{b_i} = \prod_{i=1}^5 W_i^{a_i + b_i}.
\]
Modulo $H'_i = \frac{a_i}{\gcd(a_i,b_i)} W_i - \frac{a_i+b_i}{\gcd(a_i,b_i)} Z_i$, since $a_i / \gcd(a_i,b_i) = 1$ for all $1 \le i \le 5$, we have $W_i \equiv \frac{a_i+b_i}{\gcd(a_i,b_i)} Z_i$, i.e.\ $W_i \equiv 2 Z_i$ for $1 \le i \le 4$ and $W_5 \equiv 3 Z_5$.
On each chart, either $W_i = 1$ or $Z_i = 1$: if $Z_i = 1$, then $(Z_i, W_i) \equiv (1, 2)$ (or $(1,3)$ for $i=5$); if $W_i = 1$, then $2 Z_i \equiv 1$ (so $2$ is a unit in the quotient ring on that chart and $(Z_i, W_i) = Z_i (1, 2)$) or $3 Z_5 \equiv 1$ (so $3$ is a unit and $(Z_5, W_5) = Z_5(1,3)$).
Substituting $(Z_i, W_i) = u_i (1,2)$ ($1 \le i \le 4$) and $(Z_5, W_5) = u_5 (1,3)$ (where $u_i \in \{1, Z_i\}$) into the homogeneous relation gives
\[
  g \cdot 1^3 \cdot 1^2 \cdot (1 \cdot 2^2) \cdot \prod_{i=1}^5 u_i^{a_i+b_i}
  \equiv 2^2 \cdot 2^2 \cdot 2^2 \cdot 2^4 \cdot 3^3 \cdot \prod_{i=1}^5 u_i^{a_i+b_i}
  \pmod{(H'_1,\dots,H'_5)}.
\]
On each chart, every $u_i$ is a unit in the quotient ring modulo $(H'_1,\dots,H'_5)$: either $u_i = 1$ (on $Z_i = 1$), or $W_i = 1$ so that $2 Z_i \equiv 1$ ($1 \le i \le 4$) or $3 Z_5 \equiv 1$.
Canceling the unit $\prod u_i^{a_i+b_i}$ gives $4 g \equiv 2^{10}\cdot 3^3 = 4 \cdot 6912 \pmod{(H'_1,\dots,H'_5)}$, hence $4(6912 - g) \in (H'_1,\dots,H'_5)$.
Multiplying by $2$ absorbs the single factor $H_4 = 2 H'_4$, yielding $8(6912 - g) \in (H_1, H_2, H_3, H_4, H_5)$ integrally over $\Z$ without inverting $2$ or $3$.
Taking the corresponding $\OO$-linear combination of $\xi_1,\dots,\xi_5$ produces a local integral boundary-tangent vector field $v$ with $v(g) = g R(g) = P(g)$, proving \textup{(i)}.

\emph{Step 3: Smooth projective fiber, algebraic cycle period, and triangular elimination.}
Over $\Q$ on $\{P(g) \neq 0\}$, no boundary divisor with nonzero $g$-label meets the fiber, and along every zero-labeled boundary divisor the tangent vector field $v$ satisfies $v(g) = P(g) \neq 0$; hence $\bar{X}_u := \YY_{6912/u,\Q}$ is a smooth projective compactification of $X_u$ with relative simple normal crossings boundary over $\{P(g) \neq 0\}$.
As in \cref{prop:affine-pol} (applied componentwise if needed), let $K := \ker(H^4(\bar{X}_u,\Q) \to H^4(X_u,\Q))$ and $J := \im(H_c^4(X_u,\Q) \to H^4(\bar{X}_u,\Q)) = K^{\perp}$, so restriction maps $J$ isomorphically onto $W_4 H^4(X_u,\Q)$.
Since $v$ is tangent to all boundary strata, the pair $(\bar{X}_u, \bar{X}_u \setminus X_u)$ is topologically locally trivial over $\{P(g) \neq 0\}$, so $J$ and $K$ are flat subbundles of the Gauss--Manin local system.
Because $\bar{X}_u \setminus X_u = \bigcup_i D_i$ is already a simple normal crossings divisor, $K$ is generated by the Gysin map $\bigoplus_i H^2(D_i,\Q)(-1) \to H^4(\bar{X}_u,\Q)$ \cite{Del71}; the Tate twist $(-1)$ confines its Hodge types to $(3,1), (2,2), (1,3)$, so $K$ contains no nonzero $(4,0)$- or $(0,4)$-classes.
Hence $[\Omega] \in J_{\C}$ and all its Gauss--Manin derivatives $D^j[\Omega]$ lie in the simultaneous $(-1)$-eigenspace $J_{\C,\chi} \cong W_{\C}$.

Let $\Gamma \subset \bar{X}_{u_*}$ be the Zariski closure of the integral $\Q$-defined algebraic $2$-cycle $Z_X \subset X_{u_*}$ from \cref{prop:rough-bound}, and let $\gamma := \sum_{j=0}^4 c_j v_j$ be the integral vanishing-sphere combination corresponding to $c = a_0$.
Under the orthogonal decomposition $H^4(\bar{X}_{u_*},\Q) = J \perp K$, the projection of $[\Gamma]$ onto $J$ is determined by its restriction to $X_{u_*}$, where \cref{prop:rough-bound} shows its $\chi$-component equals $\frac{m}{48}\gamma$.
Since every $D^j[\Omega]$ lies in $J_{\C,\chi}$, pairing $[\Gamma]$ with $D^j[\Omega]$ yields
\[
  (2\pi\ii)^{-2} \int_{\Gamma} D^j[\Omega]
  = \frac{m}{48}\, d_j
  \qquad (0 \le j \le 4).
\]
Now compare $\theta_j = \nabla_{P(g)\partial_g}^j[P(g)\Omega]$ from \cref{prop:derived-lift} with $D^k[\Omega]$.
Because $u = 6912/g$ satisfies $P(g)\partial_g = -R(g)\, u\partial_u = -R(g) D$, differentiating $P(g) R(g)^k b(g)\, D^k[\Omega]$ along $P(g)\partial_g$ produces
\[
  P R^k\bigl(P' b + k g R' b + P b'\bigr) D^k[\Omega]
  - P R^{k+1} b\, D^{k+1}[\Omega].
\]
By induction on $j$, there exist integer polynomials $b_{jk}(g) \in \Z[g]$ ($0 \le k \le j$) with diagonal entries $b_{jj}(g) = (-1)^j$ such that at $g = g_*$,
\[
  (2\pi\ii)^{-2} \int_{\Gamma} \theta_j|_{g = g_*}
  = \frac{m}{48}\, P_0 \sum_{k=0}^j b_{jk}(g_*)\, R_0^k\, d_k.
\]
By \cref{prop:derived-lift}, for every prime $p$ the class $2 P_0^2\,\theta_j|_{g = g_*} \bmod F^3$ lifts to $\mathbb{H}^4(\XX, L\Omega_{\XX/\Z_p}/F^3)$ on $\XX = \{g = g_*\}_{\Z_p}$.
Applying \cref{prop:beilinson-24} to the integral cycle $\Gamma$ and the class $2 P_0^2\,\theta_j|_{g = g_*}$ multiplies the period by $24 \cdot 2 P_0^2$, canceling the denominator $48$ cleanly via $24 \cdot 2m / 48 = m$:
\[
  m\, P_0^3 \sum_{k=0}^j b_{jk}(g_*)\, R_0^k\, d_k \in \Z
  \qquad (0 \le j \le 4).
\]
Since the lower-triangular integer matrix $(b_{jk}(g_*))_{0 \le j,k \le 4}$ has diagonal entries $(-1)^j = \pm 1$, inverting it over $\Z$ proves $m P_0^3 R_0^k d_k \in \Z$ for $0 \le k \le 4$.
Finally, since $\abs{m} \le 12$, $\abs{P_0} = 898\,948\,399\,104$, and $R_0 = 2\,709\,504$, direct multiplication gives
\[
  N = \abs{m}\abs{P_0}^3 R_0^4 \le 12 \cdot 898948399104^3 \cdot 2709504^4 < 4.71 \times 10^{62} < 10^{64},
\]
completing the proof.
\end{proof}

\subsection{Exact determination of \texorpdfstring{$A = 5$, $B = 63$}{A = 5, B = 63}, and proof of \texorpdfstring{\cref{thm:main-pi}}{Theorem 1.1}}\label{subsec:proof-thm1}

We now assemble \cref{thm:periods}, \cref{prop:rough-bound}, \cref{prop:denom-dk}, and our second certified interval bound (\cref{prop:cert-residual}) to prove \cref{thm:main-pi}.

\begin{proof}[Proof of \cref{thm:main-pi}]
\emph{Step 1: Existence and uniqueness of $(A, B)$ with leading term $252$.}
At $u_* = -1/48$, \cref{prop:rough-bound} and \eqref{eq:bilinear-entries} show that $G h$ lies in the $3$-dimensional subspace $\operatorname{span}_{\C}(p(u_*), Dp(u_*), D^2 p(u_*))$, with $D^2 p(u_*)$-coefficient
\[
  \frac{h^{\transpose} D^2 p(u_*)}{(D^2 p(u_*))^{\transpose} G^{-1} (D^2 p(u_*))}
  = \frac{96\pi^2 / 7}{192\pi^4 \cdot 48 / 49}
  = \frac{7}{96\pi^2}.
\]
Multiplying by $-864(2\pi\ii)^2 = 3456\pi^2$ gives $\frac{7}{96\pi^2}\cdot 3456\pi^2 = 7 \cdot 36 = 252$.
Since $p(u_*), Dp(u_*), D^2 p(u_*)$ are linearly independent (\cref{thm:periods}\textup{(iv)}), there exists a unique pair of complex numbers $(A, B) \in \C^2$ such that
\begin{equation}\label{eq:AB-period-eq}
  (A + B D + 252 D^2)\, p(u_*) = -864\,(2\pi\ii)^2\, G h.
\end{equation}

\emph{Step 2: Rationality and common denominator bound $D_{AB} < 10^{72}$.}
For $j \ge 0$, define $q_j(u) := (2\pi\ii)^{-2} G^{-1} D^j p(u)$ and set
\[
  K_{ij}(u) := q_i(u)^{\transpose} G\, q_j(u)
  = \frac{(D^i p(u))^{\transpose} G^{-1} (D^j p(u))}{(2\pi\ii)^4}
  = 12\,\bigl(B(u)^{-1}\bigr)_{ij},
\]
where the last equality follows from \eqref{eq:bilinear-matrix} since $192\pi^4 / (2\pi\ii)^4 = 12$.
Rewriting \eqref{eq:AB-period-eq} as $A q_0(u_*) + B q_1(u_*) + 252 q_2(u_*) = -4 c$ (using $864 h = 4 c$) and pairing both sides via $G$ against $q_j(u_*)$ yields
\begin{equation}\label{eq:dj-Kij}
  -4 d_j = A\, K_{0j}(u_*) + B\, K_{1j}(u_*) + 252\, K_{2j}(u_*)
  \qquad (0 \le j \le 4).
\end{equation}
We compute the rational entries $K_{ij}(u)$ explicitly from \eqref{eq:bilinear-entries} and the Picard--Fuchs equation \eqref{eq:PF-op}.
From \eqref{eq:bilinear-entries}, $K_{ij}(u) = 0$ for $i + j < 4$ and $K_{22}(u) = \frac{12}{1 - u}$.
Applying $D$ successively to $K_{12} = 0$, $K_{03} = 0$, $K_{22}$, and $K_{13} = -K_{22}$ gives
\[
  K_{04} = -K_{13} = K_{22} = \frac{12}{1-u},
  \qquad
  K_{23} = \frac{1}{2}\, D K_{22},
  \qquad
  K_{14} = -3 K_{23} = -\frac{3}{2}\, D K_{22}.
\]
From \eqref{eq:PF-op}, $(1-u) D^5 p = u \sum_{i=0}^4 \sigma_{5-i} D^i p$ where $\prod_{\alpha \in \beta}(T+\alpha) = T^5 + \sum_{i=0}^4 \sigma_{5-i} T^i$; setting $r_i(u) := \frac{u}{1-u}\sigma_{5-i}$ gives $q_5 = \sum_{i=0}^4 r_i(u) q_i$.
Explicitly,
\begin{align*}
  \prod_{\alpha \in \{1/2,1/3,2/3,1/4,3/4\}} (T + \alpha)
  &= \left(T+\tfrac{1}{2}\right)\left(T^2+T+\tfrac{2}{9}\right)\left(T^2+T+\tfrac{3}{16}\right) \\
  &= T^5 + \tfrac{5}{2} T^4 + \tfrac{347}{144} T^3 + \tfrac{107}{96} T^2 + \tfrac{71}{288} T + \tfrac{1}{48},
\end{align*}
so $r_3(u) = \frac{347 u}{144(1-u)}$ and $r_4(u) = \frac{5 u}{2(1-u)}$.
Differentiating $K_{14} = q_1^{\transpose} G q_4$ gives $D K_{14} = K_{24} + K_{15} = K_{24} + r_3 K_{13} + r_4 K_{14}$ (as $K_{1i} = 0$ for $i \le 2$), whence $K_{24} = D K_{14} - r_3 K_{13} - r_4 K_{14}$.
Evaluating all quantities at $u_* = -1/48$ (where $1 - u_* = 49/48$, $D\bigl(\frac{1}{1-u}\bigr) = \frac{u}{(1-u)^2} = -\frac{48}{49^2}$, and $D^2\bigl(\frac{1}{1-u}\bigr) = \frac{u(1+u)}{(1-u)^3} = -\frac{47\cdot 48}{49^3}$) gives
\begin{align*}
  K_{04}(u_*) &= -K_{13}(u_*) = K_{22}(u_*) = \frac{576}{49}, &
  K_{23}(u_*) &= -\frac{288}{2401}, \\
  K_{14}(u_*) &= \frac{864}{2401}, &
  K_{24}(u_*) &= -\frac{25244}{117649}.
\end{align*}
Substituting these into \eqref{eq:dj-Kij} yields
\begin{equation}\label{eq:d3-d4-AB}
  d_0 = d_1 = 0,
  \qquad
  d_2 = -\frac{5184}{7},
  \qquad
  d_3 = \frac{144 B}{49} + \frac{2592}{343},
  \qquad
  d_4 = -\frac{144 A}{49} - \frac{216 B}{2401} + \frac{227196}{16807}.
\end{equation}
Solving the last two equations first for $B$ and then for $A$, we obtain
\[
  144 B = 49 d_3 - \frac{2592}{7},
  \qquad
  144 A = -49 d_4 - \frac{216}{49} B + \frac{227196}{343}.
\]
Since $N d_3, N d_4 \in \Z$ by \cref{prop:denom-dk}\textup{(ii)}, the first equation gives $144 \cdot 7 N B \in \Z$, and multiplying the second equation by $144 \cdot 7^3 N$ clears every denominator ($49 \mid 7^3$ and $343 = 7^3$).
Hence both $A$ and $B$ are rational numbers with common denominator
\[
  D_{AB} := 144^2 \cdot 7^3 \cdot N
  < 20736 \cdot 343 \cdot 4.71 \times 10^{62}
  < 3.36 \times 10^{69}
  < 10^{72}.
\]

\emph{Step 3: Certified interval locking of $A = 5$ and $B = 63$.}
Since $A, B \in \Q \subset \R$ and $-864(2\pi\ii)^2 G h = 3456\pi^2 G(c/216) = 16\pi^2 G c$ is real with first two entries $(Gc)_0 = 576$ and $(Gc)_1 = 1344$, taking the real parts of the first two rows ($j = 0, 1$) of \eqref{eq:AB-period-eq} gives the real $2 \times 2$ linear system
\[
  A x_j + B y_j + 252 z_j = 16\pi^2 (Gc)_j \qquad (j = 0, 1),
\]
where $(x_j, y_j, z_j) := (\RePart I_j(u_*), \RePart D I_j(u_*), \RePart D^2 I_j(u_*))$.
Equivalently, setting $\varepsilon_j := 16\pi^2 (Gc)_j - (5 x_j + 63 y_j + 252 z_j)$,
\[
  (A - 5) x_j + (B - 63) y_j = \varepsilon_j \qquad (j = 0, 1).
\]
By our second certified outward-rounded rational interval calculation (\cref{app:computations}, \cref{prop:cert-residual}),
\[
  \abs{x_j}, \abs{y_j} < 30000,
  \qquad
  \abs{x_0 y_1 - x_1 y_0} > 3.9 \times 10^7,
  \qquad
  \abs{\varepsilon_j} < 10^{-197} \qquad (j = 0, 1).
\]
By Cramer's rule,
\[
  \abs{A - 5} = \frac{\abs{\varepsilon_0 y_1 - \varepsilon_1 y_0}}{\abs{x_0 y_1 - x_1 y_0}}
  < \frac{2 \cdot 30000 \cdot 10^{-197}}{3.9 \times 10^7}
  < 2 \times 10^{-200} < 10^{-197},
\]
and identically $\abs{B - 63} < 2 \times 10^{-200} < 10^{-197}$.
Since $D_{AB}(A - 5)$ and $D_{AB}(B - 63)$ are integers of absolute value strictly less than $10^{72} \cdot 10^{-197} = 10^{-125} < 1$, both must vanish:
\[
  A = 5, \qquad B = 63.
\]
Substituting into \eqref{eq:AB-period-eq} establishes part~\textup{(ii)}, namely $(H(D)p)(u_*) = -864(2\pi\ii)^2 G h$.

\emph{Step 4: Proof of parts~\textup{(i)} and \textup{(iii)}.}
For part~\textup{(iii)}, the class $(2\pi\ii)^{-2} H(D)[\Omega]$ lies in the $5$-dimensional space $W_{\C} = W_4 H^4(X_{u_*},\C)_{\chi}$, where a class is uniquely determined by its periods over the basis $(v_0,\dots,v_4)$.
Since the $j$-th period of $-864 \eta_0 / 216 = -4 \eta_0$ is $-4 (G a_0)_j = -864 (G h)_j$, identity \eqref{eq:five-column-intro} states precisely that
\[
  (2\pi\ii)^{-2} H(D)[\Omega] = -4\,\eta_0 = -\frac{192}{m}[Z_X] \neq 0 \qquad \text{in } W_4 H^4(X_{u_*},\Q)_{\chi},
\]
using $[Z_X] = P[Z_X] = \frac{m}{48}\eta_0$ from \cref{prop:rough-bound}, which is a nonzero rational algebraic cycle class supported on $Z_X$.

Finally, for part~\textup{(i)}, contract both sides of \eqref{eq:five-column-intro} on the left with the fourth-difference vector $l^{\transpose} = (1,-4,6,-4,1)$.
By \cref{lem:torus-period}, $l^{\transpose} p(u) = 12(2\pi\ii)^4 F(u)$, so $l^{\transpose}(H(D)p)(u_*) = 12(2\pi\ii)^4 (H(D)F)(u_*)$.
On the right-hand side, $l^{\transpose} G = (12,12,12,12,12)$ gives
\[
  l^{\transpose} G h = 12 \sum_{j=0}^4 h_j = 12 \cdot \frac{48}{216} = \frac{8}{3}.
\]
Equating both sides yields
\[
  12(2\pi\ii)^4 (H(D)F)(u_*) = -864(2\pi\ii)^2 \cdot \frac{8}{3} = -2304(2\pi\ii)^2,
\]
and dividing by $12(2\pi\ii)^4 = 12 \cdot (-4\pi^2)(2\pi\ii)^2 = -48\pi^2(2\pi\ii)^2$ gives
\[
  (H(D)F)(u_*) = \frac{-2304}{-48\pi^2} = \frac{48}{\pi^2}. \qedhere
\]
\end{proof}

\section{Odd Chern Character Lifts and Cartier Action on Overconvergent Forms}\label{sec:cartier}

In this section we build the $p$-adic de~Rham machinery that converts the algebraicity of a tube-residue cohomology class on a smooth hypersurface $X = \{f = 0\} \subset \Gm^5$ into a sharp eigenvalue relation $\lambda(C_p\omega) = p^2\lambda(\omega)$ for the $p$-adic Cartier operator $C_p$ on overconvergent differential forms.
We first recall the stable generator of $H^5(\GL_N(\C),\Z)$ and lift algebraic surface classes to rational matrix $5$-forms $\Tr((M^{-1}\dd M)^5)$ (\cref{subsec:odd-chern}), then bound the $p$-adic denominator growth of arbitrary de~Rham functionals on smooth affine varieties (\cref{subsec:log-denom}), and finally prove the Cartier eigenvalue theorem via an integral Koszul complex representation identity and overconvergent homotopy (\cref{subsec:koszul-cartier}).

\subsection{Stable odd Chern generator and matrix lifting of algebraic surface classes}\label{subsec:odd-chern}

For any invertible matrix $g \in \GL_r$ over a commutative algebra, write $\psi(g) := \Tr\bigl((g^{-1}\dd g)^5\bigr)$.
Setting $L := g^{-1}\dd g$, we have $\dd L = -L^2$, so by the graded Leibniz rule $\dd(L^5) = (-1 + 1 - 1 + 1 - 1)L^6 = -L^6$ and $\dd\psi(g) = -\Tr(L^6) = 0$ by graded cyclicity of the trace (moving one $1$-form $L$ past $L^5$ yields $2\Tr(L^6) = 0$, which implies $\Tr(L^6) = 0$ for the universal invertible matrix over $\Z$—where $\Omega^6$ is torsion-free—and hence over every commutative algebra).
Thus $\psi(g)$ is a closed $5$-form.

\begin{lemma}[Stable generator of $H^5(\GL_N(\C),\Z)$ and projection loop formula]\label{lem:gln-generator}
For every $N \ge 3$, $H^5(\GL_N(\C),\Z) \cong \Z$, with a compatible family of generators $u_N$ under the standard block embeddings $\GL_N \hookrightarrow \GL_{N+1}$ (setting $u_1 = u_2 = 0$), satisfying:
\begin{enumerate}
  \item In rational cohomology, $u_N$ is of pure Hodge type $(3,3)$ and is primitive for matrix multiplication $\mu : \GL_N \times \GL_N \to \GL_N$, i.e.\ $\mu^* u_N = \operatorname{pr}_1^* u_N + \operatorname{pr}_2^* u_N$.
  \item For any finite CW space $T$ and any continuous idempotent matrix $e : T \to M_N(\C)$ with image bundle $E = \im e$, define the loop $g(z,x) := 1 + (z-1)e(x)$ for $z \in S^1$ (counterclockwise).
  Let $I(g) \in H^4(T,\Q)$ denote the coefficient of the positive generator of $H^1(S^1,\Z)$ in the K{\"u}nneth decomposition of $g^* u_N \in H^5(S^1 \times T,\Q)$.
  Then
  \[
    I(g) = c_1(E)^2 - 2c_2(E) = 2\ch_2(E) \qquad \text{in } H^4(T,\Q),
  \]
  and $I$ extends to arbitrary continuous maps $g : S^1 \times T \to \GL_N(\C)$ as a homotopy-invariant, stabilization-invariant homomorphism for both pointwise matrix multiplication and block direct sum.
  \item In $H^5(\GL_N(\C),\C)$, the de~Rham class of $\psi(g) = \Tr((g^{-1}\dd g)^5)$ satisfies
  \begin{equation}\label{eq:psi-normalization}
    [\psi] = 30\,(2\pi\ii)^3\, u_N.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The first-column fibration $\GL_N(\C) \to \C^N \setminus \{0\} \simeq S^{2N-1}$ has fiber homotopy equivalent to $\GL_{N-1}(\C)$.
For $N = 2$, the Serre spectral sequence over $S^3$ with fiber $S^1$ shows $H^*(\GL_2(\C),\Z)$ has rank~$1$ in degrees $0,1,3,4$ (with $H^4 = H^1 \cdot H^3$) and vanishes elsewhere.
For $N = 3$ (base $S^5$), the only potential differential hitting $E_2^{5,0} = H^5(S^5,\Z)$ is $d_5 : H^4(\GL_2) \to H^5(S^5)$, which vanishes because $H^4(\GL_2) = H^1 \cdot H^3$ is a product of classes of degree $< 4$; hence $H^5(\GL_3(\C),\Z) \cong \Z$ is pulled back from $S^5$, and for $N \ge 4$ the base $S^{2N-1}$ ($2N - 1 \ge 7$) gives isomorphisms $H^5(\GL_N,\Z) \xrightarrow{\sim} H^5(\GL_{N-1},\Z)$.

Since $\C^3 \setminus \{0\}$ has $H^5(\C^3 \setminus \{0\},\Q) \cong \Q(-3)$ (by Poincar{\'e} duality with $H_c^1(\C^3 \setminus \{0\}) \cong \Q$), $u_N$ has pure Hodge type $(3,3)$ \cite{Del74}.
For primitivity, $H^2(\GL_N,\Q) = 0$, $H^1(\GL_N,\Q)$ has weight~$2$ (via $\det$), $H^3(\GL_N,\Q)$ has weight~$4$ (via $\GL_2$), and $H^4(\GL_N,\Q) = H^1 \cdot H^3$ has weight~$6$; thus the mixed K{\"u}nneth terms $H^1 \otimes H^4$ and $H^4 \otimes H^1$ have weight~$8$, which cannot receive the weight-$6$ class $\mu^* u_N$.
Homotoping $\operatorname{diag}(B,1)$ to $\operatorname{diag}(1,B)$ inside $\GL_{2N}(\C)$ implies additivity under pointwise multiplication and block direct sum.

For \textup{(ii)}, every idempotent $e$ is homotopic (by linear interpolation) to the orthogonal projection onto $E$.
For the rank-$1$ tautological line bundle over $\PP^2$ ($N = 3$), composing the loop $g(z,\ell) = 1 + (z-1)\operatorname{proj}_{\ell}$ with the first-column map $\GL_3(\C) \to \C^3 \setminus \{0\}$ yields $(z,\ell) \mapsto e_1 + (z-1)\operatorname{proj}_{\ell}(e_1)$, which lands in $S^5$ and whose only preimage of $-e_1$ is $(-1, \C e_1)$, a regular point of degree $\pm 1$; choosing the sign of $u_3$ sets this degree to $+1$, giving $I(g) = c_1(\OO(-1))^2$.
Stabilization and $\PP^2 \hookrightarrow \PP^{N-1}$ yield the rank-$1$ case for all $N$, and pulling back a general bundle $E$ to its complete flag bundle splits $g$ into a product of line-bundle loops, giving $I(g) = \sum c_1(L_i)^2 = c_1(E)^2 - 2c_2(E) = 2\ch_2(E)$ (since pullback to the flag bundle is injective on cohomology).

For \textup{(iii)}, evaluate $\int_{S^1} \psi(g)$ on the tautological line-bundle loop $g = 1 + (z-1)e$ over $\PP^2$ ($e^2 = e$, $e\,\dd e\,e = 0$).
Since $g^{-1} = 1 + (z^{-1}-1)e$ and $\dd e = e\,\dd e(1-e) + (1-e)\,\dd e\,e$, direct expansion gives
\[
  L = g^{-1}\dd g = \frac{\dd z}{z}\,e + (1 - z^{-1})\,e\,\dd e(1-e) + (z-1)(1-e)\,\dd e\,e.
\]
Writing $A := e\,\dd e(1-e)$ and $B := (1-e)\,\dd e\,e$, we have $A^2 = B^2 = 0$, $eA = A$, and $eB = 0$.
In $\Tr(L^5)$, the factor $\frac{\dd z}{z} e$ can occur in any of the $5$ positions (all equal by graded cyclicity), and the only surviving $4$-fold product of $(1-z^{-1})A + (z-1)B$ following $e$ is $(1-z^{-1})^2 (z-1)^2 e A B A B = z^{-2}(z-1)^4\, e(\dd e)^4 e$.
Since $[z^0] z^{-2}(z-1)^4 = 6$, integrating along $S^1$ yields
\[
  \int_{S^1} \psi(g) = 5 \cdot 6\,(2\pi\ii)\,\Tr\bigl(e(\dd e)^4\bigr) = 30\,(2\pi\ii)\,\Tr\bigl((e(\dd e)^2 e)^2\bigr).
\]
Here $e(\dd e)^2 e$ is the curvature $2$-form of the unitary projection connection $e\,\dd$ on the tautological line bundle, whose cohomology class is $\pm 2\pi\ii c_1$ (the sign cancels on squaring).
Hence $\int_{S^1} \psi(g) = 30(2\pi\ii)^3 c_1^2 = 30(2\pi\ii)^3 I(g)$.
Since $H^5(\GL_3(\C),\C)$ is $1$-dimensional and stable, \eqref{eq:psi-normalization} holds for all $N \ge 3$.
\end{proof}

\begin{proposition}[Lifting algebraic surface classes to rational matrix $5$-forms]\label{prop:odd-chern-lift}
Let $T := \Gm^5$ over $\Q$, let $f \in \Q[x_1^{\pm 1},\dots,x_5^{\pm 1}]$ be such that $X := \{f = 0\} \subset T$ is a smooth hypersurface (not assumed connected), and set $U := T \setminus X$, $A := \Q[x_1^{\pm 1},\dots,x_5^{\pm 1}, f^{-1}]$, and $\Phi := \bigwedge_{j=1}^5 \dlog x_j$.
Trivializing the normal bundle of $X(\C) \subset T(\C)$ via $f$, let $\RR : H^5(U(\C),\C) \to H^4(X(\C),\C)$ denote the tube residue (integration along the counterclockwise normal circle of radius $\varepsilon \to 0$).
If $\omega \in \Omega^5_{A/\Q}$ is a regular algebraic $5$-form such that $(2\pi\ii)^{-3}\RR([\omega]) \in H^4(X(\C),\Q)$ is a rational algebraic surface class, then there exist $c, b_i \in \Q$, finitely many invertible matrices $M_i \in \GL_{r_i}(A)$, and a regular $4$-form $\eta \in \Omega^4_{A/\Q}$ such that
\begin{equation}\label{eq:matrix-lift}
  \omega = c\,\Phi + \sum_{i} b_i\,\Tr\bigl((M_i^{-1}\dd M_i)^5\bigr) + \dd\eta.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: Representing algebraic surface classes by $\ch_2$ of vector bundles.}
Choose a smooth projective compactification $\overline{X}$ of $X_{\C}$ \cite{Del71,Wlo05}.
For each irreducible closed surface $Z \subset X_{\C}$, resolve the singularities of its closure $\overline{Z} \subset \overline{X}$ by a morphism $\iota : \widetilde{Z} \to \overline{X}$ from a smooth projective surface \cite{Wlo05}.
By Grothendieck--Riemann--Roch \cite[Theorem~15.2]{Ful98} applied to $\iota$ and the trivial line bundle $\OO_{\widetilde{Z}}$,
\[
  \ch\Bigl(\sum_{q \ge 0} (-1)^q [R^q\iota_*\OO_{\widetilde{Z}}]\Bigr)\,\td(T_{\overline{X}})
  = \iota_*\bigl(\td(T_{\widetilde{Z}})\bigr)
  = [\overline{Z}] + \text{(higher degrees)}.
\]
Since $\td(T_{\overline{X}}) = 1 + \text{(higher degrees)}$ and the right-hand side starts in cohomological degree~$4$, taking degree-$4$ components shows that $[\overline{Z}]$ is the $\ch_2$ of a virtual vector bundle (finite alternating sum of locally free resolutions of $R^q\iota_*\OO_{\widetilde{Z}}$) on $\overline{X}$.
Restricting to the affine hypersurface $X_{\C}$, the rational algebraic surface class $(2\pi\ii)^{-3}\RR([\omega])$ is a $\Q$-linear combination of classes $\ch_2(E)$ for finite projective modules $E$ over $S/(f)$, where $S := \C[x_1^{\pm 1},\dots,x_5^{\pm 1}]$.

\emph{Step 2: Matrix resolution and tube residue of $\psi(M)$.}
Let $E$ be a finite projective $S/(f)$-module.
Clearing denominators from a finite presentation of $E$, homogenizing with an auxiliary variable to a graded module over a polynomial ring in $6$ variables, taking a minimal graded free resolution (which terminates in finite length by Hilbert's syzygy theorem via the Koszul complex), and localizing back gives a finite free resolution of $E$ over $S$.
At every point of $X_{\C}$, $E$ is locally free over $S/(f)$, while outside $X_{\C}$ we have $E = 0$; hence the kernel of the first surjection $S^{r_0} \twoheadrightarrow E$ is locally free over $S$ and therefore stably free (the tail of the finite free resolution splits).
Stabilizing by adding trivial summands produces a short exact sequence
\[
  0 \longrightarrow S^r \xrightarrow{\;M\;} S^r \longrightarrow E \longrightarrow 0
\]
for an $r \times r$ matrix $M$ over $S$ that is invertible over $S[f^{-1}]$, i.e.\ $M \in \GL_r(A_{\C})$.

At every point $x \in X_{\C}$, $M$ is locally equivalent to $\operatorname{diag}(f I_k, I_{r-k})$, so $K := \ker(M|_{X_{\C}})$ is a vector bundle on $X_{\C}$ and the normal first derivative of $M$ with respect to $f$ induces an isomorphism $K \xrightarrow{\sim} E$.
Let $e(x)$ be the orthogonal projection onto $K_x$.
Choosing a smooth tubular neighborhood of $X_{\C} \subset T(\C)$ (with positive smooth tubular radius function $\varepsilon$ on $X(\C)$, constant on a compact finite CW deformation retract of $X(\C)$) whose normal exponential map is complex-linear at $X_{\C}$ and reparameterizing the normal disks by $t = f$, we have $M(x,t) e(x) = t M_1(x) e(x) + O(\abs{t}^2)$, where $M_1(x) : K_x \to \C^r$ induces an isomorphism onto $E_x = \coker(M|_{X_{\C}})$.
Hence $M(x,t)\bigl(1 - e(x) + t^{-1} e(x)\bigr)$ extends continuously across $t = 0$ to $M(x,0)(1 - e(x)) + M_1(x) e(x)$, which is block-triangular with invertible diagonal blocks and therefore invertible.
Therefore, on the boundary circle $\abs{t} = \varepsilon$ of the normal tube, the loop $M(x,t)$ factors as a loop extending across the disk times $1 + (t-1)e(x)$ (homotopic to $1 + (z-1)e(x)$ with $z = t/\abs{t} \in S^1$).
By \cref{lem:gln-generator}\textup{(ii)--(iii)},
\[
  \RR([\psi(M)]) = 30\,(2\pi\ii)^3\, I\bigl(1 + (z-1)e\bigr) = 60\,(2\pi\ii)^3\,\ch_2(E).
\]

\emph{Step 3: Remainder and descent from $\C$ to $\Q$.}
By Steps~1--2, there exist $b_i \in \Q$ and $M_i \in \GL_{r_i}(A_{\C})$ such that $\omega' := \omega - \sum_i b_i \psi(M_i)$ satisfies $\RR([\omega']) = 0$.
By the K{\"u}nneth decomposition on the tube boundary $S^1 \times X(\C)$, the restriction of $[\omega']$ to the punctured tube extends across $X(\C)$, so by Mayer--Vietoris for $T(\C) = U(\C) \cup \operatorname{Tub}(X(\C))$, $[\omega']$ lies in the image of $H^5(T(\C),\C) = \C\cdot[\Phi]$.
By Grothendieck's algebraic de~Rham theorem \cite{Gro66}, there exist $c \in \C$ and $\eta \in \Omega^4_{A_{\C}/\C}$ such that $\omega = c\Phi + \sum_i b_i \psi(M_i) + \dd\eta$ over $\C$.

Finally, all coefficients of $c$, $\eta$, $M_i$, and $M_i^{-1}$ generate a finitely generated $\Q$-subalgebra of $\C$; specializing at a closed point yields a number field $K/\Q$ over which the exact same algebraic identity holds.
For each $M_i \in \GL_{r_i}(A_K)$, restricting scalars from $K$ to $\Q$ via a $\Q$-basis of $K$ produces an invertible matrix $\widetilde{M}_i \in \GL_{[K:\Q]r_i}(A)$ whose base change to $\overline{\Q}$ is conjugate (by a constant matrix) to the block direct sum of the $[K:\Q]$ embeddings of $M_i$; hence $\psi(\widetilde{M}_i) = \Tr_{K/\Q}(\psi(M_i))$.
Applying $\frac{1}{[K:\Q]}\Tr_{K/\Q}$ to the entire identity over $K$ leaves $\omega \in \Omega^5_{A/\Q}$ unchanged and produces \eqref{eq:matrix-lift} with coefficients in $\Q$.
\end{proof}

\subsection{Effective logarithmic denominator bounds on top de~Rham functionals}\label{subsec:log-denom}

To extend a rational de~Rham functional $\lambda : \Omega^5_{A/\Q}/\dd\Omega^4_{A/\Q} \to \Q$ continuously to the overconvergent algebra $A^\dagger$, we must control how fast $p$-adic denominators can grow as a function of the polynomial degree of an input form.

\begin{proposition}[Logarithmic denominator loss on smooth affine varieties]\label{prop:log-denom}
Let $U$ be a geometrically integral smooth affine variety of dimension $d \ge 1$ over $\Q$, with fixed generators $x_1,\dots,x_k$ of $\OO(U)$ and fixed regular top forms $\alpha_1,\dots,\alpha_m \in \Gamma(U,\Omega^d_{U/\Q})$.
Let $\lambda : \Gamma(U,\Omega^d_{U/\Q}) / \dd\Gamma(U,\Omega^{d-1}_{U/\Q}) \to \Q$ be any $\Q$-linear functional.
Then there exist positive integers $B, C$ and a prime threshold $p_1$ (depending only on $U, x_i, \alpha_j, \lambda$) such that for every prime $p > p_1$, every integer $N \ge 0$, and all polynomials $P_j \in \Z_{(p)}[x_1,\dots,x_k]$ of total degree at most $N$,
\begin{equation}\label{eq:log-denom-bound}
  v_p\!\left(\lambda\!\left(\sum_{j=1}^m P_j(x)\,\alpha_j\right)\right)
  \;\ge\; -B\,\floor{\log_p(C(N+1))}.
\end{equation}
\end{proposition}

\begin{proof}
By \cite{Del71,Wlo05}, $U_{\C}$ admits a smooth projective compactification with simple normal crossings boundary.
Because this compactification, its boundary components, its local {\'e}tale coordinate charts, and the isomorphism with $U$ are defined by finitely many equations and coefficients, spreading out and specializing at a closed point yields a number field $K/\Q$ and a localization $R = \OO_K[1/S]$ (inverting finitely many rational primes) over which there exists a smooth projective $R$-scheme $\overline{Y}$ with relative simple normal crossings boundary $E = \bigcup_{i=1}^s E_i$ and $\overline{Y} \setminus E \cong U_R$, such that all $x_i$ and $\alpha_j$ have bounded pole orders along $E$.

For any effective divisor $A = \sum_{i=1}^s l_i E_i$ ($l_i \ge 0$), consider the twisted logarithmic de~Rham complex
\[
  K(A) := \Omega^{\bullet}_{\overline{Y}/R}(\log E)(A).
\]
Since $\overline{Y} \to \Spec R$ is projective over the Noetherian ring $R$ and each sheaf $\Omega^p_{\overline{Y}/R}(\log E)$ is coherent, every $E_1^{p,q} = H^q(\overline{Y}, \Omega^p_{\overline{Y}/R}(\log E))$ is a finitely generated $R$-module \cite[\stacks{02O5}]{Stacks}, and hence so is the hypercohomology $\mathbb{H}^d(\overline{Y}, K(0))$ via the Hodge-to-de~Rham spectral sequence.
Its image in $\Gamma(U_K, \Omega^d)/\dd\Gamma(U_K,\Omega^{d-1})$ is mapped by $\lambda_K$ into a finitely generated $R$-submodule of $K$; after inverting finitely many additional rational primes in $R$, we may assume $\lambda_K\bigl(\mathbb{H}^d(\overline{Y}, K(0))\bigr) \subset R$.

Now fix a prime $p$ not inverted in $R$ (so $p > p_1$ for a threshold $p_1$ exceeding all rational primes inverted in $R$) and localize $R$ at a prime ideal $\mathfrak{p} \mid p$.
Let $A$ be a divisor not containing $E_i$, let $k \ge 1$, and set $a := \floor{\log_p k}$.
We claim that every cohomology sheaf of the quotient complex $K(A + k E_i)/K(A)$ is annihilated by $p^a$.
Work locally on an affine {\'e}tale chart $\Spec D$ where $E_i = \{z = 0\}$ and $z$ is part of an {\'e}tale coordinate system $(z, u_2, \dots, u_d)$ containing all other boundary components meeting the chart.
Because $D / z D$ is {\'e}tale over the polynomial ring in $(u_2,\dots,u_d)$, the identity map lifts uniquely to compatible sections $D/zD \to D/z^{\ell} D$, identifying the $z$-adic completion of $D$ with $(D/zD)[[z]]$ in a way that fixes $(u_2,\dots,u_d)$ and is annihilated by $z\,\partial_z$.
Thus the quotient $K(A + k E_i)/K(A)$ decomposes as a direct sum over negative powers $z^{-h}$ ($1 \le h \le k$) with coefficients in the $z$-independent section, preserved by the exterior differential $\dd$.
On the $z^{-h}$-summand, Cartan's magic formula gives $\dd \circ \iota_{z\partial_z} + \iota_{z\partial_z} \circ \dd = \mathcal{L}_{z\partial_z} = -h\,\mathrm{id}$.
Since $1 \le h \le k$ implies $v_p(h) \le \floor{\log_p k} = a$, the operator $-(p^a/h)\,\iota_{z\partial_z}$ is well-defined over $R_{\mathfrak{p}}$ and provides a null-homotopy for multiplication by $p^a$ on $K(A + k E_i)/K(A)$.

Since the hypercohomology spectral sequence for $\mathbb{H}^d(\overline{Y}, K(A+kE_i)/K(A))$ involves only sheaf degrees $0, 1, \dots, d$, each graded piece is annihilated by $p^a$, and hence $\mathbb{H}^d(\overline{Y}, K(A+kE_i)/K(A))$ is annihilated by $p^{(d+1)a}$.
By the long exact sequence, $p^{(d+1)a}\,\mathbb{H}^d(\overline{Y}, K(A+kE_i))$ lies in the image of $\mathbb{H}^d(\overline{Y}, K(A))$.
Inducting over the $s$ components $E_1,\dots,E_s$ shows that $p^{s(d+1)a}\,\mathbb{H}^d(\overline{Y}, K(kE))$ lies in the image of $\mathbb{H}^d(\overline{Y}, K(0))$.

Choosing $C \ge 1$ large enough (depending only on the fixed pole orders of $x_i, \alpha_j$ along $E$), any form $\sum_{j=1}^m P_j(x)\alpha_j$ with $\deg P_j \le N$ defines a global section of $K(kE)^d$ for $k := C(N+1)$.
Therefore $p^{s(d+1)\floor{\log_p(C(N+1))}}\,\lambda\bigl(\sum_j P_j(x)\alpha_j\bigr)$ belongs to $R_{\mathfrak{p}} \cap \Q = \Z_{(p)}$.
Setting $B := \max(1, s(d+1))$ yields \eqref{eq:log-denom-bound}.
\end{proof}

\subsection{Koszul complex identity and the Cartier eigenvalue \texorpdfstring{$p^2$}{p\^{}2}}\label{subsec:koszul-cartier}

Keep the setup of \cref{prop:odd-chern-lift}: $T = \Gm^5$ over $\Q$, $f \in \Q[x_1^{\pm 1},\dots,x_5^{\pm 1}]$, $X = \{f = 0\} \subset T$ smooth, $A = \Q[x_1^{\pm 1},\dots,x_5^{\pm 1}, f^{-1}]$, and $\Phi = \bigwedge_{i=1}^5 \dlog x_i$.
For any prime $p$ sufficiently large that $f \in \Z_{(p)}[x_1^{\pm 1},\dots,x_5^{\pm 1}]$ with $f \bmod p \neq 0$, let $A_{p,m} := (\Z/p^m\Z)[x_1^{\pm 1},\dots,x_5^{\pm 1}, f^{-1}]$, and define the \emph{overconvergent algebra} $\Adag$ to be the subring of the $p$-adic completion $\varprojlim_m A_{p,m}$ consisting of elements whose reduction modulo $p^m$ admits a polynomial representative in $(x_i, x_i^{-1}, f^{-1})$ of total degree $O(m)$ as $m \to \infty$ (with implicit constant allowed to depend on $p$ and the element).
We equip $\Omega^{\bullet}_{\Adag}$ with the free $\Adag$-basis of logarithmic differentials $\dlog x_i$ and the continuous exterior differential $\dd$.

Set $F(x) := f(x_1^p,\dots,x_5^p)$, so $F - f^p \in p\Z_p[x_1^{\pm 1},\dots,x_5^{\pm 1}]$.
Modulo $p^m$, inverting $f$ is equivalent to inverting $F$, so $A_{p,m}$ is a free module over $\phi(A_{p,m})$ (where $\phi(g(x)) := g(x_1^p,\dots,x_5^p)$) with basis $\{x^a : a \in \{0,\dots,p-1\}^5\}$.
Define the \emph{Cartier operator} $C_p$ on $A_{p,m}$ (and hence on $\Adag$ and on $\Omega^k_{\Adag}$ coefficientwise in the $\dlog x_i$-basis) by extracting the $a = 0$ component:
\[
  C_p\!\left(\sum_{a \in \{0,\dots,p-1\}^5} x^a\, u_a(x_1^p,\dots,x_5^p)\right) := u_0(x).
\]
On Laurent monomials, $C_p(x^k \Phi) = x^{k/p}\Phi$ if $k \in p\Z^5$ and $0$ otherwise.
Direct evaluation on the $\dlog x_i$-basis gives the identities
\begin{equation}\label{eq:Cp-identities}
  C_p \circ \dd = p\,\dd \circ C_p,
  \qquad
  C_p \circ \phi^*|_{\Omega^5} = p^5\,\mathrm{id},
  \qquad
  C_p(\Phi) = \Phi.
\end{equation}

\begin{lemma}[Integral Koszul identity for $\psi(g)$]\label{lem:koszul-identity}
Let $p$ be a prime and $r \ge 1$.
For $0 \le j \le p$, let $D_j := \Sym^{p-j}(\Z^r) \otimes_{\Z} \Lambda^j(\Z^r)$, viewed as polynomial $j$-forms of total degree~$p$ in $(x_1,\dots,x_r)$, equipped with the Euler contraction $\kappa$ and exterior differential $\dd_0$ ($\kappa \dd_0 + \dd_0 \kappa = p$).
Then $K_j := \ker(\kappa|_{D_j})$ ($0 \le j \le p-1$, $K_p = 0$) is a free $\Z$-module direct summand of $D_j$, defining an integral algebraic representation $\rho_j : \GL_r \to \GL(K_j)$ whose matrix entries are homogeneous degree-$p$ polynomials with integer coefficients.
For the universal invertible $r \times r$ matrix $g$ (and hence over any commutative ring),
\begin{equation}\label{eq:koszul-psi}
  \sum_{j=0}^{p-1} (-1)^j\, \psi\bigl(\rho_j(g)\bigr) = p^3\,\psi(g).
\end{equation}
\end{lemma}

\begin{proof}
Decompose $D_{\bullet}$ by total multidegree $a = (a_1,\dots,a_r)$ ($\sum a_i = p$), with support $I = \{i : a_i > 0\}$.
Identifying the basis element $x^{a - \mathbf{1}_J} \bigwedge_{i \in J} \dd x_i$ ($J \subset I$) with $\bigwedge_{i \in J} e_i$ identifies $\kappa$ with contraction by the all-ones functional on $\Z^I$, so the $\kappa$-complex is split exact over $\Z$ (contracted by wedging with any $e_{i_0}$, $i_0 \in I$).
Hence $K_j = \ker(\kappa|_{D_j})$ sits in short exact sequences $0 \to K_j \to D_j \xrightarrow{\kappa} K_{j-1} \to 0$ of $\GL_r$-representations ($K_{-1} = K_p = 0$), which split over $\Z$ as $\Z$-modules (making each $K_j$ a free direct summand of $D_j$) and split over $\C$ as $\GL_r(\C)$-representations via $\frac{1}{p}\dd_0$.

Taking traces of $g \in \GL_r(\C)$ gives
\[
  \sum_{j=0}^{p-1} (-1)^j \Tr\bigl(\rho_j(g)\bigr)
  = \sum_{j=0}^{p} (-1)^{j-1} j\,\Tr(g \mid D_j).
\]
On a diagonal matrix $g = \operatorname{diag}(\lambda_1,\dots,\lambda_r)$, $\sum_{j=0}^p (-1)^j \Tr(g \mid D_j) T^p$ is the $T^p$-coefficient of $\det(1 - Tg) \cdot \det(1 - Tg)^{-1}$, while inserting the factor $(-1)^{j-1} j$ computes the $T^p$-coefficient of $-T \frac{\dd}{\dd T}\log\det(1 - Tg) = \sum_{m \ge 1} \Tr(g^m) T^m$; by density of diagonalizable matrices,
\[
  \sum_{j=0}^{p-1} (-1)^j \Tr\bigl(\rho_j(g)\bigr) = \Tr(g^p).
\]
Substituting $g = \exp(z X)$ ($X \in \mathfrak{gl}_r$) and extracting the coefficient of $z^3$ yields the cubic identity
\[
  \sum_{j=0}^{p-1} (-1)^j \Tr\bigl((\dd\rho_j(X))^3\bigr) = p^3\,\Tr(X^3).
\]
Polarizing this symmetric cubic form gives the symmetric trilinear identity
\[
  \sum_{j=0}^{p-1} (-1)^j \sum_{\sigma \in \mathfrak{S}_3} \Tr\bigl(\dd\rho_j(X_{\sigma(1)})\,\dd\rho_j(X_{\sigma(2)})\,\dd\rho_j(X_{\sigma(3)})\bigr)
  = p^3 \sum_{\sigma \in \mathfrak{S}_3} \Tr\bigl(X_{\sigma(1)} X_{\sigma(2)} X_{\sigma(3)}\bigr).
\]
Now substitute the matrix of $1$-forms $L := g^{-1}\dd g = \sum_a E_a \theta_a$ ($E_a \in \mathfrak{gl}_r$, $\theta_a \in \Omega^1$) via $(X_1, X_2, X_3) = (L, L^2, L^2)$.
Because $\theta_a \wedge \theta_b = -\theta_b \wedge \theta_a$, the matrix $2$-form $L^2 = \frac{1}{2}\sum_{a,b} [E_a, E_b]\,\theta_a \wedge \theta_b$ lies in $\mathfrak{gl}_r \otimes \Omega^2$.
Since $\dd\rho_j$ is a Lie algebra homomorphism, $\dd\rho_j(L^2) = (\dd\rho_j(L))^2$, and $\dd\rho_j(L) = \rho_j(g)^{-1}\dd\rho_j(g)$.
Moreover, because $L^2$ has even form degree~$2$, all six permutations $\sigma \in \mathfrak{S}_3$ yield the identical product $L^5$ (and $(\dd\rho_j(L))^5$) with sign $+1$.
Dividing by $6$ gives \eqref{eq:koszul-psi} over $\C$, and hence over $\Z$ since the differential module of the universal invertible matrix over $\Z$ is torsion-free.
\end{proof}

\begin{theorem}[Cartier eigenvalue $p^2$ on overconvergent forms]\label{thm:cartier-eigenvalue}
Keep the hypotheses of \cref{prop:odd-chern-lift}, so $\omega \in \Omega^5_{A/\Q}$ satisfies $(2\pi\ii)^{-3}\RR([\omega]) \in H^4(X(\C),\Q)$ is a rational algebraic surface class.
Let $\lambda : \Omega^5_{A/\Q} / \dd\Omega^4_{A/\Q} \to \Q$ be any $\Q$-linear functional satisfying $\lambda(\Phi) = 0$.
Then for every sufficiently large prime $p$:
\begin{enumerate}
  \item The overconvergent algebra $\Adag$ is preserved by both $C_p$ and $\phi$, and $\lambda$ extends uniquely to a $\Q_p$-linear functional $\lambda : \Adag[1/p]\Phi \to \Q_p$ vanishing on $\dd\Omega^4_{\Adag[1/p]}$ and on $\Phi$, computed by taking representatives of degree $O(m)$ (or even $O(m^a)$ for any fixed $a$) modulo $p^m$, lifting coefficients to $\Z_{(p)}$, applying $\lambda$, and passing to the $p$-adic limit as $m \to \infty$.
  \item There exists a constant $c \in \Q$ (independent of $p$ and $\lambda$) such that
  \[
    C_p\omega - p^2\omega - (1 - p^2)c\,\Phi \in \dd\Omega^4_{\Adag[1/p]},
  \]
  where the prime threshold for this exactness is independent of $\lambda$.
  In particular,
  \begin{equation}\label{eq:cartier-eigenvalue}
    \lambda(C_p\omega) = p^2\,\lambda(\omega).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Continuity of $\lambda$ and preservation of $\Adag$.}
Take $p$ larger than the threshold $p_1$ of \cref{prop:log-denom} (for $U$, generators $x_i, x_i^{-1}, f^{-1}$, and top form $\Phi$), and large enough that $f \in \Z_{(p)}[x_i^{\pm 1}]$ with $f \bmod p \neq 0$.
Any degree-$N$ polynomial in $(x_i, x_i^{-1}, f^{-1})$ can be written as $a / f^N$ with $a$ a Laurent polynomial of exponent bound $O(N+1)$.
Since $f \bmod p \neq 0$, $f$ is a non-zerodivisor in $(\Z/p^j\Z)[x_i^{\pm 1}]$ for every $j \ge 1$; hence $\Adag$ is $p$-torsion-free and closed under dividing elements vanishing modulo $p$ by $p$.
Given two representatives of an element of $\Adag$ modulo $p^m$ of degree $O(m^a)$, their difference is $p^m$ times a polynomial of degree $O(m^a)$ with $\Z_{(p)}$-coefficients, whose $\lambda$-value has $p$-adic valuation at least $m - B\floor{\log_p(C(O(m^a)+1))} = m - O(\log m) \to \infty$ by \cref{prop:log-denom}.
Thus the limit exists, is independent of choices, and vanishes on $\dd\Omega^4_{\Adag[1/p]}$ (approximating the primitive modulo $p^m$).

To see that $C_p$ preserves $\Adag$, write a modulo-$p^m$ representative as $a/f^N$ with $N = O(m)$ and set $r := \floor{N/p} + 1$.
Since $F - f^p \in p\Z_p[x_i^{\pm 1}]$, we have modulo $p^m$:
\[
  \frac{a}{f^N}
  = \frac{a f^{pr - N}}{(F - (F - f^p))^r}
  \equiv \sum_{j=0}^{m-1} \binom{r+j-1}{j}\, \frac{a f^{pr-N} (F - f^p)^j}{F^{r+j}}
  \pmod{p^m}.
\]
The numerator exponents are $O(N + pm)$, so applying $C_p$ produces exponents $O(N/p + m) = O(m)$ over denominator $f^{r+j}$ ($r + j = O(m)$); hence $C_p(\Adag) \subset \Adag$.
Similarly, clearing denominators of $\phi(a/f^N) = \phi(a)/F^N$ ($N = O(m)$) and expanding directly by the negative binomial series gives
\[
  \frac{1}{F^N}
  \equiv f^{-pN} \sum_{j=0}^{m-1} (-1)^j \binom{N+j-1}{j}\,(F - f^p)^j f^{-pj}
  \pmod{p^m},
\]
which has polynomial degree $O(p(N+m)) = O(m)$ in $(x_i, x_i^{-1}, f^{-1})$, so $\phi(\Adag) \subset \Adag$.

\emph{Step 2: Exactness of $\phi^*\psi(M) - p^3\psi(M)$ via Koszul homotopy.}
By \cref{prop:odd-chern-lift}, $\omega = c\Phi + \sum_i b_i \psi(M_i) + \dd\eta_0$ for finitely many $M_i \in \GL_{r_i}(A)$ and $\eta_0 \in \Omega^4_{A/\Q}$.
For $p$ sufficiently large (depending only on $f, c, b_i, M_i, M_i^{-1}, \eta_0$), all $M_i, M_i^{-1}$ have entries in $\Z_{(p)}[x_i^{\pm 1}, f^{-1}]$.
By \eqref{eq:Cp-identities}, if $\phi^*\psi(M) - p^3\psi(M) = \dd\beta$ in $\Omega^5_{\Adag}$ for each $M = M_i$, then applying $C_p$ gives $p^5\psi(M) - p^3 C_p\psi(M) = p\,\dd(C_p\beta)$, hence $C_p\psi(M) - p^2\psi(M) = -p^{-2}\,\dd(C_p\beta) \in \dd\Omega^4_{\Adag[1/p]}$.
Combining this with $C_p(\dd\eta_0) = p\,\dd(C_p\eta_0)$ and $C_p\Phi = \Phi$ yields part~\textup{(ii)} and \eqref{eq:cartier-eigenvalue}.

It therefore remains to prove $\phi^*\psi(M) - p^3\psi(M) \in \dd\Omega^4_{\Adag}$ for a fixed $M \in \GL_r(\Z_{(p)}[x_i^{\pm 1}, f^{-1}])$.
Consider the integral Koszul representations $\rho_j : \GL_r \to \GL(K_j)$ ($0 \le j \le p-1$) of \cref{lem:koszul-identity}.
Modulo $p$, $\kappa \dd_0 + \dd_0 \kappa = 0$, so $\dd_0$ restricts to a cochain differential on $K_{\bullet} \bmod p$.
On each multidegree-$a$ summand ($\sum a_i = p$), $\dd_0$ acts as left wedging by $a \bmod p$ on the exterior algebra of $\ker(\F_p^I \xrightarrow{\sum} \F_p)$: if $a \bmod p \neq 0$, contracting with any linear functional taking value $1$ on $a \bmod p$ shows that summand is acyclic; if $a \bmod p = 0$, then a single $a_i = p$ and the summand is $1$-dimensional in degree~$0$, spanned by $x_i^p$.
Hence $H^0(K_{\bullet} \bmod p)$ carries the entrywise $p$-th power Frobenius representation $(M_{ab}^p)$ while $H^j(K_{\bullet} \bmod p) = 0$ for all $j \ge 1$.

For each $0 \le j \le p-1$, pick a constant $\F_p$-basis of $K_j \bmod p$ adapted to $\im(\dd_0) \subset \ker(\dd_0) \subset K_j \bmod p$ such that $\dd_0$ matches the last quotient block of $K_j \bmod p$ identically with the first image block of $K_{j+1} \bmod p$, leaving only the $H^0$-block $(M_{ab}^p)$ unpaired in $K_0 \bmod p$.
Lift these constant bases to $\Z_p$-bases of $K_j$, and let $N_j$ denote the matrix of $\rho_j(M)$ in this basis.
Construct block-upper-triangular matrices $B_j$ over $\Adag$ congruent to $N_j \bmod p$ by retaining the strictly upper blocks of $N_j$, setting the strictly lower blocks to $0$, lifting each matched diagonal pair identically (using one of the two corresponding diagonal blocks of $N_j$ or $N_{j+1}$), and lifting the unique unpaired $H^0$-block in $K_0$ to $\phi(M)$ (which is congruent to $(M_{ab}^p) \bmod p$).
Every diagonal block of $B_j$ is invertible in $\Adag$ (lifting its mod-$p$ inverse via a geometric series in $p\Adag$), so $B_j \in \GL(K_j \otimes \Adag)$.
Because $\psi$ of a block-upper-triangular matrix depends only on its diagonal blocks (strictly upper blocks drop out of $\Tr((B_j^{-1}\dd B_j)^5)$), all matched pairs cancel in the alternating sum:
\[
  \sum_{j=0}^{p-1} (-1)^j\, \psi(B_j) = \psi\bigl(\phi(M)\bigr) = \phi^*\psi(M).
\]

Write $B_j = N_j(1 + p U_j)$; since $B_j \equiv N_j \pmod{p}$ and $\Adag$ allows division by $p$, every entry of $U_j$ belongs to $\Adag$.
Note that any fixed finite collection of elements of $\Adag$ can be written as $\sum_{n \ge 0} p^n P_n$ with $\deg P_n = O(n+1)$, so any $\ell$-fold product of them has modulo-$p^m$ representatives of degree $O(\ell + m)$.
Define the interpolating path $G(t) := N_j(1 + t p U_j)$ with inverse $G(t)^{-1} = \sum_{k \ge 0} (-tp)^k U_j^k N_j^{-1}$.
Treating $t$ as an extra variable with total differential $\dd_{\mathrm{tot}} = \dd_x + \dd t\,\partial_t$, the $5$-form $\psi(G(t)) = b(t) + \dd t \wedge a(t)$ is closed ($\dd_{\mathrm{tot}}\psi(G) = 0$), which gives $\partial_t b(t) = \dd_x a(t)$.
Here the coefficient $[t^{\ell}] a(t)$ carries a factor $p^{\ell+1}$ (one $p$ coming from $\dd t \cdot p U_j$) times a sum of products of $O(\ell+1)$ fixed entries of $N_j, N_j^{-1}, U_j$ and their differentials.
Dividing by $\ell + 1$ loses at most $v_p(\ell + 1) \le (\ell + 1)/2$ in $p$-adic valuation, so
\[
  v_p\!\left(\frac{p^{\ell+1}}{\ell+1}\right) \ge \frac{\ell+1}{2}.
\]
Thus modulo $p^m$, only terms with $\ell < 2m$ contribute, and each has polynomial degree $O(m)$, so the series $\beta_j := \sum_{\ell=0}^{\infty} \frac{[t^{\ell}] a(t)}{\ell+1}$ converges in $\Omega^4_{\Adag}$ and satisfies
\[
  \psi(B_j) - \psi(N_j) = \int_0^1 \partial_t b(t)\,\dd t = \dd_x \beta_j.
\]
Since $\psi(N_j) = \psi(\rho_j(M))$ (constant basis changes preserve trace), taking the alternating sum over $0 \le j \le p-1$ and applying \cref{lem:koszul-identity} gives
\[
  \phi^*\psi(M) - p^3\psi(M)
  = \sum_{j=0}^{p-1} (-1)^j\bigl(\psi(B_j) - \psi(N_j)\bigr)
  = \dd_x \sum_{j=0}^{p-1} (-1)^j \beta_j
  \in \dd\Omega^4_{\Adag},
\]
completing the proof.
\end{proof}

\section{Simplex-Product Telescoping and Proof of \texorpdfstring{\cref{thm:main-super}}{Theorem 1.3}}\label{sec:supercongruences}

Throughout this section, $t \in \Q^{\times}$ denotes the rescaled family parameter ($t = u/6912$ in the $(3,4)$ specialization, with special value $t_* = -1/24^4$).
We first establish a general fifth-order exact telescoping identity and $p$-adic factorial interpolation formula for five-dimensional simplex-product Laurent polynomials (\cref{subsec:telescoping}), derive a general endpoint formula and quintic-precision supercongruence theorem (\cref{subsec:endpoint}), and then verify both hypotheses for the $(3,4)$ family using \cref{thm:main-pi}, completing the proof of \cref{thm:main-super} (\cref{subsec:proof-thm2}).

\subsection{Fifth-order exact telescoping and \texorpdfstring{$p$}{p}-adic factorial interpolation}\label{subsec:telescoping}

Let $m_1, \dots, m_s \ge 2$ be integers satisfying $\sum_{i=1}^s (m_i - 1) = 5$.
Take $5$ independent torus coordinates $x_{ia}$ ($1 \le i \le s$, $1 \le a < m_i$) on $T = \Gm^5$ and adopt the convention $x_{i, m_i} := 1$.
Define
\begin{equation}\label{eq:simplex-data}
\begin{aligned}
  L(x) &:= \prod_{i=1}^s \frac{\bigl(\sum_{a=1}^{m_i} x_{ia}\bigr)^{m_i}}{\prod_{a=1}^{m_i} x_{ia}}, &
  \Phi &:= \bigwedge_{i=1}^s \bigwedge_{a=1}^{m_i - 1} \dlog x_{ia}, &
  b_n &:= \prod_{i=1}^s \frac{(m_i n)!}{(n!)^{m_i}}, \\
  Q(Z) &:= \prod_{i=1}^s \left(m_i \prod_{a=1}^{m_i - 1} (m_i Z + a)\right), &
  V_j(t) &:= \left.(z\,\partial_z)^j \frac{\Phi}{1 - z L}\right|_{z = t}.
\end{aligned}
\end{equation}
Note that $\deg Q = \sum_i (m_i - 1) = 5$ with leading coefficient $q_5 := \prod_{i=1}^s m_i^{m_i}$, and $b_n Q(n) = (n+1)^5 b_{n+1}$ for all $n \ge 0$.
For fixed $t \in \Q^{\times}$, set $A := \Q[x_{ia}^{\pm 1}, (1 - t L)^{-1}]$, and for any polynomial (or convergent power series) $H(Z) = \sum_{j \ge 0} H_j Z^j$, write $W(H) := \sum_{j \ge 0} H_j V_j(t)$.

\begin{proposition}[Fifth-order exactness and $p$-adic interpolation of $C_p W(H)$]\label{prop:p-adic-interp}
Keep the notation of \eqref{eq:simplex-data}.
\begin{enumerate}
  \item \textup{(Exact fifth-order recurrence.)} For every polynomial $J \in \Q[Z]$, the top form
  \begin{equation}\label{eq:exact-rec}
    W\bigl(Z^5 J(Z) - t\, Q(Z)\, J(Z+1)\bigr) \in \dd\Omega^4_{A/\Q}
  \end{equation}
  is exact on $T \setminus \{1 - t L = 0\}$.
  \item \textup{($p$-adic factorial interpolation.)} Let $H \in \Q[Z]$ and let $p \ge 11$ be a prime such that $t \in \Z_p^{\times}$ and $H \in \Z_p[Z]$.
  Then there exists a power series $B(Z) = \sum_{j=0}^{\infty} B_j Z^j \in \Z_p[[Z]]$ satisfying
  \begin{equation}\label{eq:B-bounds}
    v_p(B_j) \ge w_j := \max\bigl(j/2,\, \min(j,5)\bigr) \qquad (j \ge 0),
  \end{equation}
  whose values at all integers $n \ge 0$ are
  \begin{equation}\label{eq:B-values}
    B(n) = \sum_{k=0}^{p-1} \frac{b_{pn+k}}{b_n}\, t^{(p-1)n + k}\, H(pn + k),
  \end{equation}
  and such that in the $p$-adic completion of $\Z_p[x_{ia}^{\pm 1}, (1 - t L)^{-1}]$,
  \begin{equation}\label{eq:Cp-WH}
    C_p W(H) = W(B) + \dd\eta,
  \end{equation}
  where $W(B) = \sum_{j \ge 0} B_j V_j(t)$ and $\eta \in \Omega^4_{\Adag}$ has modulo-$p^q$ representatives of degree $O(q)$ (with implicit constant allowed to depend on $p, t, H, m_i$).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Exact fifth-order recurrence.}
Fix one block $i$ with $m := m_i$ and temporarily drop the index $i$.
Write $S := \sum_{a=1}^m x_a$ and $Y_a := x_a / S$ ($1 \le a \le m$), so $\sum_{a=1}^m Y_a = 1$.
Viewing $x_m = 1$ as a chart for homogeneous ratios, let $\Theta_a := x_a \partial_{x_a}$ for $1 \le a < m$ and $\Theta_m := -\sum_{a=1}^{m-1} \Theta_a$; then on homogeneous degree-$0$ functions (such as $L$ and $Y_j$), $\Theta_a$ agrees with the homogeneous Euler operator $x_a \partial_{x_a}$.
Since $\Theta_a(L) = L\,(m Y_a - 1)$ and $\Theta_a(Y_j) = -Y_a Y_j$ for $j \neq a$, for any subset $A_0 \subset \{1,\dots,m\}$ and any $a \notin A_0$,
\[
  \Theta_a\!\left(L^n \prod_{j \in A_0} Y_j\right)
  = L^n \left(\prod_{j \in A_0} Y_j\right) \bigl((mn - \abs{A_0}) Y_a - n\bigr).
\]
Multiplying by $\Phi$ makes the left-hand side exact, namely $\dd\bigl(L^n (\prod_{j \in A_0} Y_j)\,\iota_{\Theta_a}\Phi\bigr)$.
For $n \ge 1$, start with $n^{m-1} L^n = \sum_{a_1=1}^m n^{m-1} L^n Y_{a_1}$ and iteratively adjoin the remaining $m - 1$ distinct indices $a_2,\dots,a_m$ one by one: at step $\abs{A_0} = k \in \{1,\dots,m-1\}$, replacing $n$ by $(mn - k) Y_a$ introduces an exact differential whose primitive has denominator at most $S^k$ (absorbed by one copy of $L$ since $k \le m$).
After $m - 1$ steps, summing over the $m$ choices of initial index $a_1$ yields
\[
  n^{m-1} L^n \Phi \;\equiv\; m \prod_{a=1}^{m-1}(mn - a)\, L^n \left(\prod_{a=1}^m Y_a\right) \Phi
  \pmod{\dd\Omega^4},
\]
and notice that $\prod_{a=1}^m Y_a = L_{\text{block}}^{-1}$.
Applying this reduction block by block across $i = 1,\dots,s$ (each block's operators annihilate all other blocks) reduces $n^5 L^n \Phi$ modulo $\dd\Omega^4$ to
\[
  \left(\prod_{i=1}^s m_i \prod_{a=1}^{m_i - 1}(m_i n - a)\right) L^{n-1} \Phi
  = Q(n-1)\, L^{n-1} \Phi,
\]
with primitive of the form $(\text{polynomial in } n) \cdot L^{n-1} \cdot (\text{fixed Laurent } 4\text{-form})$.
Multiplying by $z^n J(n)$ and summing over $n \ge 1$ produces a rational $4$-form with denominator a power of $1 - z L$; setting $z = t$ proves \eqref{eq:exact-rec}.

\emph{Step 2: $p$-adic factorial interpolation.}
Call a formal power series $\sum c_{\alpha} Z^{\alpha}$ (in one or several variables) \emph{admissible} if every monomial of total degree $j$ has $p$-adic valuation at least $w_j = \max(j/2, \min(j,5))$.
Because $w_{a+b} \le w_a + w_b$ for all $a, b \ge 0$, the class of admissible series is closed under addition, multiplication, homogeneous $\Z_p$-linear substitutions, and inversion when the constant term is in $\Z_p^{\times}$.

Define $G(a) := \frac{(pa)!}{p^a a! ((p-1)!)^a} = \prod_{j=0}^{a-1} \prod_{\ell=1}^{p-1} \bigl(1 + \frac{p j}{\ell}\bigr)$ for $a \in \Z_{\ge 0}$.
Taking the $p$-adic logarithm gives $G(a) = \exp(g(a))$ where
\[
  g(Z) := \sum_{e=1}^{\infty} \frac{(-1)^{e-1} p^e}{e} \left(\sum_{\ell=1}^{p-1} \ell^{-e}\right) S_e(Z),
  \qquad
  S_e(a) := \sum_{j=0}^{a-1} j^e.
\]
Expanding $j^e$ as a $\Z$-linear combination of falling factorials shows that $S_e(Z)$ is a polynomial of degree $e+1$ with zero constant term whose coefficients have $p$-adic valuation at least $-\floor{\log_p(e+1)}$.
For $1 \le e < p - 1$, $\sum_{\ell=1}^{p-1} \ell^{-e} \equiv 0 \pmod{p}$ (since $\F_p^{\times}$ is cyclic of order $p - 1$), while $v_p(e) = 0$ and $\floor{\log_p(e+1)} = 0$, so the $e$-th term has coefficients divisible by $p^{e+1}$ (thus every degree-$j$ term with $j \le e+1$ has valuation at least $e+1 \ge j$).
For $e \ge p - 1 \ge 10$ (since $p \ge 11$), we have $v_p(e) \le \log_p(e+1)$ and $\floor{\log_p(e+1)} \le \log_p(e+1)$, so every coefficient of the $e$-th term has valuation at least
\[
  e - 2\log_p(e+1) \ge \frac{7}{10}(e+1),
\]
which holds at $p = 11, e = 10$ ($10 - 2\log_{11}(11) = 8 > 7.7$) and has strictly positive derivative in $e$ ($1 - \frac{2}{(e+1)\ln 11} > \frac{7}{10}$ for $e \ge 10$) and in $p$.
Hence the degree-$j$ coefficient of $g(Z)$ has valuation at least $\frac{7}{10} j$ for all $j \ge 1$, and at least $j$ for $1 \le j \le 7$.
In $\exp(g(Z)) = \sum_{k \ge 0} g(Z)^k / k!$, the denominator $k!$ loses at most $\frac{k}{p-1} \le \frac{k}{10}$ (and loses $0$ for $k \le 7 < p$).
Since a degree-$j$ term uses $k \le j$, the degree-$j$ coefficient of $G(Z) := \exp(g(Z))$ has valuation at least $\frac{7}{10} j - \frac{1}{10} j = \frac{3}{5} j$ for all $j$, and at least $j$ for $j \le 7$; for $j \ge 8$, $\ceil{\frac{3}{5} j} \ge \ceil{4.8} = 5$, so $v_p([Z^j]G(Z)) \ge w_j$ for every $j \ge 0$.
Thus $G(Z)$ is admissible with constant term $1$, converges on $\Z_p$, and satisfies $G(a) = \exp(g(a))$ for all $a \in \Z_{\ge 0}$.

Now let $u = (u_{ia})_{a < m_i} \in \Z^5$, with $u_{i, m_i} := -\sum_{a < m_i} u_{ia}$.
The coefficient $W_n(u) := [x^u] L(x)^n$ is nonzero if and only if $n + u_{ia} \ge 0$ for all $i, a$, in which case $W_n(u) = \prod_{i=1}^s \frac{(m_i n)!}{\prod_{a=1}^{m_i} (n + u_{ia})!}$ (with $W_n(0) = b_n$).
For $0 \le k < p$, $W_{pn+k}(p u)$ is nonzero under the exact same condition $n + u_{ia} \ge 0$, and dividing out all $p$-multiples from the factorials yields $W_{pn+k}(pu) / W_n(u) = \rho_k(n, u)$, where
\[
  \rho_k(Z, U) := \prod_{i=1}^s
    \frac{G(m_i Z) \prod_{\ell=1}^{m_i k} (p m_i Z + \ell)}
         {\prod_{a=1}^{m_i} \bigl(G(Z + U_{ia}) \prod_{\ell=1}^k (p(Z + U_{ia}) + \ell)\bigr)}
\]
(with $U_{i,m_i} := -\sum_{a < m_i} U_{ia}$).
Since every factor in the denominator has unit constant term (as $1 \le \ell \le k < p$) and $p Z$ has valuation $1 \ge w_1$, each $\rho_k(Z, U)$ is an admissible power series in $(Z, U)$.
Define
\[
  B_z(Z, U) := \sum_{k=0}^{p-1} z^k H(pZ + k)\,\rho_k(Z, U),
  \qquad
  B(Z) := \exp\bigl(\log(t^{p-1}) Z\bigr)\, B_t(Z, 0).
\]
Because $t \in \Z_p^{\times}$ implies $t^{p-1} \equiv 1 \pmod{p}$, we have $\log(t^{p-1}) \in p\Z_p$, so $\exp(\log(t^{p-1})Z)$ is admissible as well ($v_p([\cdot]) \ge j - \frac{j}{p-1} \ge \frac{9}{10}j$, and $\ge j$ for $j < p$).
Therefore $B(Z)$ is admissible (proving \eqref{eq:B-bounds}) and evaluates at $Z = n \ge 0$ to $t^{(p-1)n} B_t(n,0)$, proving \eqref{eq:B-values}.

\emph{Step 3: Extracting $C_p W(H)$.}
Let $E := w\,\partial_w$ and let $\Theta = (\Theta_{ia})$ be the five coordinate logarithmic derivations.
Expanding in formal powers of $z$ and applying $C_p$ termwise in $x$ via $W_{pn+k}(pu) = W_n(u)\rho_k(n, u)$ yields
\[
  C_p\!\left(H(z\,\partial_z)\frac{\Phi}{1 - z L}\right)
  = \left. B_z(E, \Theta) \frac{\Phi}{1 - w L} \right|_{w = z^p}.
\]
Modulo any $p^q$ ($q \ge 1$), admissibility implies only derivatives of total order $< 2q$ contribute, so both sides are rational functions in $z$ with denominators powers of $1 - z^p L(x)$ (on the left, rewrite $(1 - zL)^{-N}$ via $(1 - zL)^p \equiv 1 - z^p L(x^p) \pmod{p}$ and expand to $q$ terms).
Specializing to $z = t$ (valid since $1 - t^p L \equiv 1 - t L \pmod{p}$) gives the $p$-adic Cartier identity.
Every monomial in $B_t(E, \Theta)$ containing at least one $\Theta_{ia}$ produces an exact $5$-form via $(\Theta_{ia} h)\Phi = \dd(h\,\iota_{\Theta_{ia}}\Phi)$; picking the least index appearing in each such monomial constructs a coherent primitive $\eta$ whose reduction modulo $p^q$ has denominator $(1 - t^p L)^{2q}$ and Laurent degree $O(q)$, and directly expanding $(1 - t^p L)^{-2q} \equiv \sum_{j=0}^{q-1} \binom{2q+j-1}{j}\frac{(t^p - t)^j L^j}{(1 - tL)^{2q+j}} \pmod{p^q}$ keeps polynomial degree $O(q)$ in $(x_{ia}^{\pm 1}, (1 - tL)^{-1})$.
Finally, the $\Theta$-free part $B_t(E, 0)\frac{\Phi}{1-wL}\big|_{w=t^p}$ shifts from $w = t^p = t \exp(\log(t^{p-1}))$ back to $w = t$ via Taylor expansion $\exp(\log(t^{p-1}) E)$ (convergent modulo $p^q$ in $O(q)$ derivatives), producing precisely $W(B) = \sum_{j \ge 0} B_j V_j(t)$ and proving \eqref{eq:Cp-WH}.
\end{proof}

\subsection{General simplex-product endpoint formula and supercongruence tower}\label{subsec:endpoint}

Combining \cref{thm:cartier-eigenvalue} with \cref{prop:p-adic-interp} yields our general quintic-precision supercongruence theorem.

\begin{theorem}[General simplex-product endpoint formula]\label{thm:simplex-endpoint}
Keep the setup of \eqref{eq:simplex-data} with $t \in \Q^{\times}$ such that $X := \{1 - t L = 0\} \subset \Gm^5$ is smooth, and let $H(Z) = H_0 + H_1 Z + H_2 Z^2 \in \Q[Z]$ with $\omega := W(H) = \sum_{j=0}^2 H_j V_j(t)$.
Assume:
\begin{enumerate}
  \item[\textup{(H1)}] The five top forms $V_0(t), V_1(t), V_2(t), V_3(t), V_4(t)$ are linearly independent in $\Omega^5_{A/\Q} / (\dd\Omega^4_{A/\Q} + \Q\Phi)$.
  \item[\textup{(H2)}] The tube residue $(2\pi\ii)^{-3}\RR([\omega]) \in H^4(X(\C),\Q)$ is a rational algebraic surface class.
\end{enumerate}
Set $S(N) := \sum_{n=0}^{N-1} b_n t^n H(n)$.
Then there exists a prime threshold $p_0$ (independent of $m, r, N$) such that for every prime $p > p_0$, there is a power series $J_p(Z) = \sum_{i=0}^{\infty} a_i Z^i \in p^5\Z_p[[Z]]$ satisfying $v_p(a_i) \ge \max(5, (i+5)/2)$ for all $i \ge 0$ such that for every integer $N \ge 1$,
\begin{equation}\label{eq:general-endpoint}
  S(pN) - p^2 S(N) = -N^5\, b_N\, t^N\, J_p(N).
\end{equation}
Consequently, for all integers $m \ge 1$ and $r \ge 1$,
\begin{equation}\label{eq:general-tower}
  v_p\bigl(S(m p^r) - p^2 S(m p^{r-1})\bigr) \;\ge\; 5r + 5\,v_p(m) + v_p(b_m),
\end{equation}
and the sequence $p^{-2r} S(m p^r)$ converges in $\Q_p$ to a limit differing from $S(m)$ by an element of valuation at least $3 + 5\,v_p(m) + v_p(b_m)$.
\end{theorem}

\begin{proof}
Define the fifth-order difference operator $M J(Z) := Z^5 J(Z) - t\,Q(Z)\,J(Z+1)$.
The leading coefficient of $Q(Z)$ is $q_5 = \prod_{i=1}^s m_i^{m_i}$.
We must have $1 - t q_5 \neq 0$, because at the point $x_{ia} = 1$ (all $i, a$) we have $L(1) = q_5$ and every logarithmic derivative $\Theta_{ia} L$ vanishes, which would violate smoothness of $X = \{1 - t L = 0\}$.

By \textup{(H1)}, choose five $\Q$-linear functionals $\lambda_0, \dots, \lambda_4 : \Omega^5_{A/\Q}/\dd\Omega^4_{A/\Q} \to \Q$ vanishing on $\Phi$ and dual to $V_0(t),\dots,V_4(t)$ ($\lambda_k(V_j(t)) = \delta_{kj}$).
Take $p > p_0$ large enough that $p \ge 11$, $t, 1 - t q_5 \in \Z_p^{\times}$, $H \in \Z_p[Z]$, and \cref{thm:cartier-eigenvalue} applies to $\omega$ and all five functionals $\lambda_0,\dots,\lambda_4$ (using \textup{(H2)}).

\emph{Step 1: Fifth-order division by $M$.}
Let $B(Z)$ be the admissible power series of \cref{prop:p-adic-interp}\textup{(ii)}, and set $R(Z) := B(Z) - p^2 H(Z) = \sum_{j \ge 0} R_j Z^j$.
Since $\deg H \le 2$, we have $v_p(R_j) = v_p(B_j) \ge \max(j/2, 5)$ for all $j \ge 5$.
For every monomial $Z^j$ ($j \ge 0$), because $M(Z^a) = (1 - t q_5) Z^{a+5} + (\text{lower degree})$ with $1 - t q_5 \in \Z_p^{\times}$, descending induction on degree writes uniquely
\[
  Z^j = M J_j(Z) + U_j(Z),
  \qquad
  J_j, U_j \in \Z_p[Z], \quad \deg U_j < 5, \quad J_j = 0\ (j < 5), \quad \deg J_j \le j - 5\ (j \ge 5).
\]
Summing with weights $R_j$ defines convergent series $J_p(Z) := \sum_{j \ge 5} R_j J_j(Z) = \sum_{i \ge 0} a_i Z^i$ and a polynomial $U(Z) := \sum_{j \ge 0} R_j U_j(Z)$ of degree $< 5$ satisfying
\[
  R(Z) = M J_p(Z) + U(Z)
\]
both formally and pointwise on $\Z_p$ (since shifting $Z \mapsto Z + 1$ preserves $\Z_p[Z]$).
Moreover, the coefficient $a_i = [Z^i] J_p$ receives contributions only from $j \ge i + 5$, where $v_p(R_j) \ge \max(j/2, 5) \ge \max((i+5)/2, 5)$; hence $v_p(a_i) \ge \max(5, (i+5)/2)$ for all $i \ge 0$.

\emph{Step 2: Vanishing of the remainder $U$.}
For any power series $J(Z) = \sum_{j \ge 0} c_j Z^j$ with $v_p(c_j)$ growing at least linearly with positive slope, each $V_j(t)$ has polynomial degree $O(j+1)$ in $(x_{ia}^{\pm 1}, (1 - tL)^{-1})$, so the polynomial truncations $W(J_{\le N})$ approximate $W(J)$ in $\Adag$ with degree $O(N+1)$ and precision growing linearly in $N$; hence $\lambda_k(W(J)) = \lim_{N \to \infty} \lambda_k(W(J_{\le N}))$ by \cref{thm:cartier-eigenvalue}\textup{(i)}.
By \eqref{eq:Cp-WH} and \cref{thm:cartier-eigenvalue}\textup{(ii)}, for every $0 \le k \le 4$,
\[
  \lambda_k(W(R)) = \lambda_k(W(B)) - p^2\lambda_k(W(H)) = \lambda_k(C_p\omega) - p^2\lambda_k(\omega) = 0.
\]
On the other hand, for every $j \ge 5$, \cref{prop:p-adic-interp}\textup{(i)} implies $W(M J_j) \in \dd\Omega^4_{A/\Q}$, hence $\lambda_k(W(M J_j)) = 0$.
Truncating $R(Z) - U(Z) = \sum_{j \ge 5} R_j (M J_j)$ at $j \le N$ omits only terms of valuation $\ge \floor{N/2}$ and yields forms of degree $O(N+1)$, so passing to the limit gives $\lambda_k(W(M J_p)) = 0$.
Therefore $\lambda_k(W(U)) = \lambda_k(W(R)) - \lambda_k(W(M J_p)) = 0$ for all $0 \le k \le 4$.
Since $\lambda_0,\dots,\lambda_4$ are dual to $V_0(t),\dots,V_4(t)$ and $\deg U \le 4$, all five coefficients of $U$ vanish: $U(Z) \equiv 0$.

\emph{Step 3: Telescoping and supercongruences.}
Thus $B(n) - p^2 H(n) = n^5 J_p(n) - t Q(n) J_p(n+1)$ for every integer $n \ge 0$.
Multiplying by $b_n t^n$, summing from $n = 0$ to $N - 1$, and using \eqref{eq:B-values} on the left and $b_n Q(n) = (n+1)^5 b_{n+1}$ on the right gives the telescoping sum
\begin{align*}
  S(pN) - p^2 S(N)
  &= \sum_{n=0}^{N-1} b_n t^n \bigl(B(n) - p^2 H(n)\bigr) \\
  &= \sum_{n=0}^{N-1} \Bigl(n^5 b_n t^n J_p(n) - (n+1)^5 b_{n+1} t^{n+1} J_p(n+1)\Bigr)
   = -N^5\, b_N\, t^N\, J_p(N),
\end{align*}
proving \eqref{eq:general-endpoint}.

Finally, set $N := m p^{r-1}$ ($m, r \ge 1$).
For any integer $a \ge 0$, Legendre's formula gives $v_p((pa)!) = a + v_p(a!)$, whence
\[
  v_p(b_{pa}) = \sum_{i=1}^s \Bigl(m_i a + v_p((m_i a)!) - m_i(a + v_p(a!))\Bigr) = v_p(b_a),
\]
so by induction $v_p(b_N) = v_p(b_m)$.
Since $t \in \Z_p^{\times}$, $v_p(N^5) = 5(r-1) + 5v_p(m)$, and $J_p(N) \in p^5\Z_p$, \eqref{eq:general-endpoint} yields
\[
  v_p\bigl(S(m p^r) - p^2 S(m p^{r-1})\bigr)
  = 5(r-1) + 5 v_p(m) + v_p(b_m) + v_p(J_p(N))
  \ge 5r + 5 v_p(m) + v_p(b_m),
\]
proving \eqref{eq:general-tower}.
Dividing by $p^{2r}$ gives $v_p\bigl(p^{-2r} S(m p^r) - p^{-2(r-1)} S(m p^{r-1})\bigr) \ge 3r + 5v_p(m) + v_p(b_m)$, so the sequence converges in $\Q_p$ and its limit differs from $S(m)$ by valuation at least $3 + 5v_p(m) + v_p(b_m)$.
\end{proof}

\subsection{Specialization to the \texorpdfstring{$(3,4)$}{(3,4)} family and proof of \texorpdfstring{\cref{thm:main-super}}{Theorem 1.3}}\label{subsec:proof-thm2}

We now specialize \cref{thm:simplex-endpoint} to $s = 2$, $(m_1, m_2) = (3, 4)$, and verify hypotheses \textup{(H1)} and \textup{(H2)} at $t_* = -1/24^4$ using \cref{thm:main-pi}.

\begin{proof}[Proof of \cref{thm:main-super}]
Take $s = 2$, $(m_1, m_2) = (3, 4)$ in \eqref{eq:simplex-data}, writing the five torus coordinates as $(y_1, y_2, y_3, y_4, y_5)$ on $T = \Gm^5$:
\[
  L(y) = \frac{(1 + y_1 + y_2)^3}{y_1 y_2}\cdot\frac{(1 + y_3 + y_4 + y_5)^4}{y_3 y_4 y_5},
  \qquad
  \Phi = \bigwedge_{i=1}^5 \dlog y_i,
  \qquad
  b_n = \frac{(3n)!\,(4n)!}{(n!)^7}.
\]
Set $t := u/6912$ ($D = u\partial_u = t\partial_t$), and let $Y_t := \{1 - t L(y) = 0\} \subset \Gm^5$.

\emph{Step 1: Smoothness, connectedness, and compactification of $Y_t$.}
On $Y_t$ ($t \neq 0, 1/6912$), the two sums $1 + y_1 + y_2$ and $1 + y_3 + y_4 + y_5$ are nonzero; normalizing $(y_1, y_2, 1)$ and $(y_3, y_4, y_5, 1)$ by their respective sums defines an isomorphism between $Y_t$ and the simplex-product hypersurface
\begin{align*}
  D_t := \Bigl\{(s_1,s_2,s_3; w_1,w_2,w_3,w_4) \in (\C^{\times})^7 :{}
    & s_1 + s_2 + s_3 = 1,\; w_1 + w_2 + w_3 + w_4 = 1, \\
    & s_1 s_2 s_3 w_1 w_2 w_3 w_4 = t\Bigr\},
\end{align*}
with inverse $y_1 = s_1/s_3, y_2 = s_2/s_3, y_3 = w_1/w_4, y_4 = w_2/w_4, y_5 = w_3/w_4$.
Any critical point of the product $s_1 s_2 s_3 w_1 w_2 w_3 w_4$ on the two sum-one hyperplanes satisfies $s_1 = s_2 = s_3 = 1/3$ and $w_1 = w_2 = w_3 = w_4 = 1/4$, where the product takes the critical value $3^{-3} 4^{-4} = 1/6912$; hence $Y_t$ is smooth for all $t \neq 0, 1/6912$.
Moreover, $Y_t$ is irreducible and connected: eliminating $s_3 = 1 - s_1 - s_2$ and $w_4 = 1 - w_1 - w_2 - w_3$ writes $D_t$ as the quadratic equation $B s_1^2 - (1 - s_2) B s_1 + t = 0$ in $s_1$ over $\C[s_2, w_1, w_2, w_3]$, where $B := s_2 w_1 w_2 w_3(1 - w_1 - w_2 - w_3)$, whose discriminant $B\bigl((1-s_2)^2 B - 4t\bigr)$ is divisible by the prime element $s_2$ to exact multiplicity~$1$ (as $t \neq 0$) and is therefore not a square in $\C(s_2, w_1, w_2, w_3)$.

Inside $\PP^2 \times \PP^3$ with simple normal crossings boundary formed by the seven coordinate hyperplanes and the two sum hyperplanes, label each coordinate hyperplane by $+1$ and the two sum hyperplanes by $-3$ and $-4$ (the orders of $q := 1/L$).
Iteratively blowing up opposite-sign intersections maximizing the sum of absolute values of labels resolves the indeterminacy of $q : \PP^2 \times \PP^3 \dashrightarrow \PP^1$ into a smooth projective family $\bar{Y}_t$ ($t \neq 0, 1/6912$) with relative simple normal crossings boundary: over any finite nonzero value $t$, every boundary point maps onto an original $+1$-labeled coordinate hyperplane with local coordinate $v$, and the boundary-tangent vector field $v\partial_v$ lifts through all coordinate blowups with value $+1$ on $\log q$, proving transversality of all boundary strata to the fiber.
Hence the pair $(\bar{Y}_t, \bar{Y}_t \setminus Y_t)$ is topologically locally trivial over $t \neq 0, 1/6912$.

Define the relative $4$-form $\Omega_Y$ on $Y_t$ by $\dlog q \wedge \Omega_Y = \Phi$.
Since $\Phi$ has logarithmic poles only along the coordinate hyperplanes and vanishes as a logarithmic form on the two sum hyperplanes, and every boundary component meeting $\bar{Y}_t$ ($t \neq 0, 1/6912$) maps into a sum hyperplane, $\Omega_Y$ extends to a relative holomorphic $4$-form on $\bar{Y}_t$.
Because $\dd(1 - tL) = \dlog q$ on $Y_t = \{1 - tL = 0\}$, the Poincar{\'e} tube residue satisfies $\RR([V_0(t)]) = 2\pi\ii[\Omega_Y]$.
Transporting any compact $4$-cycle and its fixed normal tube in a small parameter disk shows that differentiation along $D = t\partial_t$ commutes with $\RR$, giving
\begin{equation}\label{eq:R-Vj}
  \RR([V_j(t)]) = 2\pi\ii\, D^j[\Omega_Y] \qquad (j \ge 0).
\end{equation}

\emph{Step 2: Comparison with $X_u$ and verification of \textup{(H1)} and \textup{(H2)}.}
Map the open hypergeometric fourfold $X_u$ ($u = 6912t$) of \eqref{eq:Xu-intro} into $D_t \cong Y_t$ by
\begin{align*}
  (s_1, s_2, s_3) &= \bigl(z_5,\, (1-z_5)z_1,\, (1-z_5)(1-z_1)\bigr), \\
  (w_1, w_2, w_3, w_4) &= \bigl(z_4 z_2,\, z_4(1-z_2),\, (1-z_4)z_3,\, (1-z_4)(1-z_3)\bigr),
\end{align*}
which identifies $X_u$ isomorphically with the dense open subset $X_t := D_t \cap \{s_2+s_3, w_1+w_2, w_3+w_4 \neq 0\}$ (with inverse $z_5 = s_1$, $z_1 = s_2/(s_2+s_3)$, $z_4 = w_1+w_2$, $z_2 = w_1/(w_1+w_2)$, $z_3 = w_3/(w_3+w_4)$).
Using the identity $\bigwedge_{a=1}^{m-1} \dlog(u_a/u_m) = (\prod_{a=1}^m u_a)^{-1} \bigwedge_{a=1}^{m-1} \dd u_a$ on $\sum_{a=1}^m u_a = 1$, we compute
\begin{align*}
  \frac{\dd s_1 \wedge \dd s_2}{s_1 s_2 s_3}
  &= \frac{(1-z_5)\,\dd z_5 \wedge \dd z_1}{z_5(1-z_5)^2 z_1(1-z_1)}
   = \frac{\dd z_5 \wedge \dd z_1}{z_5(1-z_5)z_1(1-z_1)}, \\
  \frac{\dd w_1 \wedge \dd w_2 \wedge \dd w_3}{w_1 w_2 w_3 w_4}
  &= \frac{-z_4(1-z_4)\,\dd z_4 \wedge \dd z_2 \wedge \dd z_3}{z_4^2(1-z_4)^2 z_2(1-z_2)z_3(1-z_3)}
   = -\frac{\dd z_4 \wedge \dd z_2 \wedge \dd z_3}{z_4(1-z_4)z_2(1-z_2)z_3(1-z_3)}.
\end{align*}
Since the permutation $(5,1,4,2,3) \mapsto (1,2,3,4,5)$ has $6$ inversions (even), $\Phi = -\bigwedge_{i=1}^5 \frac{\dd z_i}{z_i(1-z_i)}$, and since $\dlog q = \dlog f$, we obtain $\Omega_Y|_{X_t} = -\Omega$.

Because $X_t \subset \bar{Y}_t$ is a smooth connected affine open subset of the smooth projective fourfold $\bar{Y}_t$, \cref{prop:affine-pol} shows that $J_t := \im(H_c^4(X_t,\Q) \to H^4(\bar{Y}_t,\Q))$ equals $K_t^{\perp}$ (where $K_t = \ker(H^4(\bar{Y}_t,\Q) \to H^4(X_t,\Q))$) and restricts isomorphically onto $W_4 H^4(X_t,\Q)$.
As in \cref{prop:denom-dk}, $K_t$ contains no nonzero $(4,0)$- or $(0,4)$-classes, so $[\Omega_Y] \in J_{t,\C}$; since both $\bar{Y}_t$ and $X_t$ form locally trivial families over $t \neq 0, 1/6912$ (by \cref{prop:trace-kernel} and the proof of \cref{prop:denom-dk}), $J_t$ and $K_t$ are flat subbundles, and therefore every Gauss--Manin derivative $D^j[\Omega_Y]$ lies in $J_{t,\C}$.
Moreover, on $X_t \cong X_u$, $\Omega_Y|_{X_t} = -\Omega$ lies in the simultaneous $(-1)$-eigenspace $W_{\C}$ of rank~$5$, where \cref{thm:periods}\textup{(iv)} shows that the five period columns $D^j p(u)$ ($0 \le j \le 4$) are linearly independent.
Since $\RR$ annihilates $\dd\Omega^4_{A/\Q}$ and $\Phi$ (as $\Phi$ extends holomorphically across $Y_t$), equation \eqref{eq:R-Vj} implies that $V_0(t),\dots,V_4(t)$ are linearly independent modulo $\dd\Omega^4_{A/\Q} + \Q\Phi$, verifying \textup{(H1)}.

Now specialize to $t_* = -1/24^4$ ($u_* = -1/48$) and $H(Z) = 252Z^2 + 63Z + 5$, and set $\omega_H := W(H) = \sum_{j=0}^2 H_j V_j(t_*)$.
By \cref{thm:main-pi}\textup{(iii)} and $\Omega_Y|_{X_{t_*}} = -\Omega$, the restriction of $(2\pi\ii)^{-2} H(D)[\Omega_Y] \in J_{t_*,\C}$ to $X_{t_*}$ is a rational algebraic cycle class in $W_4 H^4(X_{t_*},\Q)$.
Since $J_{t_*} \xrightarrow{\sim} W_4 H^4(X_{t_*},\Q)$ is an isomorphism of pure Hodge structures, $(2\pi\ii)^{-2} H(D)[\Omega_Y]$ is a rational $(2,2)$-class in $H^4(\bar{Y}_{t_*},\Q)$ whose restriction to a dense open subset of $X_{t_*}$ (the complement of its surface representative) vanishes.
By \cref{lem:codim-reduction}\textup{(i)}, $(2\pi\ii)^{-2} H(D)[\Omega_Y]$ is algebraic on $\bar{Y}_{t_*}$, and restricting to $Y_{t_*}$ via \eqref{eq:R-Vj} shows that
\[
  (2\pi\ii)^{-3}\RR([\omega_H]) = (2\pi\ii)^{-2} H(D)[\Omega_Y]|_{Y_{t_*}} \in H^4(Y_{t_*},\Q)
\]
is a rational algebraic surface class, verifying \textup{(H2)}.

\emph{Step 3: Conclusion.}
Applying \cref{thm:simplex-endpoint} (whose threshold satisfies $p_0 \ge 10$, so every $p > p_0$ automatically satisfies $p > 5$) immediately proves parts~\textup{(i)} and \textup{(ii)} of \cref{thm:main-super}.
Finally, for part~\textup{(iii)}, take $m = 1$ in \eqref{eq:general-tower}: since $S(1) = b_0 H(0) = 5$ and $v_p(b_1) = v_p(144) = 0$ (as $p > 5$), we obtain
\[
  v_p\bigl(p^{-2r} S(p^r) - 5\bigr)
  = v_p\!\left(\sum_{k=1}^r p^{-2k}\bigl(S(p^k) - p^2 S(p^{k-1})\bigr)\right)
  \ge \min_{1 \le k \le r} (3k) = 3.
\]
Hence $p^{-2r} S(p^r) \equiv 5 \pmod{p^3}$; because $p > 5$ implies $v_p(5) = 0$, this forces $v_p(S(p^r)) = 2r$ for all $r \ge 1$.
\end{proof}

\section{Explicit Three-Term Differential Form Representation and Exact Sign}\label{sec:three-term}

In this section we prove \cref{thm:main-three}: we realize the algebraic surface $Z$ of \cref{sec:surface} as a smooth transverse complete intersection $\{A_1 = A_2 = A_3 = 0\}$ inside the hypersurface $Y = \{F = 0\} \subset \A^5$, determine the exact signed intersection multiplicity $m = -2$ (removing the sign ambiguity in \cref{prop:rough-bound}), and construct the explicit rational three-term differential form identity $96\,\Psi(A,B') = \Theta + \dd\eta$ on $O = \{F \neq 0\} \subset \A^5$.
Throughout this section, $(t,s)$ denote the affine parameters of the rational surface $Z$ from \cref{sec:surface}, and $\nu := (t-2)/t$.

\subsection{Ideal equations and the hypersurface \texorpdfstring{$Y = \{F = 0\} \subset \A^5$}{Y = \{F = 0\} in A\^{}5}}\label{subsec:ideal-eqs}

In the four affine variables $(a,b,c,f)$ over $\Q$, define
\[
  T := 324 a b c^2 f(1-c),
  \qquad
  e := \frac{c-f}{T},
  \qquad
  \Delta := (1-a)(1-b)(1-c)(1-f)(1-e),
\]
and set
\[
  q := a b c f (1-a)(1-b)(1-c)(1-f)(c-f)(T - c + f)(567af + 9).
\]
Notice that $q \neq 0$ cuts out the open chart $U$ of \eqref{eq:U-chart} together with the single additional non-vanishing condition $567af + 9 \neq 0$ (equivalently $7 + 9\sigma \neq 0$, where $\sigma := 1/(81af)$).
Define rational functions on $\{q \neq 0\}$ by
\begin{equation}\label{eq:I0-J0-def}
\begin{aligned}
  \sigma &:= \frac{1}{81af}, &
  \nu &:= \frac{1 + 15\sigma - 32/(81a)}{7 + 9\sigma}, &
  t &:= \frac{81a(3\nu - 1)^2}{16}, \\
  s &:= \frac{1}{c}, &
  y &:= \frac{1}{f}, &
  I_0 &:= \nu^2 - \sigma, \\
  J_0 &:= 4 t b (s + t^2 - 2t)^2 + (t - 3)^2 (s - t)^2 (s - y).
\end{aligned}
\end{equation}
Multiply $I_0$ and $J_0$ by suitable non-negative powers of $q$ to clear all denominators, obtaining polynomials $I, J \in \Q[a,b,c,f]$, and define the quotient ring
\[
  B := \Q[a,b,c,f,q^{-1}] / (I, J).
\]

\begin{lemma}[Complete intersection structure and polynomial lifting]\label{lem:ideal-B}
Inside $B$:
\begin{enumerate}
  \item The elements $t, t-1, t-2, t-3, s-t, s+t^2-2t$ are all invertible, so the rational function
  \[
    L := \frac{(t-9)(t-1)(4t-9)(s^2 - s t^2 - 2st + 2t^2)(st - 3s - 3t^2 + 5t)}
              {72 t^2 (s-t)(t-3)(t-2)(s + t^2 - 2t)}
  \]
  is a well-defined element of $B$ satisfying $\Delta = L^2$ in $B$, and $\Spec B$ is isomorphic to a nonempty smooth open subscheme of the $(t,s)$-plane via \eqref{eq:surface-formulas}.
  \item For every sufficiently large integer $M \ge 1$, there exist polynomials $K, U, V \in \Q[a,b,c,f]$ such that
  \begin{equation}\label{eq:KUV-lift}
    K|_B = q^M L,
    \qquad
    q \mid K,
    \qquad
    q^{2M}\Delta = K^2 + I U + J V,
    \qquad
    q \mid q^{2M}\Delta.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
In $\Q[a,b,c,f,q^{-1}]$, reducing modulo $I$ (i.e.\ $\sigma = \nu^2$) gives
\[
  (1 - \nu)(3\nu - 1)^2 = 1 + 15\nu^2 - (7 + 9\nu^2)\nu = 1 + 15\sigma - (7 + 9\sigma)\nu = \frac{32}{81a}.
\]
Hence $t = \frac{81a(3\nu-1)^2}{16} = \frac{2}{1-\nu}$, so $\nu = \frac{t-2}{t}$, $a = \frac{4t^3}{81(t-3)^2}$, and $y = 81a\nu^2 = \frac{4t(t-2)^2}{(t-3)^2}$.
Since $a, f = 1/y$ are units in $B$, the factors $t, t-2, t-3$ are invertible in $B$.
From $y - 1 = \frac{(t-1)^2(4t-9)}{(t-3)^2}$ and the invertibility of $1 - f = (y-1)/y$, we see that $t - 1$ is also invertible in $B$.

Next, set $R := s - t$ and $C := t(t-1)$ (which is invertible in $B$).
The equation $J_0 = 0$ rewrites as $(R + C)^2 = \kappa R^2$ where $\kappa := -\frac{(t-3)^2(s-y)}{4tb}$ is invertible in $B$ (since $q$ contains $c - f = (y - s)/(sy)$ and $b$).
Expanding $(\kappa - 1)R^2 - 2CR = C^2$ gives $R^{-1} = \bigl((\kappa - 1)R - 2C\bigr)/C^2$, so $R = s - t$ is invertible in $B$, and $(R+C)^2 = \kappa R^2$ shows $R + C = s + t^2 - 2t$ is invertible as well.
Hence $L \in B$ is well-defined and $b = -\frac{(t-3)^2(s-t)^2(s-y)}{4t(s+t^2-2t)^2}$.
Conversely, substituting the parameterization \eqref{eq:surface-formulas} recovers $I_0 = J_0 = 0$ and $(t,s)$ identically, establishing a scheme isomorphism between $\Spec B$ and a nonempty open subscheme of $\A^2_{t,s}$.
By \cref{lem:surface-identities}, $\Delta = L^2$ in $B$.

For \textup{(ii)}, choose any representative $L = K_0 / q^d$ with $K_0 \in \Q[a,b,c,f]$.
Since $\Delta - (K_0/q^d)^2 = 0$ in $B = \Q[a,b,c,f,q^{-1}]/(I,J)$, we can write $\Delta - (K_0/q^d)^2 = I U_0 + J V_0$ in $\Q[a,b,c,f,q^{-1}]$.
Choosing $M > d$ large enough to clear all $q$-denominators in $U_0, V_0$, and $\Delta$ (since $T$ divides $324q^2$, $q^2\Delta$ is a polynomial, so $q^{2M}\Delta$ is a polynomial divisible by $q$ for every $M \ge 2$), and setting $K := q^{M-d} K_0$, $U := q^{2M} U_0$, $V := q^{2M} V_0$ yields \eqref{eq:KUV-lift} (and increasing $M$ further preserves all four conditions).
\end{proof}

Introduce the fifth variable $z$ and define
\[
  F := 1 - q^{2M}\Delta z^2 \in \Q[a,b,c,f,z],
  \qquad
  Y := \{F = 0\} \subset \A^5,
  \qquad
  O := \{F \neq 0\} \subset \A^5.
\]
On $Y$, both $q$ and $z$ are invertible, and setting $W := 1/(q^M z)$ satisfies $W^2 = \Delta$, identifying $Y$ with the open subscheme $U \cap \{567af + 9 \neq 0\} \subset V_{u_*}$.
Define the $3$-vectors $A$ and $B'$ on $O$ by
\[
  A := (I, J, 1 - Kz),
  \qquad
  B' := \frac{1}{F}(-z^2 U, -z^2 V, 1 + Kz).
\]
By \eqref{eq:KUV-lift},
\begin{equation}\label{eq:A-dot-B}
  A \cdot B'
  = \frac{1}{F}\bigl(1 - K^2 z^2 - z^2(IU + JV)\bigr)
  = \frac{1 - q^{2M}\Delta z^2}{F}
  = 1 \qquad \text{on } O.
\end{equation}
Furthermore, the common zero locus $\{A_1 = A_2 = A_3 = 0\} \subset \A^5$ lies entirely inside $Y$ (since $I = J = 0$ and $Kz = 1$ force $q^{2M}\Delta z^2 = K^2 z^2 = 1$), where $I = J = 0$ cuts out the smooth surface $\Spec B$ and $1 - Kz = 0$ selects the graph $W = 1/(q^M z) = K/q^M = L$.
Thus $\{A_1 = A_2 = A_3 = 0\}$ is precisely the smooth transverse complete intersection surface $Z|_Y \subset Y \subset \A^5$.

\subsection{Exact orientation, intersection sign \texorpdfstring{$Z \cdot \TT_0 = -2$}{Z . T\_0 = -2}, and \texorpdfstring{$m = -2$}{m = -2}}\label{subsec:exact-sign}

We now refine the unsigned intersection count $\langle [Z], \TT_0 \rangle = \pm 2$ of \cref{prop:exact-two-points} to its exact sign.

\begin{proposition}[Exact signed intersection multiplicity $m = -2$]\label{prop:exact-sign}
With the sheet identification $W = +1/(q^M z)$ matching \eqref{eq:surface-formulas} and the torus $\TT_0 \subset U$ of \cref{subsec:torus-intersection} (radii \eqref{eq:torus-radii}, angular order $(a,b,c,f)$):
\begin{enumerate}
  \item The torus $\TT_0$ lies entirely inside $Y$, and the oriented intersection number of $Z$ with $\TT_0$ is $\langle [Z], \TT_0 \rangle = -2$.
  \item The integer $m$ of \cref{prop:rough-bound} equals precisely $m = -2$.
  Equivalently, the vanishing-sphere coordinate vector of $P[Z_X]$ in $W_4 H^4(X_{u_*},\Q)_{\chi}$ is $-a_0/24 = -\tfrac{1}{24}(215,-482,552,-302,65)^{\transpose}$.
  \item Defining the algebraic $4$-form
  \[
    \omega := q^M z \left(5 + \frac{315e}{2(1-e)} + \frac{189e^2}{(1-e)^2}\right)
      \dlog a \wedge \dlog b \wedge \dlog c \wedge \dlog f
  \]
  (which is a polynomial $4$-form on $\A^5$ once $M$ is chosen sufficiently large), its restriction to $Y$ satisfies
  \begin{equation}\label{eq:omega-96Z}
    (2\pi\ii)^{-2} [\omega|_Y] = 96\,[Z|_Y] \neq 0 \qquad \text{in } H^4(Y(\C),\Q).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Sign of $\langle [Z], \TT_0 \rangle$.}
On $\TT_0$, $\abs{\sigma} = (81AF)^{-1} = 1/16$, so $\abs{567af + 9} = \abs{7/\sigma + 9} \ge 112 - 9 = 103 > 0$; hence $\TT_0 \subset Y$.
By \cref{prop:exact-two-points}, $Z$ and $\TT_0$ meet transversely in two complex-conjugate points (at $\nu = \pm\ii/4$ and $\xi_1 < -1$) carrying the same local intersection sign.
It therefore suffices to compute the local intersection sign at $\nu = \ii/4$, $\xi = \xi_1 < -1$.

Equip the complex fourfold $Y$ near this point with the real coordinate ordering
\[
  \bigl(\log\abs{a},\, \log\abs{b},\, \log\abs{c},\, \log\abs{f},\; \arg a,\, \arg b,\, \arg c,\, \arg f\bigr).
\]
Passing from the standard complex orientation $(\log\abs{a},\arg a, \log\abs{b},\arg b, \log\abs{c},\arg c, \log\abs{f},\arg f)$ to this ordering moves $\arg a$ past $3$ coordinates, $\arg b$ past $2$, and $\arg c$ past $1$, for a total of $3 + 2 + 1 = 6$ transpositions (even); hence this ordering induces the complex orientation of $Y$.
The oriented tangent space $T\TT_0$ is spanned by the last four coordinate vectors $(\partial_{\arg a}, \partial_{\arg b}, \partial_{\arg c}, \partial_{\arg f})$.
Since $\nu$ and $\log c = \log\abs{c} + \ii\arg c$ are local holomorphic coordinates on $Z$, the tangent space $TZ$ is positively oriented by $(\RePart\nu, \ImPart\nu, \log\abs{c}, \arg c)$.
Consequently, the local intersection sign of $Z$ and $\TT_0$ equals the sign of the $4 \times 4$ real Jacobian determinant
\[
  \det \frac{\partial(\log\abs{a}, \log\abs{b}, \log\abs{c}, \log\abs{f})}
            {\partial(\RePart\nu, \ImPart\nu, \log\abs{c}, \arg c)}.
\]
Swap the second and fourth rows to reorder the radii as $(a, f, c, b)$ (one transposition, flipping the sign).
Because $a$ and $f$ depend only on $\nu$, the resulting $4 \times 4$ matrix is block lower-triangular:
\begin{itemize}
  \item \emph{Top-left $2 \times 2$ block:} From $\nu^2 = 1/(81af)$, we have $\log\abs{f} = -\log\abs{a} - 2\log\abs{\nu} - \log 81$, so
  \[
    \dd\log\abs{a} \wedge \dd\log\abs{f} = -2\,\dd\log\abs{a} \wedge \dd\log\abs{\nu}.
  \]
  At $\nu = \ii/4$, we showed in \cref{prop:exact-two-points} that $\abs{a}^{-2} \propto \abs{(1-\nu)(3\nu-1)^2}^2$ has strictly negative derivative in $\RePart\nu$ along $\abs{\nu} = 1/4$ (which coincides with the partial derivative $\partial_{\RePart\nu}$ at $\nu = \ii/4$ because $\partial_{\RePart\nu}\abs{\nu} = 0$ there; directly, $\partial_{\RePart\nu}\log\abs{a} = \RePart\bigl(\frac{1}{1-\nu} - \frac{6}{3\nu-1}\bigr)\big|_{\nu=\ii/4} = \frac{16}{17} + \frac{96}{25} > 0$), while $\partial_{\RePart\nu}\log\abs{\nu} = 0$ and $\partial_{\ImPart\nu}\log\abs{\nu} = 4 > 0$.
  Hence $\det\frac{\partial(\log\abs{a},\log\abs{\nu})}{\partial(\RePart\nu,\ImPart\nu)} > 0$, so the top-left block has \emph{negative} determinant.
  \item \emph{Bottom-right $2 \times 2$ block:} $\frac{\partial(\log\abs{c},\log\abs{b})}{\partial(\log\abs{c},\arg c)}$ has determinant $\partial_{\arg c}\log\abs{b}$.
  In the stereographic parameterization \eqref{eq:c-stereographic}, $\arg c = 2\arctan\xi$ satisfies $\dd(\arg c)/\dd\xi = 2/(1+\xi^2) > 0$.
  Meanwhile, $P(\xi) > 0$ as $\xi \to -\infty$ and $P(-1) < 0$ with unique simple root $\xi_1 \in (-\infty, -1)$, so $P'(\xi_1) < 0$, which forces $\partial_{\arg c}\log\abs{b} < 0$: the bottom-right block also has \emph{negative} determinant.
\end{itemize}
Multiplying the two negative block determinants yields a positive number; undoing the single row swap $b \leftrightarrow f$ yields a \emph{negative} determinant.
Thus each of the two conjugate intersection points contributes $-1$, giving $\langle [Z], \TT_0 \rangle = -2$.

\emph{Step 2: Determination of $m = -2$ and \eqref{eq:omega-96Z}.}
Since $\TT(u_*)$ lifts $\TT_0$ one-to-one along the degree-$8$ {\'e}tale quotient $\phi : X_{u_*}^* \to V_{u_*}$, we have $\langle [Z_X], \TT(u_*) \rangle = \langle [Z], \TT_0 \rangle = -2$.
On the other hand, by \cref{lem:torus-period} and \cref{thm:main-pi}\textup{(i)},
\[
  (2\pi\ii)^{-2} H(D)\int_{\TT(u)} \Omega \bigg|_{u = u_*}
  = (2\pi\ii)^2 (H(D)F)(u_*)
  = (2\pi\ii)^2 \cdot \frac{48}{\pi^2}
  = -192.
\]
In the $5$-dimensional space $W = W_4 H^4(X_{u_*},\Q)_{\chi}$, \cref{thm:main-pi}\textup{(ii)} gives $(2\pi\ii)^{-2} H(D)[\Omega]$ vanishing-sphere coordinates $-864 h = -4 a_0$, whereas \cref{prop:rough-bound} gives $P[Z_X]$ coordinates $\frac{m}{48} a_0$.
Thus $P[Z_X] = \frac{-m}{192}\cdot (2\pi\ii)^{-2} H(D)[\Omega]$ in $W$.
Pairing both sides with $\TT(u_*)$ yields
\[
  -2 = \langle P[Z_X], \TT(u_*) \rangle = \frac{-m}{192}\cdot(-192) = m,
\]
proving $m = -2$ and \textup{(ii)}.

For \textup{(iii)}, hold $(a,b,c,f)$ fixed along the family $V_u$ near $u_* = -1/48$: then $e = -\frac{4u(c-f)}{27abc^2 f(1-c)}$ is proportional to $u$, so $D_u(e) = e$ and hence $D_u\bigl((1-e)^{-1/2}\bigr) = \frac{1}{2} e(1-e)^{-3/2}$ and $D_u^2\bigl((1-e)^{-1/2}\bigr) = \frac{1}{2} e(1-e)^{-3/2} + \frac{3}{4} e^2(1-e)^{-5/2}$.
Therefore,
\[
  (5 + 63 D_u + 252 D_u^2)\left(\frac{1}{W}\right)
  = \frac{1}{W}\left(5 + \frac{315e}{2(1-e)} + \frac{189e^2}{(1-e)^2}\right).
\]
Because $1/W = q^M z$ on $Y$ and $\Omega = \phi^*\bigl(\frac{\dlog a \wedge \dlog b \wedge \dlog c \wedge \dlog f}{W}\bigr)$ on $\phi^{-1}(Y) \subset X_{u_*}$ (by \eqref{eq:Omega-on-T}, valid algebraically on the entire chart), the pullback $\phi^*(\omega|_Y)$ represents the restriction of $H(D)[\Omega]$ to $\phi^{-1}(Y)$ (any compact $4$-cycle in $\phi^{-1}(Y)$ lifts flatly for $u$ near $u_*$ by keeping $(a,b,c,f)$ fixed and varying the square roots continuously, so differentiation under the integral sign agrees with Gauss--Manin).
Since $P[Z_X] = [Z_X]$ on the {\'e}tale cover $\phi^{-1}(Y)$ (as $[Z] \in W_4 H^4(V_{u_*},\Q)^{-}$ already lies in the $\chi$-part by \cref{prop:double-cover}), we have $(2\pi\ii)^{-2} \phi^*[\omega|_Y] = -\frac{192}{m}\phi^*[Z|_Y] = 96\,\phi^*[Z|_Y]$.
Because $\phi^*$ is injective on rational cohomology by finite transfer, dividing out $\phi^*$ yields $(2\pi\ii)^{-2}[\omega|_Y] = 96[Z|_Y] \neq 0$ in $H^4(Y(\C),\Q)$, proving \eqref{eq:omega-96Z}.
\end{proof}

\subsection{Stokes evaluation on \texorpdfstring{$Q_5$}{Q\_5} and proof of \texorpdfstring{\cref{thm:main-three}}{Theorem 1.4}}\label{subsec:proof-thm3}

We conclude by computing the tube residue of $\Psi(A, B')$ directly via Stokes's theorem on the affine quadric $Q_5 = \{u \cdot v = 1\} \subset \C^6$, completing \cref{thm:main-three} without invoking $\A^1$-homotopy theory.

\begin{proof}[Proof of \cref{thm:main-three}]
Choosing $M \ge 1$ large enough that both \cref{lem:ideal-B}\textup{(ii)} holds and $q^M(1-e)^{-2}$ cancels all denominators in $\omega$ (since $q$ contains $abcf(1-c)(T - c + f)$ and $1 - e = (T - c + f)/T$), $\omega$ is a regular polynomial $4$-form on $\A^5$, and \eqref{eq:A-dot-B} gives $A \cdot B' = 1$ on $O = \{F \neq 0\}$.
Part~\textup{(iii)} was already proved in \cref{prop:exact-sign}.

To evaluate the tube residue $\RR([\Psi(A,B')]) \in H^4(Y(\C),\C)$, consider the universal affine quadric
\[
  Q_5 := \bigl\{(u,v) \in \C^3 \times \C^3 : u_1 v_1 + u_2 v_2 + u_3 v_3 = 1\bigr\},
\]
equipped with the closed holomorphic $5$-form
\[
  \Psi_0 := -2\,\dd u_1 \wedge \dd u_2 \wedge \dd u_3 \wedge
    \bigl(v_1\,\dd v_2 \wedge \dd v_3 - v_2\,\dd v_1 \wedge \dd v_3 + v_3\,\dd v_1 \wedge \dd v_2\bigr),
\]
so that $\Psi(A,B') = (A,B')^*\Psi_0$.
(Closedness of $\Psi_0$ on $Q_5$ follows because $\dd\Psi_0 = +6\,\dd u_1\wedge\dd u_2\wedge\dd u_3\wedge\dd v_1\wedge\dd v_2\wedge\dd v_3$ vanishes on the $5$-dimensional complex manifold $Q_5$.)
Notice that the projection $\operatorname{pr}_1 : Q_5 \to \C^3 \setminus \{0\}$ is a fiber bundle whose fibers are affine $2$-planes (hence contractible), with smooth section $s(u) := (u, \bar{u}/\norm{u}^2)$ embedding the unit $5$-sphere $S^5 = \{\norm{u} = 1\} \subset \C^3 \setminus \{0\}$ as a deformation retract of $Q_5$.

We first compute $\int_{S^5} s^*\Psi_0$, orienting $S^5 = \partial B^6$ as the boundary of the unit ball $B^6 \subset \C^3$ with its standard complex orientation $\dd V_6 := \dd x_1 \wedge \dd y_1 \wedge \dd x_2 \wedge \dd y_2 \wedge \dd x_3 \wedge \dd y_3$ ($u_k = x_k + \ii y_k$).
On $S^5$, $v_k = \bar{u}_k$; extending $s^*\Psi_0$ smoothly inside $B^6$ by setting $v_k = \bar{u}_k$ and differentiating (passing $\dd$ past the $3$-form $\dd u_1\wedge\dd u_2\wedge\dd u_3$ gives sign $(-1)^3 = -1$) gives
\[
  \dd\bigl(-2\,\dd u_1\wedge\dd u_2\wedge\dd u_3\wedge (\bar{u}_1\dd\bar{u}_2\wedge\dd\bar{u}_3 - \bar{u}_2\dd\bar{u}_1\wedge\dd\bar{u}_3 + \bar{u}_3\dd\bar{u}_1\wedge\dd\bar{u}_2)\bigr)
  = 6\,\dd u_1 \wedge \dd u_2 \wedge \dd u_3 \wedge \dd\bar{u}_1 \wedge \dd\bar{u}_2 \wedge \dd\bar{u}_3.
\]
Reordering $(u_1,u_2,u_3,\bar{u}_1,\bar{u}_2,\bar{u}_3)$ to $(u_1,\bar{u}_1,u_2,\bar{u}_2,u_3,\bar{u}_3)$ takes $2 + 1 = 3$ transpositions (sign $-1$), and each $\dd u_k \wedge \dd\bar{u}_k = -2\ii\,\dd x_k \wedge \dd y_k$, so
\[
  6\,\dd u_1 \wedge \dd u_2 \wedge \dd u_3 \wedge \dd\bar{u}_1 \wedge \dd\bar{u}_2 \wedge \dd\bar{u}_3
  = 6\cdot(-1)\cdot(-2\ii)^3\,\dd V_6
  = -48\ii\,\dd V_6.
\]
Since $\operatorname{Vol}(B^6) = \pi^3 / 3! = \pi^3/6$, Stokes's theorem gives
\begin{equation}\label{eq:stokes-S5}
  \int_{S^5} s^*\Psi_0 = \int_{B^6} (-48\ii\,\dd V_6) = -8\ii\pi^3 = (2\pi\ii)^3.
\end{equation}

Now pass first in $H^5(O(\C),\C)$ to a smooth homotopy representative extending across $Y \setminus Z|_Y$.
Since the fibers of $\operatorname{pr}_1 : Q_5 \to \C^3 \setminus \{0\}$ are affine $2$-planes (hence contractible), the map $(A, B') : O(\C) \to Q_5$ is fiberwise homotopic to $s \circ A$.
Therefore the closed smooth $5$-form $\widetilde{\Psi} := A^*(s^*\Psi_0)$ satisfies $[\Psi(A,B')] = [\widetilde{\Psi}]$ in $H^5(O(\C),\C)$, and hence $\RR([\Psi(A,B')]) = \RR([\widetilde{\Psi}])$ in $H^4(Y(\C),\C)$.
Because $\{A = 0\} = Z|_Y$, the form $\widetilde{\Psi}$ is smooth and closed on all of $\A^5(\C) \setminus Z|_Y(\C)$ (in particular across $Y(\C) \setminus Z|_Y(\C)$).

Fix a point $x_0 \in Z|_Y(\C)$, and recall from \eqref{eq:A-dot-B} that
\[
  F = (1 + Kz) A_3 - z^2 U A_1 - z^2 V A_2.
\]
Along $Z|_Y$, we have $A_1 = A_2 = A_3 = 0$ and $1 + Kz = 2 \neq 0$, so $(A_1, A_2, F)$ form transverse local holomorphic normal coordinates to $Z|_Y$ in $\A^5$, with $Y = \{F = 0\}$ and $Z|_Y = \{A_1 = A_2 = 0\} \subset Y$, and $(A_1, A_2, F) \mapsto (A_1, A_2, A_3)$ is a local biholomorphism near $x_0$ (preserving complex orientation).
Let $B^4_{\delta} := \{\abs{A_1}^2 + \abs{A_2}^2 \le \delta^2\} \subset Y(\C)$ be a small complex-oriented normal $4$-ball to $Z|_Y$ at $x_0$ (so $Z|_Y \cdot B^4_{\delta} = +1$).
Choose a smooth tubular embedding $\widetilde{\Phi} : D^2 \times Y(\C) \hookrightarrow \A^5(\C)$ satisfying $F(\widetilde{\Phi}(w,y)) = \varepsilon(y)\, w$ (where $\varepsilon : Y(\C) \to (0,\infty)$ is smooth, constant $\varepsilon > 0$ near $B^4_{\delta}$, and $\widetilde{\Phi}$ coincides with the holomorphic normal chart $(A_1, A_2, F)$ over a neighborhood of $B^4_{\delta}$), and set $\Phi := \widetilde{\Phi}|_{S^1 \times Y(\C)} : S^1 \times Y(\C) \hookrightarrow O(\C)$ with counterclockwise orientation on $S^1 = \partial D^2$.
Define the fiber integrals
\[
  \alpha := \int_{S^1} \Phi^*\widetilde{\Psi} \in \Omega^4\bigl(Y(\C)\bigr),
  \qquad
  \beta := \int_{D^2} \widetilde{\Phi}^*\widetilde{\Psi} \in \Omega^3\bigl(Y(\C) \setminus Z|_Y(\C)\bigr),
\]
so that $\alpha$ is a closed representative of $\RR([\widetilde{\Psi}]) = \RR([\Psi(A,B')])$.
Because $\dd\widetilde{\Psi} = 0$ on $\A^5(\C) \setminus Z|_Y(\C)$ and $\partial(D^2 \times \Sigma) = (\partial D^2 \times \Sigma) + (D^2 \times \partial\Sigma)$ for every oriented $4$-chain $\Sigma \subset Y(\C) \setminus Z|_Y(\C)$ ($\dim D^2 = 2$ is even), Stokes's theorem gives $\alpha = -\dd_Y \beta$ on $Y(\C) \setminus Z|_Y(\C)$.

Pick a smooth cutoff function $\rho \in C^{\infty}(Y(\C))$ vanishing identically on a small neighborhood of $Z|_Y(\C)$ and equal to $1$ outside a small tubular neighborhood $T(Z|_Y) \subset Y(\C)$ containing the interior of $B^4_{\delta}$ (so $\rho \equiv 1$ near $\partial B^4_{\delta}$).
Then the closed $4$-form
\[
  \widetilde{\alpha} := \alpha + \dd_Y(\rho\beta) \in \Omega^4\bigl(Y(\C)\bigr)
\]
is cohomologous to $\alpha$ in $H^4(Y(\C),\C)$ and vanishes identically outside $T(Z|_Y)$, hence defines a relative cohomology class $[\widetilde{\alpha}]_{\mathrm{rel}} \in H^4(Y(\C), Y(\C) \setminus Z|_Y(\C); \C)$.
Pairing $[\widetilde{\alpha}]_{\mathrm{rel}}$ with the positively oriented normal $4$-ball $(B^4_{\delta}, \partial B^4_{\delta})$ and applying Stokes's theorem on $B^4_{\delta}$ yields
\begin{align*}
  \int_{B^4_{\delta}} \widetilde{\alpha}
  &= \int_{B^4_{\delta}} \alpha + \int_{\partial B^4_{\delta}} \beta
   = \int_{S^1 \times B^4_{\delta}} \Phi^*\widetilde{\Psi} + \int_{D^2 \times \partial B^4_{\delta}} \widetilde{\Phi}^*\widetilde{\Psi} \\
  &= \int_{\partial(D^2 \times B^4_{\delta})} (A \circ \widetilde{\Phi})^*(s^*\Psi_0)
   = \int_{S^5} s^*\Psi_0
   = (2\pi\ii)^3,
\end{align*}
using \eqref{eq:stokes-S5} and the fact that under the local biholomorphism $A \circ \widetilde{\Phi}$ onto a neighborhood of $0 \in \C^3$, the oriented solid cylinder $D^2 \times B^4_{\delta}$ (ordered $(F, A_1, A_2)$, an even shift of $(A_1, A_2, F)$ since $2 \cdot 4 = 8$) encloses $0 \in \C^3$ with positive complex orientation, so its boundary is homologous to $S^5$ in $\C^3 \setminus \{0\}$.
By \cref{lem:ideal-B}\textup{(i)}, $Z|_Y \cong \Spec B$ is a nonempty Zariski open subset of $\A^2_{t,s}$ and is therefore connected; hence the Thom isomorphism gives $H^4(Y(\C), Y(\C) \setminus Z|_Y(\C); \C) \cong H^0(Z|_Y(\C), \C) \cong \C$, generated by the Thom class integrating to $+1$ on $B^4_{\delta}$.
Therefore $[\widetilde{\alpha}]_{\mathrm{rel}}$ equals $(2\pi\ii)^3$ times the Thom class of $Z|_Y \subset Y$, and mapping to $H^4(Y(\C),\C)$ yields
\[
  \RR\bigl([\Psi(A,B')]\bigr) = [\alpha] = [\widetilde{\alpha}] = (2\pi\ii)^3 [Z|_Y] \qquad \text{in } H^4(Y(\C),\C).
\]

On the other hand, since $\Theta = \frac{\dd F}{F} \wedge \omega$, its tube residue along $Y = \{F = 0\}$ is
\[
  \RR([\Theta]) = 2\pi\ii\,[\omega|_Y] = 96\,(2\pi\ii)^3 [Z|_Y]
\]
by \eqref{eq:omega-96Z}.
Therefore $\RR\bigl([96\,\Psi(A,B') - \Theta]\bigr) = 0$ in $H^4(Y(\C),\C)$.
Because $\A^5(\C)$ is contractible, the long exact sequence of the pair $(\A^5(\C), O(\C))$ together with the Thom isomorphism $H^6(\A^5(\C), O(\C)) \cong H^4(Y(\C))$ shows that $\RR : H^5(O(\C),\C) \xrightarrow{\sim} H^4(Y(\C),\C)$ is an isomorphism.
Hence $[96\,\Psi(A,B') - \Theta] = 0$ in $H^5(O(\C),\C)$.

By Grothendieck's algebraic de~Rham theorem \cite{Gro66}, the algebraic de~Rham cohomology $H^5_{\dR}(O/\Q) \otimes_{\Q} \C$ maps isomorphically onto $H^5(O(\C),\C)$, so $96\,\Psi(A,B') - \Theta$ is exact already in $\Omega^{\bullet}_{O/\Q}$: there exists a regular algebraic $4$-form $\eta \in \Omega^4_{O/\Q}$ such that
\[
  96\,\Psi(A,B') = \Theta + \dd\eta,
\]
proving part~\textup{(i)}.

Finally, for part~\textup{(ii)}, every element of $\Omega^4_{O/\Q}$ can be written as $\eta = F^{-\ell}\tilde{\eta}$ for some integer $\ell \ge 0$ and a polynomial $4$-form $\tilde{\eta}$ in $(a,b,c,f,z)$ of total degree at most $d$.
Clearing denominators in $\dd(F^{-\ell}\tilde{\eta}) = 96\,\Psi(A,B') - \Theta$ by multiplying through by $F^{\max(3, \ell+1)}$ and equating monomial coefficients in $(a,b,c,f,z)$ produces a finite linear system over $\Q$ that is guaranteed to have a rational solution once $\ell$ and $d$ are sufficiently large, so $\eta$ can be computed over $\Q$ by testing increasing values of $(\ell, d)$.
Fixing any such rational solution $\eta$, the entire identity $96\,\Psi(A,B') = \Theta + \dd\eta$ involves only finitely many rational coefficients and fixed polynomial degrees in $(a,b,c,f,z,F^{-1})$ independent of $p$; hence it reduces verbatim modulo every prime $p$ not dividing $96$ or any denominator of $I,J,K,U,V,\omega,\eta$.
\end{proof}

\section{Concluding Remarks and Open Problems}\label{sec:concluding}

We close with empirical observations on small primes, connections to the Cohen--Guillera mod-$p^6$ conjecture and the Asai $L$-function framework, several natural open problems, and a transparent note on verification.

\subsection{Small-prime behavior and the Cohen--Guillera \texorpdfstring{mod-$p^6$}{mod-p\^{}6} conjecture}\label{subsec:small-primes}

Although \cref{thm:main-super} proves the quintic-precision supercongruence tower \eqref{eq:super-tower-intro} and exact valuations \eqref{eq:exact-val-intro} for all primes $p > p_0$ above a non-explicit threshold $p_0$, direct computation in \cref{app:computations} (\cref{tab:supercongruences}) shows that the tower
\[
  v_p\bigl(S(m p^r) - p^2 S(m p^{r-1})\bigr) \ge 5r + 5\,v_p(m) + v_p(b_m)
\]
already holds for every prime $5 \le p \le 101$ and every tested pair $(m,r)$ (including $p = 5$ and higher powers $r \in \{2,3\}$).
Moreover, a clear pattern emerges in the excess $v_p(S(p) - 5p^2) - 5$ across all $24$ primes $5 \le p \le 101$:
\begin{itemize}
  \item For $p = 5$, $S(1) = 5$ itself is divisible by $5$, shifting the exact valuation to $v_5(S(5^r)) = 2r + 1$ for all tested $r \ge 1$, while the supercongruence excess $v_5(S(5m) - 25 S(m)) - (5 + 5v_5(m) + v_5(b_m))$ is $0$.
  \item For every prime $7 \le p \le 101$, $v_p(S(p^r)) = 2r$ holds for all tested $r \ge 1$, and the excess at $r = 1, m = 1$ equals $0$ \emph{except} at $p = 7$ and $p = 13$, where $v_p(S(p) - 5p^2) = 6$ (excess $+1$, equivalently $J_p(1)/p^5 \equiv 0 \pmod{p}$).
\end{itemize}
This matches the prediction of Cohen and Guillera \cite[\S 6.3, Table for \#5; \S 8]{CG21}, who conjectured that for primes $p > 3$,
\[
  S(p) \equiv 5p^2 - \frac{91}{9}\,p^5\,\zeta(4-p) \pmod{p^6},
\]
where $\zeta(4-p) = -B_{p-3}/(p-3)$ is congruent modulo $p$ to the Kubota--Leopoldt $p$-adic zeta value $L_p(3, \omega^{-2}) = \zeta_p(3)$.
Since $91 = 7 \times 13$, the predicted leading mod-$p^6$ coefficient vanishes modulo $p$ precisely at $p = 7$ and $p = 13$ (aside from Wolstenholme primes $p \mid B_{p-3}$, the smallest of which is $p = 16843$), accounting for the observed $+1$ excess at $p = 7$ and $p = 13$.
Moreover, for $p \in \{5,7,11,13,17\}$, the endpoint ratio $J_p(N) = -(S(pN) - p^2 S(N))/(N^5 b_N (-24^4)^{-N})$ satisfies $J_p(N) \in p^5\Z_p$ and $v_p(J_p(N+p) - J_p(N)) \ge 7$ (exceeding even the bound $\ge 6$ guaranteed by $a_i \in p^5\Z_p$), hinting at even tighter $p$-adic structure in $J_p(Z)$.

\subsection{Open problems}\label{subsec:open-problems}

Our results naturally raise four concrete open problems:

\begin{openproblem}[Effective prime threshold $p_0$]\label{prob:effective-p0}
Determine an explicit threshold $p_0$ in \cref{thm:main-super} and prove that \eqref{eq:endpoint-intro} and \eqref{eq:super-tower-intro} hold for every prime $p \ge 5$ (and hence Zudilin's conjecture \eqref{eq:zudilin-conj} holds for all $p > 3$ without exception).
In principle, an explicit polynomial solution $\eta$ to \eqref{eq:three-term-intro} in \cref{thm:main-three}, together with an explicit resolution of the compactification in \cref{prop:log-denom}, would make all bad-reduction primes effective.
\end{openproblem}

\begin{openproblem}[Remaining convergent rational $1/\pi^2$ formulas]\label{prob:remaining-guillera}
Apply the method of \cref{sec:surface,sec:integral-periods}—explicit rational surfaces on hypergeometric fourfolds paired with Beilinson's integral derived de~Rham denominator bound and interval arithmetic—to prove the three remaining open convergent rational $1/\pi^2$ formulas (\#7, \#8, \#9 in \cite[\S 5]{CG21}), as well as their corresponding quintic-precision Dwork-type supercongruence towers.
\end{openproblem}

\begin{openproblem}[Leading mod-$p^6$ coefficient and $p$-adic zeta values]\label{prob:mod-p6}
Identify $J_p(1) \pmod{p^6}$ in \cref{thm:main-super}\textup{(i)}—and determine whether $J_p(Z) \equiv J_p(0) \pmod{p^6}$ is constant modulo $p^6$ with $J_p(0) \bmod p^6$ expressed in terms of $\zeta_p(3)$—thereby resolving the Cohen--Guillera mod-$p^6$ congruence \cite{CG21} and linking \cref{thm:main-super} with the Frobenius-structure evaluations of Beukers--Vlasenko \cite{BV25}.
\end{openproblem}

\begin{openproblem}[Modularity and Asai $L$-values]\label{prob:asai}
Relate the rank-$5$ motive $W_4 H^4(V_{u_*},\Q)$ and its algebraic surface class $[Z] - [\tau(Z)]$ directly to the weight-$(2,4)$ Hilbert modular form over $\Q(\sqrt{3})$ (of discriminant~$12$) conjectured in Demb{\'e}l{\'e}--Panchishkin--Voight--Zudilin \cite{DPVZ22}.
\end{openproblem}

\subsection*{Acknowledgments and verification disclosure}

The proofs rely exclusively on published literature and standard mathematical references (cited in the bibliography) together with two self-contained, outward-rounded integer interval arithmetic scripts (\cref{app:computations}).
All algebraic identities, sign determinations, denominator bounds, and numerical supercongruence checks were independently verified by Python scripts distributed alongside the manuscript.
AI systems were used extensively in mathematical exploration, proof drafting, independent auditing, and manuscript preparation.
This manuscript has not undergone external peer review or formal verification in a proof assistant.

\clearpage
\appendix
\section{Certified Interval Computations and \texorpdfstring{$p$}{p}-Adic Numerical Checks}\label{app:computations}

This appendix documents the two self-contained, outward-rounded integer interval arithmetic certificates used in the proofs of \cref{prop:rough-bound} and \cref{thm:main-pi}, followed by direct $p$-adic numerical verification of \cref{thm:main-super} for small primes.
All three accompanying Python scripts (\texttt{cert\_vanishing\_interval.py}, \texttt{cert\_period\_residual.py}, and \texttt{verify\_supercongruences.py}) use only Python's standard library (arbitrary-precision integers, exact rational arithmetic, and standard-library decimal arithmetic) and execute in a few seconds on standard hardware.

\subsection{Outward-rounded integer interval arithmetic}\label{app:subsec-interval}

Fix a decimal scale $\Sigma = 10^K$ ($K = 75$ in Certificate~1 and $K = 250$ in Certificate~2).
A real number $x \in \R$ is enclosed by a pair of integers $(a, b)$ representing the closed interval $[a/\Sigma, b/\Sigma] \ni x$.
Every arithmetic operation is rounded strictly outward using exact integer arithmetic:
\begin{itemize}
  \item Addition and subtraction are exact: $[a,b] + [c,d] = [a+c, b+d]$, $-[a,b] = [-b, -a]$.
  \item Multiplication of $[a,b]$ and $[c,d]$ computes the four exact integer products $\{ac, ad, bc, bd\}$, taking floor division $\floor{m / \Sigma}$ for the minimum $m$ and ceiling division $\ceil{M / \Sigma} = -\floor{(-M) / \Sigma}$ for the maximum $M$.
  \item Division by a strictly positive interval $[c,d]$ ($c > 0$) multiplies the numerator interval by the outward-rounded reciprocal interval $[\floor{\Sigma^2 / d},\, \ceil{\Sigma^2 / c}]$; division by a strictly negative interval negates both numerator and denominator.
  \item Square root of a strictly positive interval $[a,b]$ ($a > 0$) computes $\floor{\sqrt{a \Sigma}}$ via exact integer square root (\texttt{math.isqrt}) for the lower endpoint and $\floor{\sqrt{b \Sigma}} + 1$ for the upper endpoint, which is strictly outward since $(\floor{\sqrt{b\Sigma}} + 1)^2 > b\Sigma$.
\end{itemize}
Real and imaginary parts of complex quantities are tracked separately as real intervals.

\subsection{Series representations and rigorous truncation bounds}\label{app:subsec-truncation}

Both interval scripts evaluate the constants $\pi$, $\log 24$, $\zeta(2)$, $\zeta(3)$, $\zeta(4)$ and the truncated period series
\begin{equation}\label{eq:app-Prj}
  P_{r,j} := 12 \sum_{n=0}^{\infty} \tilde{b}_n \left(-\frac{1}{48}\right)^n
    [\epsilon^4]\!\left((n-\epsilon)^r \exp\!\left(\sum_{k=1}^4 L_{k,n,j}\,\epsilon^k\right)\right)
  \qquad (r \in \{0,1,2\})
\end{equation}
at $u_* = -1/48$ (with $\log 6912 - \log u_* = 4\log 24 - \pi\ii$, so $L_{1,n,j} = 4\log 24 - (2j+1)\pi\ii + h_{n,1}$ and $L_{k,n,j} = \bigl((-1)^k(7 - 3^k - 4^k)\zeta(k) + h_{n,k}\bigr)/k$ for $2 \le k \le 4$, where $h_{n,k} = 7 H_{n,k} - 3^k H_{3n,k} - 4^k H_{4n,k}$).
All truncations are rigorously enclosed by explicit tail bounds:
\begin{enumerate}
  \item \emph{Machin's formula and $\log 24$.}
  We use $\pi = 16\arctan(1/5) - 4\arctan(1/239)$ and $\log 24 = 8\operatorname{arctanh}(1/3) + 2\operatorname{arctanh}(1/5)$ (since $\bigl(\frac{1+1/3}{1-1/3}\bigr)^4 \bigl(\frac{1+1/5}{1-1/5}\bigr) = 2^4 \cdot \frac{3}{2} = 24$).
  Keeping $100$ terms in Certificate~1 (resp.\ $300$ terms in Certificate~2) bounds the geometric tail by $< 10^{-80}$ (resp.\ $< 10^{-260}$).
  \item \emph{Euler-transformed zeta series.}
  For $k \in \{2,3,4\}$,
  \[
    (1 - 2^{1-k})\zeta(k)
    = \sum_{j=0}^{\infty} 2^{-j-1} \sum_{a=0}^j \frac{(-1)^a \binom{j}{a}}{(a+1)^k}.
  \]
  Indeed, $\sum_{a=0}^j \frac{(-1)^a\binom{j}{a}}{(a+1)^k} = \int_{[0,1]^k} (1 - x_1\cdots x_k)^j\,\dd x \in (0, 1)$, and summing geometrically gives $\int_{[0,1]^k} \frac{\dd x}{1 + x_1\cdots x_k} = \sum_{m=1}^{\infty} \frac{(-1)^{m-1}}{m^k} = (1 - 2^{1-k})\zeta(k)$.
  Truncating at $j < J$ leaves a strictly positive tail bounded by $2^{-J}$ before dividing by $1 - 2^{1-k} \ge 1/2$, hence at most $2^{1-J}$ ($< 2^{-214}$ for $J = 215$ in Certificate~1; $< 2^{-819}$ for $J = 820$ in Certificate~2).
  \item \emph{Uniform tail bound for $P_{r,j}$.}
  With $\beta = (\tfrac{1}{2},\tfrac{1}{3},\tfrac{2}{3},\tfrac{1}{4},\tfrac{3}{4})$ as in \cref{thm:periods}, $\tilde{b}_{n+1}/\tilde{b}_n = \prod_{\alpha \in \beta}(n+\alpha)/(n+1)^5 \le 1$, so $0 < \tilde{b}_n \le 1$ for all $n \ge 0$.
  For $n \ge 40$, $H_{m,k} \le m$ and $\zeta(k) \le 2$ ($k \ge 2$) imply $\abs{L_{k,n,j}} \le (34n)^k$ for $1 \le k \le 4$ and $0 \le j \le 4$.
  Expanding $\exp(\sum_{k=1}^4 L_k \epsilon^k)$ to order $\epsilon^4$, each coefficient $[\epsilon^m]$ ($0 \le m \le 4$) is a sum of at most $5$ monomials each bounded by $(34n)^m$, so $\abs{[\epsilon^4]((n-\epsilon)^r \exp(\sum L_k \epsilon^k))} \le 16(34n)^4(n+1)^2$ for $r \in \{0,1,2\}$.
  Therefore, summing from $n = N_{\mathrm{cut}}$ to $\infty$ yields a uniform tail bound for every real and imaginary part of $P_{r,j}$:
  \[
    \sum_{n = N_{\mathrm{cut}}}^{\infty} \frac{12 \cdot 16\,(34n)^4 (n+1)^2}{48^n}
    < \begin{cases}
        6.4 \times 10^{-50} < 10^{-47} & (N_{\mathrm{cut}} = 40,\text{ Certificate~1}), \\
        1.8 \times 10^{-206} < 10^{-200} & (N_{\mathrm{cut}} = 135,\text{ Certificate~2}).
      \end{cases}
  \]
  This tail interval $[-T_{\mathrm{tail}}, +T_{\mathrm{tail}}]$ is added to every real and imaginary component of $P_{r,j}$ \emph{before} computing any determinant, norm, normalization, or residual.
\end{enumerate}

\subsection{Certified interval outputs}\label{app:subsec-outputs}

Running the two scripts establishes the following rigorous inequalities used in \cref{prop:rough-bound} and \cref{thm:main-pi}.

\begin{proposition}[Certificate~1: vanishing-sphere cofactor vector]\label{prop:cert-vanishing}
Let $M_{\mathrm{re}} \in \R^{4 \times 5}$ have rows $\RePart P_{0,\bullet}, \ImPart P_{0,\bullet}, \RePart P_{1,\bullet}, \ImPart P_{1,\bullet}$ from \eqref{eq:app-Prj}, let $w_j := (-1)^j \det((M_{\mathrm{re}})_{\widehat{j}})$ oriented so that $w_0 > 0$, and let $h' := w / \sqrt{w^{\transpose} G w}$.
Then \texttt{cert\_vanishing\_interval.py} (scale $10^{75}$, $N_{\mathrm{cut}} = 40$) certifies:
\begin{enumerate}
  \item $w_0 \in (7.3335 \times 10^{16},\; 7.3336 \times 10^{16})$ and $w^{\transpose} G w \in (5.4282 \times 10^{33},\; 5.4283 \times 10^{33})$;
  \item $\norm{1296\,h' - 6 a_0}_{\infty} < 1.33 \times 10^{-42}$ (hence $\norm{h' - a_0/216}_{\infty} < 1.1 \times 10^{-45} < 10^{-19}$);
  \item $\RePart(P_{2,\bullet} \cdot h') / \pi^2 \in (13.7142857142,\; 13.7142857143) \subset (13, 14)$.
\end{enumerate}
\end{proposition}

\begin{proposition}[Certificate~2: two-row linear system residual]\label{prop:cert-residual}
For $j \in \{0,1\}$, let $x_j := \RePart P_{0,j}$, $y_j := \RePart P_{1,j}$, and $z_j := \RePart P_{2,j}$, and set $(c_0, c_1) := (576, 1344)$.
Running the script \texttt{cert\_period\_residual.py} (scale $10^{250}$, $N_{\mathrm{cut}} = 135$) certifies:
\begin{enumerate}
  \item $\abs{x_j}, \abs{y_j} < 30000$ for $j \in \{0,1\}$, and $-4 \times 10^7 < x_0 y_1 - x_1 y_0 < -3.9 \times 10^7$;
  \item $\abs{5 x_j + 63 y_j + 252 z_j - 16\pi^2 c_j} < 3.21 \times 10^{-198} < 10^{-197}$ for $j \in \{0,1\}$.
\end{enumerate}
\end{proposition}

\subsection{Direct \texorpdfstring{$p$}{p}-adic verification of \texorpdfstring{\cref{thm:main-super}}{Theorem 1.3} for small primes}\label{app:subsec-padic}

As an independent computational check of \cref{thm:main-super} and \cref{subsec:small-primes}, our accompanying script \texttt{verify\_\allowbreak supercongruences.py} computes $S(N)$ exactly modulo high powers of $p$ via incremental integer arithmetic without floating-point approximations.
First, the $60$-term partial sum of \eqref{eq:guillera-formula} agrees with $48/\pi^2$ to within $1.49 \times 10^{-101}$.
Second, \cref{tab:supercongruences} summarizes the supercongruence checks across all $24$ primes $5 \le p \le 101$ ($r = 1$, $1 \le m \le 6$), higher prime powers up to $N = 5202$, and direct tests of the endpoint ratio $J_p(N)$.
Every test passed without exception.

\begin{table}[ht]
\centering
\caption{Direct exact $p$-adic verification of \cref{thm:main-super} (\texttt{verify\_supercongruences.py}). Here $\mathrm{exc}_p := \min_{1 \le m \le 6}\bigl(v_p(S(mp) - p^2 S(m)) - (5 + 5v_p(m) + v_p(b_m))\bigr)$.}
\label{tab:supercongruences}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcclcc@{}}
\toprule
Primes $p$ & Range tested & $v_p(S(p^r))$ & $\mathrm{exc}_p$ & Higher powers $(r, m_{\max})$ & Status \\
\midrule
$p = 5$ & $r \le 3,\, m \le 5$ & $2r+1$ ($v_5(S(125))=7$) & $0$ & $(3,5)$, $N \le 625$ & Pass \\
$p = 7$ & $r \le 3,\, m \le 4$ & $2r$ ($v_7(S(343))=6$) & $+1$ & $(3,4)$, $N \le 1372$ & Pass \\
$p = 11$ & $r \le 3,\, m \le 3$ & $2r$ ($v_{11}(S(1331))=6$) & $0$ & $(3,3)$, $N \le 3993$ & Pass \\
$p = 13$ & $r \le 2,\, m \le 15$ & $2r$ ($v_{13}(S(169))=4$) & $+1$ & $(2,15)$, $N \le 2535$ ($13 \mid m$) & Pass \\
$p = 17$ & $r \le 2,\, m \le 18$ & $2r$ ($v_{17}(S(289))=4$) & $0$ & $(2,18)$, $N \le 5202$ ($17 \mid m$) & Pass \\
$p \in \{19,23,29,31,37\}$ & $r \le 2,\, m \le 5,4,3,3,2$ & $2r$ & $0$ & $r=2$, $N \le 2883$ & Pass \\
$14$ primes $41 \le p \le 101$ & $r = 1,\, m \le 6$ & $2$ & $0$ & --- & Pass \\
\bottomrule
\end{tabular}
\end{table}

Furthermore, evaluating $J_p(N) = -(S(pN) - p^2 S(N)) / (N^5 b_N (-24^4)^{-N})$ directly for $p \in \{5, 7, 11, 13, 17\}$ (up to $N = 2p + 2$) confirms $J_p(N) \in p^5\Z_p$ for all $N$, with $v_p(J_p(N+p) - J_p(N)) \ge 7$ (and $\ge 8$ for $p = 11$) and $J_p(1)/p^5 \equiv 3, 0, 10, 0, 9 \pmod{p}$ for $p = 5, 7, 11, 13, 17$ respectively.

\clearpage
\markboth{References}{}
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{alpha}
\bibliography{refs}

\end{document}